\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[letterpaper,textwidth=5.88in,textheight=9in,centering]{geometry}
\usepackage{lmodern}
\usepackage{microtype}
\usepackage{amssymb}
\usepackage{mathtools}
\usepackage{enumitem}
\usepackage{booktabs}
\usepackage{float}
\usepackage[colorlinks=true, allcolors=blue]{hyperref}
\usepackage[capitalize, noabbrev, nosort]{cleveref}

\usepackage{aliascnt}
\newcommand{\sharedtheorem}[2]{%
  \newaliascnt{#1}{theorem}%
  \newtheorem{#1}[#1]{#2}%
  \aliascntresetthe{#1}}
\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\sharedtheorem{proposition}{Proposition}
\sharedtheorem{lemma}{Lemma}
\sharedtheorem{corollary}{Corollary}
\theoremstyle{definition}
\sharedtheorem{definition}{Definition}
\sharedtheorem{example}{Example}
\sharedtheorem{question}{Question}
\theoremstyle{remark}
\sharedtheorem{remark}{Remark}
\numberwithin{equation}{section}
\crefname{example}{Example}{Examples}
\crefname{question}{Question}{Questions}
\setlist[enumerate,1]{label=\textup{(\alph*)}}
\usepackage{tikz}
\usepackage{array}
\usepackage{longtable}
\makeatletter
\def\@tocline#1#2#3#4#5#6#7{\relax
  \ifnum #1>\c@tocdepth
  \else
    \par \addpenalty\@secpenalty\addvspace{#2}%
    \begingroup \hyphenpenalty\@M
    \@tempdima#4\relax
    \parindent\z@ \leftskip#3\relax \advance\leftskip\@tempdima\relax
    \rightskip\@pnumwidth plus4em \parfillskip-\@pnumwidth
    #5\leavevmode\hskip-\@tempdima #6\nobreak\relax
    \ifnum#1>1 \leaders\hbox to .8em{\hss.\hss}\hfill\else\hfil\fi
    \hbox to\@pnumwidth{\@tocpagenum{#7}}\par
    \nobreak
    \endgroup
  \fi}
\def\@tocpagenum#1{\hss #1}
\def\l@section{\@tocline{1}{5pt plus 1pt}{0pt}{2em}{\bfseries}}
\def\l@subsection{\@tocline{2}{0pt}{2em}{2.6em}{}}
\renewcommand{\tocsection}[3]{\@ifnotempty{#2}{\makebox[\@tempdima][l]{#2.}}#3}

\renewcommand{\tocappendix}[3]{\makebox[\@tempdima][l]{#2.}#3}
\makeatother
\newcommand{\papercontents}{{\setcounter{tocdepth}{2}\hypersetup{linkcolor=black}\tableofcontents}}
\title[Singular fibers of affine line fibrations]{Singular Fibers of Affine Line Fibrations on Surfaces with Trivial Canonical Bundle}
\author{Ryosuke Adachi}
\date{December 20, 2026}
\begin{document}
\begin{abstract}
Let $S$ be a smooth complex affine surface with trivial canonical bundle, and let
$\rho\colon S\to C$ be an $\mathbb A^1$-fibration onto a smooth projective curve $C$.
We attach a rational number $\beta_p\ge0$ to every fiber, which is zero exactly when the
fiber is reduced and irreducible, and we prove that $C$ is the projective line and
$\sum_p\beta_p<2$.
Since $\beta_p\ge1$ when the fiber is not reduced, at most one fiber has a component of
multiplicity greater than $1$.
This proves in general a statement of Miyanishi on \'etale morphisms from Platonic
$\mathbb A^1$-fiber spaces.
If $S$ carries an exact nowhere vanishing $2$-form, then exactly one fiber is singular, all
its components have multiplicity at least $2$, and its complement is the affine plane.
This applies to every surface $S$ with an \'etale morphism to the affine plane.
The Danielewski surface $x(x-1)+y^2z=0$ has an $\mathbb A^1$-fibration with these
properties and an exact nowhere vanishing $2$-form.
We do not know whether this surface has an \'etale morphism to the plane, which would be a
counterexample to the plane Jacobian conjecture.
\end{abstract}
\maketitle
\papercontents
\section{Introduction}\label{sec:intro}

An \emph{$\mathbb A^1$-fibration} on a smooth complex affine surface $S$ is a surjective morphism
$\rho\colon S\to C$ onto a smooth curve $C$ such that the general fiber of $\rho$ is
isomorphic to the affine line.
We study $\mathbb A^1$-fibrations onto a projective curve when the canonical bundle of $S$
is trivial, and we ask how this condition restricts the singular fibers.

If $S$ has an \'etale morphism to the affine plane, or more generally to a smooth surface
$Y$ with trivial canonical bundle, then the canonical bundle of $S$ is trivial.
Indeed, the pull-back of a nowhere vanishing regular $2$-form on $Y$ vanishes nowhere on
$S$.
In connection with the plane Jacobian conjecture \cite{BCW,vdE,K39}, Miyanishi studied
\'etale morphisms from surfaces with $\mathbb A^1$-fibrations over $\mathbb P^1$
\cite{M04,M05}.
He stated that certain surfaces with three multiple fibers, the Platonic
$\mathbb A^1$-fiber spaces, have no \'etale morphism to an affine surface $Y$ with trivial
canonical bundle \cite[Theorem~3.5]{M05}.
In his lecture notes, the case of the multiplicities $\{2,2,m\}$ with $m>5$ is left open
\cite[Theorem~2.5.6 and Remark~2.5.9]{M04}.

Our main result is that the singular fibers are restricted by one inequality.
We attach to the fiber over every point $p$ of $C$ a rational number $\beta_p\ge0$, which
is $0$ exactly when the fiber is reduced and irreducible, and we prove that $C$ is the
projective line and
\[
\sum_{p\in C}\beta_p<2
\]
(\cref{thm:inequality}).
The inequality proves the statement of Miyanishi without a hypothesis on the
multiplicities.
It also restricts the fibers that are reduced and reducible, for which we have found no
restriction in the literature on surfaces with trivial canonical bundle.
If the $2$-form is exact, as it is for an \'etale morphism to the plane, exactly one fiber
is singular.

\subsection{Results}\label{subsec:results}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration, and let $p$ be a point of $C$.
The fiber $\rho^*(p)$ is a divisor $\sum_j\mu_j\Gamma_j$ whose components $\Gamma_j$ are pairwise
disjoint curves isomorphic to $\mathbb A^1$, with multiplicities $\mu_j\ge1$
(\cref{lem:fibers}).
The fiber is \emph{reduced} if every $\mu_j$ equals $1$, \emph{irreducible} if it has
one component, and \emph{singular} if it is not reduced or not irreducible.
We first state the consequences of the inequality for the singular fibers.

\begin{theorem}\label{thm:fibers}
Let $S$ be a smooth affine surface with trivial canonical bundle, and let
$\rho\colon S\to C$ be an $\mathbb A^1$-fibration onto a smooth projective curve $C$.
Then $C$ is isomorphic to $\mathbb P^1$, and the following hold.
\begin{enumerate}
\item At most one fiber is not reduced.
\item If all fibers are reduced, at most three are reducible. If three fibers are
reducible, with $k_1$, $k_2$ and $k_3$ components, then
$1/k_1+1/k_2+1/k_3>1$, so $\{k_1,k_2,k_3\}$ is one of
$\{2,2,k\}$ with $k\ge2$, $\{2,3,3\}$, $\{2,3,4\}$ and $\{2,3,5\}$.
\item If a fiber is not reduced, at most one other fiber is singular, and it is reduced.
In this case, let $m$ be the multiplicity of a component of the nonreduced fiber, and let
$k$ be the number of components of the other singular fiber.
If $m\ge3$, then $k<m^2/(m-2)$.
\end{enumerate}
\end{theorem}
Part (b) restricts fibers that are reduced, and it is sharp: every configuration of
reduced fibers that it allows occurs (\cref{thm:examples}(a)).
Its inequality is the condition that the orbifold with underlying curve $\mathbb P^1$ and
three points of orders $k_1$, $k_2$ and $k_3$ has positive Euler characteristic.

\begin{corollary}\label{cor:platonic}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface $S$ onto a
smooth projective curve $C$.
If $S$ has an \'etale morphism to a smooth surface $Y$ with trivial canonical bundle, then
at most one fiber of $\rho$ is not reduced.
\end{corollary}
Following \cite[p.~159]{M05}, we call a fiber \emph{multiple} if the greatest common divisor of the
multiplicities of its components is at least $2$, so a multiple fiber is not reduced.
Miyanishi calls a smooth affine surface with an $\mathbb A^1$-fibration over $\mathbb P^1$
a \emph{Platonic $\mathbb A^1$-fiber space} if its fibers are irreducible and three of them are
multiple, with multiplicities $\{2,2,m\}$, $\{2,3,3\}$, $\{2,3,4\}$ or $\{2,3,5\}$
\cite[Definition~1.5]{M05}.
By \cref{cor:platonic}, these surfaces have no \'etale morphism to a smooth surface $Y$
with trivial canonical bundle.
Miyanishi states this in \cite[Theorem~3.5]{M05} but proves it only for $Y=\mathbb A^2$
\cite[proof of Theorem~3.3]{M05}.

The singular fibers are restricted further if the $2$-form is exact.
A regular $2$-form $\omega$ is \emph{exact} if $\omega=d\theta$ for a regular $1$-form
$\theta$ on $S$.

\begin{theorem}\label{thm:exact}
In the situation of \cref{thm:fibers}, suppose that $S$ carries an exact nowhere
vanishing regular $2$-form.
Then exactly one fiber of $\rho$ is singular, all its components have multiplicity at
least $2$, and the complement of this fiber in $S$ is isomorphic to $\mathbb A^2$.
\end{theorem}
The theorem applies when $S$ has an \'etale morphism $(P,Q)\colon S\to\mathbb A^2$
(\cref{cor:etale}).
Indeed, the form $dP\wedge dQ=d(P\,dQ)$ is then exact and vanishes nowhere.
In this case the restriction of $(P,Q)$ to the complement of the singular fiber is an
\'etale endomorphism of the plane that is not an automorphism (\cref{rem:keller}).
So a surface $S$ with an \'etale morphism to the plane exists only if the plane Jacobian
conjecture fails.

The Danielewski surface $x(x-1)+y^2z=0$ in $\mathbb A^3$ satisfies the hypotheses of
\cref{thm:exact}.
It has an exact nowhere vanishing $2$-form and an $\mathbb A^1$-fibration over
$\mathbb P^1$ whose only singular fiber is twice an affine line
(\cref{prop:double,rem:danielewski}).
More generally, for every $m\ge2$ the Danielewski surface $x^my=z(z-1)$ has an exact
nowhere vanishing $2$-form and an $\mathbb A^1$-fibration over $\mathbb P^1$ whose only
singular fiber is $m$ times an affine line (\cref{prop:xmy}).
For $m=2$ it is isomorphic to $x(x-1)+y^2z=0$.
There is a surjective \'etale morphism from $\mathbb A^2$ onto each of these surfaces
\cite[Corollary~1.2]{Ada26}.
We do not know whether they have an \'etale morphism to the plane (\cref{q:etale}).

\subsection{The main inequality}\label{subsec:inequality-intro}
\Cref{thm:fibers,thm:exact} are proved with the inequality $\sum_p\beta_p<2$.
We now define the number $\beta_p$, which is computed in a completion.
Let $\bar C$ be the smooth projective curve that contains $C$ as an open subset.
Let $V$ be a smooth projective surface that contains $S$ as an open subset, with a morphism
$\bar\rho\colon V\to\bar C$ that extends $\rho$.
The complement $V\setminus S$ is the union of a section $T$ of $\bar\rho$ and of
components of fibers of $\bar\rho$ (\cref{lem:boundary}).
Let $D_p$ be the set of components of $\bar\rho^*(p)$ in $V\setminus S$, and let $F'_p$
be the component of $\bar\rho^*(p)$ that meets $T$.
\Cref{fig:completion} shows an example.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw[line width=9pt,black!15,line cap=round] (2.0,4.7)--(3.2,2.9);
\draw[line width=9pt,black!15,line cap=round] (3.4,3.4)--(1.6,2.0);
\draw[very thick] (0.3,4.2)--(8.7,4.2) node[right] {$T$};
\draw[very thick] (2.0,4.7)--(3.2,2.9);
\node[left] at (1.95,4.7) {$F'_p$};
\draw[very thick] (3.4,3.4)--(1.6,2.0);
\node[left] at (1.5,2.0) {$E$};
\node at (1.0,3.75) {$D_p$};
\draw[thin] (1.3,3.75)--(2.42,3.85);
\draw[dashed] (1.5,2.6)--(3.0,0.9) node[right] {$\Gamma_1$};
\draw[dashed] (2.3,3.0)--(4.3,2.2) node[right] {$\Gamma_2$};
\draw[dashed] (7,4.7)--(7,0.9) node[right] {$\ell$};
\node at (5.6,2.6) {$S$};
\draw[->] (4.5,0.6)--(4.5,-0.1) node[midway,right] {$\bar\rho$};
\draw (0.3,-0.5)--(8.7,-0.5) node[right] {$\bar C$};
\fill (2.5,-0.5) circle (2pt) node[below] {$p$};
\fill (7,-0.5) circle (2pt);
\end{tikzpicture}
\caption{A completion $V$ of $S$.
The solid curves lie in $V\setminus S$: the section $T$ and the set $D_p=\{F'_p,E\}$ of
components of $\bar\rho^*(p)$, which is shaded.
The dashed curves meet $S$: the closures of the components $\Gamma_1$ and $\Gamma_2$ of
$\rho^*(p)$, and a general fiber $\ell$ of $\bar\rho$.}
\label{fig:completion}
\end{figure}

\begin{definition}\label{def:betaintro}
If $D_p$ is empty, put $\beta_p=0$.
Otherwise let $G_p$ be the $\mathbb Q$-divisor supported on $D_p$ such that
$G_p\cdot F'_p=-1$ and $G_p\cdot E=0$ for the other components $E$ of $D_p$, and put
\[
\beta_p=(K_V+T)\cdot G_p,
\]
where $K_V$ is a canonical divisor of $V$.
\end{definition}
The divisor $G_p$ exists and is unique, because the intersection matrix of $D_p$ is
negative definite.
The number $\beta_p$ does not depend on $V$ (\cref{prop:independence}).
It is nonnegative, and it is $0$ if and only if the fiber $\rho^*(p)$ is reduced and
irreducible (\cref{prop:positive}).

\begin{theorem}\label{thm:inequality}
Let $S$ be a smooth affine surface with trivial canonical bundle, and let
$\rho\colon S\to C$ be an $\mathbb A^1$-fibration onto a smooth projective curve $C$.
Then $C$ is isomorphic to $\mathbb P^1$, and
\[
\sum_{p\in C}\beta_p<2 .
\]
\end{theorem}
We say that the fiber over $p$ \emph{contributes} $\beta_p$ to this inequality.
If $C$ has genus $g$, the divisor $T+\sum_pG_p$ has self-intersection number
$2-2g-\sum_p\beta_p$ and is orthogonal to the components of all $D_p$, and an affine
complement forces this number to be positive.
Since every $\beta_p$ is nonnegative, this gives $g=0$ and $\sum_p\beta_p<2$.

To apply the inequality, we bound $\beta_p$ from below by a number $\delta_p$ that depends
only on the multiplicities of the components of the fiber (\cref{thm:lowerbound}).
It is $1-1/k$ for a reduced fiber with $k$ components, and at least $1+(m-2)/m^2$ for a
fiber with a component of multiplicity $m\ge2$.
\Cref{thm:fibers} follows from $\sum_p\delta_p<2$.
The bound is attained for every $m$ (\cref{thm:examples}(b)).
To prove the bound, we compare $\beta_p$ with the orders at $p$ of the leading coefficients of
regular functions near the fiber (\cref{prop:formula}), which do not depend on a
completion.

For \cref{thm:exact}, we show that every singular fiber contributes at least $1$ if the
form is exact, so that at most one fiber is singular.
A residue computation then shows that an $\mathbb A^1$-bundle over $\mathbb P^1$ with an
exact nowhere vanishing $2$-form is not affine.

\subsection{Relation to earlier work}\label{subsec:earlier}
\emph{Known restrictions.}
The restrictions on singular fibers that we know in the literature concern only multiple
fibers.
An $\mathbb A^1$-fibration over $\mathbb P^1$ on a smooth affine surface whose coordinate
ring is contained in a polynomial ring has at most three multiple fibers, with Platonic
multiplicities \cite[Chapter~I, Theorem~4.11.1, pp.~87--88]{M81}.
The same holds for a surface with finite fundamental group \cite[Lemma~1.4]{M05}, and a
surface with trivial Makar-Limanov invariant has at most two multiple fibers
\cite[Lemma~2.6.6]{GMM}.
These results rest on hypotheses other than the triviality of the canonical bundle, and they
do not restrict reduced fibers.
We have not found in the literature the number $\beta_p$, the inequality of
\cref{thm:inequality} for reducible fibers, the description of $\beta_p$ by leading
coefficients (\cref{thm:meaning}) or the bound $\beta_p\ge\delta_p$ (\cref{thm:lowerbound}).

\emph{Sources of the proofs.}
The proof of \cref{thm:inequality} extends an argument of Miyanishi for irreducible
fibers \cite[Section~2.5]{M04}.
His lecture notes treat three irreducible multiple fibers with the divisor $T+\sum_pG_p$
and leave one case to a conjecture that compares a coefficient of this divisor with one of
the canonical divisor \cite[Conjecture~2.5.8]{M04}.
\Cref{cor:platonic} covers that case (\cref{rem:lecture}).
Fujita defines the bark of a chain of rational curves by the same intersection numbers as
$G_p$ \cite[(6.12)]{F82}.
In his definition the end component called the tip plays the role of $F'_p$.
The residue computation in the proof of \cref{thm:exact} is the main step of a theorem of
Kumar, Murthy and Nori on the complement of the diagonal in $\mathbb P^1\times\mathbb P^1$
\cite[Theorem~1.3]{W97}.
\Cref{sec:exact} compares our computation with their proof.

\emph{Surfaces that contain the plane.}
In \cref{thm:exact}, let $\rho^{-1}(p)$ be the singular fiber.
Then $S\setminus\rho^{-1}(p)\cong\mathbb A^2$, so $S$ is the plane with the curve
$\rho^{-1}(p)$ added.
Wright showed that a counterexample to the plane Jacobian conjecture gives a surface of a
similar shape \cite[Theorem~4.3]{W97}.
It is a normal affine surface $S_W$ containing $\mathbb A^2$, with the following
properties.
The complement $\Gamma_W=S_W\setminus\mathbb A^2$ is a rational curve, which is the
support of a fiber of a morphism $S_W\to\mathbb P^1$.
There is a morphism $\varphi\colon S_W\to\mathbb A^2$ whose restriction to $\mathbb A^2$ is
\'etale.
\Cref{thm:exact} does not apply to $S_W$, because $S_W$ need not be smooth and $\varphi$ is
known to be \'etale only on $\mathbb A^2$.
In \cref{thm:exact}, every component of $\rho^*(p)$ has multiplicity at least $2$.
For $S_W$ it is not known whether $\Gamma_W$ has multiplicity $1$ in its fiber
\cite[p.~605]{W97}.

\emph{Sphere-like surfaces.}
If the singular fiber in \cref{thm:exact} is irreducible, then $S$ is sphere-like in the
sense of Borisov, Gabber and Vasiu.
These are the connected normal affine surfaces that contain the plane as an open subset with an
irreducible complement \cite[Definition~2.10]{BGV}.
They show that the sphere-like surfaces are the connected normal affine surfaces with an
$\mathbb A^1$-fibration over $\mathbb P^1$ whose fibers are irreducible and of which at
most one is not reduced \cite[Corollary~11.5]{BGV}.
The hypersurface $x(x-1)+y^2z=0$ is among their examples \cite[Example~20.6]{BGV}.
They do not consider the exactness of the $2$-form.

\emph{Single nonreduced fibers.}
A single nonreduced fiber also occurs when the $2$-form is not exact.
Dubouloz shows that the complement $S_\Delta$ of the diagonal $\Delta$ in
$\mathbb P^1\times\mathbb P^1$ carries $\mathbb A^1$-fibrations over $\mathbb P^1$ with a
single nonreduced fiber of any multiplicity \cite{D22}.
The canonical bundle of $S_\Delta$ is trivial, but its nowhere vanishing $2$-forms are not
exact.
So $S_\Delta$ is not isomorphic to the hypersurface $x(x-1)+y^2z=0$, which carries an
exact one (\cref{rem:diagonal}).

\subsection{Organization}
\Cref{sec:boundary} describes the boundary of a completion, defines $\beta_p$ and proves
\cref{thm:inequality}.
\Cref{sec:setting} normalizes fiber coordinates by the $2$-form, defines leading
coefficients and proves that $\beta_p$ is at most the minimum in \cref{thm:meaning}.
\Cref{sec:reduced} treats the components of multiplicity $1$ and computes $\beta_p$ for
reduced fibers.
\Cref{sec:multiple} treats the components of higher multiplicity and proves
the lower bound $\beta_p\ge\delta_p$, \cref{thm:meaning}, \cref{thm:fibers} and
\cref{cor:platonic}.
\Cref{sec:exact} proves \cref{thm:exact}.
\Cref{sec:examples} constructs the examples and proves \cref{thm:examples}.
\Cref{sec:questions} states three open questions.

\subsection{Notation}\label{subsec:notation}
All varieties are defined over $\mathbb C$, and points are closed points.
We write $T_C$ for the tangent bundle of a smooth curve $C$, and $v_p$ for the order at $p$
of a rational function or of a rational section of a line bundle on $C$.
A bar denotes the completion of the base curve, the extension of the fibration, and the
closure in $V$ of a curve on $S$.
A tilde denotes an object on the cyclic cover of \cref{subsec:cover}.
\Cref{tab:notation} lists the symbols that keep their meaning throughout the paper.

\begin{longtable}{@{}l>{\raggedright\arraybackslash}p{0.56\textwidth}l@{}}
\caption{Symbols with a fixed meaning.}\label{tab:notation}\\
\toprule
Symbol & Meaning & Defined in \\
\midrule
\endfirsthead
\multicolumn{3}{@{}l}{\tablename~\thetable{} (continued)}\\
\toprule
Symbol & Meaning & Defined in \\
\midrule
\endhead
\bottomrule
\endlastfoot
$S$, $C$, $\rho$ & smooth affine surface, smooth curve, $\mathbb A^1$-fibration $S\to C$ & \cref{sec:intro} \\
$p$; $\Gamma_j$, $\mu_j$ & point of $C$; components of $\rho^*(p)$ and their multiplicities & \cref{subsec:results} \\
$\bar C$, $V$, $\bar\rho$, $D$ & smooth projective curve containing $C$; completion of $(S,\rho)$; its morphism to $\bar C$; boundary $V\setminus S$ & \cref{def:completion} \\
$T$ & the section of $\bar\rho$ in $D$ & \cref{lem:boundary} \\
$D_p$, $F'_p$, $o_p$ & components of $\bar\rho^*(p)$ in $D$; the one that meets $T$; the point $T\cap F'_p$ & \cref{lem:boundary} \\
$G_p$, $\beta_p$ & $\mathbb Q$-divisor on $D_p$; the number $(K_V+T)\cdot G_p$ & \cref{def:betaintro} \\
$N_p$, $\alpha_p$ & negative of the intersection matrix of $D_p$; the number $T\cdot G_p$ & \cref{subsec:beta} \\
$A$ & the divisor $T+\sum_pG_p$ & \cref{lem:square} \\
$\delta_p$ & lower bound of $\beta_p$ given by the multiplicities & \cref{def:delta} \\
$Y$ & smooth surface with trivial canonical bundle, target of an \'etale morphism from $S$ & \cref{sec:intro} \\
$\omega$, $\theta$ & nowhere vanishing regular $2$-form; regular $1$-form with $\omega=d\theta$ & \cref{subsec:results} \\
$u$; $y$; $w$, $w_i$ & local coordinate of $C$ at $p$; coordinate of the generic fiber; fiber coordinates with $\omega=du\wedge dw$ & \cref{sec:setting} \\
$f$, $a_n$ & regular function; its leading coefficient, where $n$ is the fiber degree of $f$ & \cref{def:degree} \\
$Z_f$ & closure in $V$ of the divisor of $f$ on $\rho^{-1}(U)$ & \cref{prop:formula} \\
$h_{ij}$, $\eta_p$ & order of the pole of $w_i-w_j$ at $p$; the minimum \eqref{eq:game} for the matrix $(h_{ij})$ & \cref{sec:reduced} \\
$t$, $m$ & coordinate on the cyclic cover of degree $m$, with $t^m=u$ & \cref{subsec:cover} \\
\end{longtable}

\subsection{AI disclosure}
The results and proofs were obtained primarily with the help of GPT-6.3 Astra,
Claude Fable 5.2 and Claude Opus 5.5.
AI tools also assisted with the literature search, writing and review.
\section{The boundary of a completion}\label{sec:boundary}

This section attaches to every fiber of an $\mathbb A^1$-fibration a number $\beta_p$,
computed on the boundary of a smooth completion.
For a surface with torsion canonical class over a base of genus $g$, the sum of these
numbers is less than $2-2g$ (\cref{thm:beta}).

An $\mathbb A^1$-fibration $\rho\colon S\to C$ on a smooth affine surface is an affine
morphism, because $S$ is affine and $C$ is separated.
We identify rational functions and $1$-forms on $C$ with their pull-backs to $S$ by $\rho$.
The function fields of $C$ and $S$ are $\mathbb C(C)$ and $\mathbb C(S)$.

\begin{lemma}\label{lem:complement}
Let $S$ be a smooth affine surface, and let $S'$ be the complement in $S$ of finitely many
curves.
Then $S'$ is affine.
\end{lemma}

\begin{proof}
Each curve is locally principal on the smooth surface $S$.
So the inclusion $S'\to S$ is an affine morphism, and $S'$ is affine.
\end{proof}

\begin{lemma}\label{lem:fibers}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface.
\begin{enumerate}
\item Every fiber of $\rho$, with its reduced structure, is a disjoint union of curves
isomorphic to $\mathbb A^1$.
\item There is a nonempty open subset $C_0$ of $C$ such that $\rho^{-1}(C_0)$ is isomorphic
to $C_0\times\mathbb A^1$ over $C_0$.
\end{enumerate}
\end{lemma}

Part (a) is \cite[Lemma~2.1.2(1)]{M24} if $C$ is affine.
Let $F$ be a fiber of $\rho$ over a point $p$ of $C$.
If $C$ is projective, choose a point $c\ne p$ of $C$.
Then $S\setminus\rho^{-1}(c)$ is affine by \cref{lem:complement}, and the lemma applies to
the restriction of $\rho$ over $C\setminus\{c\}$.

Part (b) follows from a lemma of Kambayashi and Miyanishi.
The morphism $\rho$ is affine and flat, because $S$ is integral and dominates the smooth
curve $C$.
Its general fibers are isomorphic to $\mathbb A^1$.
In characteristic zero, the generic fiber is then isomorphic to the affine line over
$\mathbb C(C)$ \cite[Lemma~2.2]{KM78}.
An isomorphism of the generic fiber with the affine line extends over a nonempty open
subset of $C$, because $\rho$ is of finite type.

\subsection{Completions}\label{subsec:completions}
We complete the surface and the fibration, and we show that the boundary consists of a
section and of parts of finitely many fibers.
We use the intersection pairing on a smooth projective surface
\cite[Chapter~V, Theorem~1.1]{Hartshorne}.
Two effective divisors without common components have a nonnegative intersection number,
which is the sum of their local intersection numbers
\cite[Chapter~V, Proposition~1.4]{Hartshorne}.
The intersection number is positive if the two divisors meet.

\begin{definition}\label{def:completion}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface, and let
$\bar C$ be the smooth projective curve that contains $C$ as an open subset.
A \emph{completion} of $(S,\rho)$ is a smooth projective surface $V$ that
contains $S$ as an open subset, together with a morphism $\bar\rho\colon V\to\bar C$ whose
restriction to $S$ is $\rho$.
The \emph{boundary} of $V$ is the reduced closed subset $D=V\setminus S$.
\end{definition}

Completions exist.
Indeed, embed $S$ in an affine space, and let $V'$ be the closure of the graph of $\rho$
in the product of the projective space and $\bar C$.
It is a projective variety.
It contains the graph of $\rho$, which is isomorphic to $S$, as an open subset.
Blow-ups with smooth centers in the complement of the graph make $V'$ a smooth projective
surface \cite[Section~1.2, p.~12]{GMM}, and the projection to $\bar C$ makes it a completion.

\begin{lemma}\label{lem:nef}
Let $V$ be a smooth projective surface, and let $D$ be a reduced curve on $V$, with
irreducible components $D_1,\dots,D_I$, whose complement $S=V\setminus D$ is affine.
Then there is an effective nef divisor $B=\sum_l\gamma_lD_l$ with $\gamma_l>0$ for
$l=1,\dots,I$.
Every effective nef divisor $\sum_l\gamma_lD_l$ with all $\gamma_l>0$ has a positive
self-intersection number.
\end{lemma}

\begin{proof}
The idea is that $D$ is the support of an effective ample divisor.
By \cite[Lemma~2.1.1]{M24}, there is an effective ample divisor $B$ on $V$ whose support
is $D$.
It is nef, and all its coefficients are positive.
Now let $B'=\sum_l\gamma_lD_l$ be an effective nef divisor with all $\gamma_l>0$, and choose
an integer $n>0$ such that $nB'-B$ is effective.
Then $B'\cdot(nB'-B)\ge0$, because $B'$ is nef, and $B'\cdot B>0$, because $B$ is ample and
$B'\ne0$.
Hence $nB'^2\ge B'\cdot B>0$.
\end{proof}

\Cref{lem:affine} gives a criterion for $V\setminus D$ to be affine.
We use it in \cref{prop:converse} and in \cref{sec:examples}.

\begin{lemma}\label{lem:affine}
Let $V$ be a smooth projective surface, and let $D$ be a reduced curve on $V$ with
irreducible components $D_1,\dots,D_I$. Suppose that every irreducible curve on $V$ meets
$D$, and that there are positive integers $\gamma_1,\dots,\gamma_I$ for which the divisor
$H=\sum_l\gamma_lD_l$ satisfies $H\cdot D_l>0$ for $l=1,\dots,I$.
Then $H$ is ample and $V\setminus D$ is affine.
\end{lemma}

\begin{proof}
We have $H^2=\sum_l\gamma_l(H\cdot D_l)>0$. Let $\Theta$ be an irreducible curve on $V$.
If $\Theta$ is a component of $D$, then $H\cdot\Theta>0$ by hypothesis.
Otherwise $H\cdot\Theta=\sum_l\gamma_l(D_l\cdot\Theta)$, where every term is nonnegative and
the term of $D_l$ is positive if $D_l$ meets $\Theta$. Since $\Theta$ meets $D$, again
$H\cdot\Theta>0$. By the Nakai--Moishezon criterion \cite[Chapter~V, Theorem~1.10]{Hartshorne},
$H$ is ample.
Hence a positive multiple $nH$ is very ample.
It embeds $V$ in a projective space, and $D$ is the intersection of $V$ with a hyperplane.
So $V\setminus D$ is closed in an affine space, and it is affine.
\end{proof}

A \emph{$\mathbb P^1$-fibration} is a surjective morphism $\bar\rho\colon V\to\bar C$ from a
smooth projective surface onto a smooth projective curve whose general fiber is
isomorphic to $\mathbb P^1$.
For a $\mathbb P^1$-fibration, the support of every fiber is connected, and every reducible
fiber is a tree of smooth rational curves \cite[Lemma~1.4.2(1)]{GMM}.
All fibers of $\bar\rho$ are numerically equivalent.
Indeed, the graph of $\bar\rho$ is an effective Cartier divisor on $V\times\bar C$ that is
flat over $\bar C$ \cite[Chapter~III, Proposition~9.7]{Hartshorne}.
Its restriction to $V\times\{c\}$ is $\bar\rho^*(c)$ for every point $c$ of $\bar C$.
So the fibers form an algebraic family of divisors
\cite[Chapter~III, Example~9.8.5]{Hartshorne}, and any two of them are numerically
equivalent \cite[Chapter~V, Exercise~1.7(c)]{Hartshorne}.
In particular, $\bar\rho^*(c)\cdot\Theta=0$ for every point $c$ of $\bar C$ and every
irreducible curve $\Theta$ in a fiber, because $\Theta$ is disjoint from the other fibers.
A general fiber $\ell$ is a smooth rational curve with $\ell^2=0$, so $K_V\cdot\ell=-2$ by
the adjunction formula \cite[Chapter~V, Proposition~1.5]{Hartshorne}.

\begin{lemma}[Zariski's lemma]\label{lem:zariski}
Let $\bar\rho\colon V\to\bar C$ be a $\mathbb P^1$-fibration, and let $F$ be a fiber of
$\bar\rho$.
Then the intersection matrix of every proper subset of the set of components of $F$ is
negative definite.
\end{lemma}

\begin{proof}
Write $F=\sum_i\mu_iE_i$ with distinct components $E_i$ and multiplicities $\mu_i$, and let
$\lambda_i$ be real numbers.
Since $F\cdot E_i=0$, we have $\mu_iE_i^2=-\sum_{j\ne i}\mu_j(E_i\cdot E_j)$ for every $i$.
This gives
\[
\Bigl(\sum_i\lambda_i\mu_iE_i\Bigr)^2
=\sum_i\mu_i^2\lambda_i^2E_i^2+\sum_{i\ne j}\mu_i\mu_j\lambda_i\lambda_j(E_i\cdot E_j)
=-\frac12\sum_{i\ne j}\mu_i\mu_j(E_i\cdot E_j)(\lambda_i-\lambda_j)^2\le0 .
\]
If the square is $0$, then $\lambda_i=\lambda_j$ whenever $E_i$ meets $E_j$.
Hence all $\lambda_i$ are equal, because the support of $F$ is connected.
If moreover some $\lambda_i$ is $0$, then all are $0$.
So the square of a nonzero real combination of a proper subset of the components is
negative.
\end{proof}

\begin{lemma}\label{lem:boundary}
Let $V$ be a completion of an $\mathbb A^1$-fibration $\rho\colon S\to C$ on a
smooth affine surface, with boundary $D$ and morphism $\bar\rho\colon V\to\bar C$.
\begin{enumerate}
\item The morphism $\bar\rho$ is a $\mathbb P^1$-fibration.
\item The boundary $D$ is a curve.
Exactly one component $T$ of $D$ does not lie in a fiber of $\bar\rho$, and $T$ is a
section of $\bar\rho$.
For a point $p$ of $C$, let $D_p$ be the set of components of $\bar\rho^*(p)$ that lie
in $D$.
Then $D$ is the union of $T$, of the fibers over the points of $\bar C\setminus C$ and of
the curves of the sets $D_p$, and only finitely many $D_p$ are not empty.
\item Let $p$ be a point of $C$.
Exactly one component $F'_p$ of $\bar\rho^*(p)$ meets $T$.
The component $F'_p$ has multiplicity $1$ and meets $T$ transversally in one point $o_p$.
If $D_p$ is empty, then $\rho^*(p)$ is reduced and irreducible.
If $D_p$ is not empty, then $F'_p\in D_p$, the union of the curves of $D_p$ is
connected, and the intersection matrix of the components of $D_p$ is negative definite.
\end{enumerate}
\end{lemma}

For a rational surface $S$, this structure of the boundary appears in
\cite[Chapter~I, Lemma~4.4 and its proof, pp.~51--53]{M81}.

\begin{proof}
(a) The image of $\bar\rho$ is closed and contains $C$, so $\bar\rho$ is surjective.
For a point $c$ of $\bar C$, every component of $\bar\rho^{-1}(c)$ is a curve, because
$\bar\rho^{-1}(c)$ is the support of the effective divisor $\bar\rho^*(c)$.
The components of $D$ that lie in fibers lie over finitely many points.
For a point $c$ of $C$ outside this finite set, $D$ meets the fiber $\bar\rho^{-1}(c)$ in finitely
many points.
So $\bar\rho^{-1}(c)$ is the closure of $\rho^{-1}(c)$.
For general $c$, the fiber $\rho^{-1}(c)$ is isomorphic to $\mathbb A^1$ by
\cref{lem:fibers}(b), and so $\bar\rho^{-1}(c)$ is irreducible.
By generic smoothness \cite[Chapter~III, Corollary~10.7]{Hartshorne}, the fiber
$\bar\rho^*(c)$ is a smooth curve for general $c$.
This smooth curve contains $\mathbb A^1$ as a dense open subset, so it is isomorphic to
$\mathbb P^1$.

(b) Every irreducible component of $D$ has codimension $1$ in $V$
\cite[Lemma~2.1.1(i)]{M24}, so $D$ is a curve.

Let $C_1$ be the set of points $c$ of $C$ such that no component of $D$ lies in
$\bar\rho^{-1}(c)$, the curve $\bar\rho^{-1}(c)$ is isomorphic to $\mathbb P^1$ and
$\rho^{-1}(c)$ is isomorphic to $\mathbb A^1$.
The set $C_1$ contains a nonempty open subset of $C$, by the proof of (a).
For $c\in C_1$, the set $D\cap\bar\rho^{-1}(c)=\bar\rho^{-1}(c)\setminus\rho^{-1}(c)$ is a
single point $x_c$.
This point lies on a component of $D$ that is not contained in a fiber.
A component of $D$ that is not contained in a fiber maps onto $\bar C$, so it passes
through $x_c$ for every $c\in C_1$.
Two distinct curves have only finitely many common points.
Hence exactly one component $T$ of $D$ is not contained in a fiber.
By generic smoothness, applied to the normalization of $T$, the number of points of the
normalization over a general point $c$ is the degree of the morphism from $T$ to $\bar C$.
For general $c$ these points map to $x_c$, a nonsingular point of $T$, so there is only
one of them.
So the finite morphism from $T$ to the smooth curve $\bar C$ is birational, and hence an
isomorphism.
Thus $T$ is a section of $\bar\rho$.
Every other component of $D$ lies in a fiber.
The fibers over $\bar C\setminus C$ lie in $D$, because $S$ does not meet them.

(c) Since $T$ is a section, $T\cdot\bar\rho^*(p)=1$.
Write $\bar\rho^*(p)$ as the sum of its components $\Theta$ with multiplicities
$\mu_\Theta$.
In the sum $\sum_\Theta\mu_\Theta(T\cdot\Theta)=1$, every term is a nonnegative integer.
So exactly one component $F'_p$ meets $T$, its multiplicity is $1$, and $T\cdot F'_p=1$.
Hence $F'_p$ meets $T$ transversally in one point $o_p$.

Suppose that $D_p$ is empty.
The closure of a component of $\rho^{-1}(p)$ is a complete curve.
So it is not contained in the affine surface $S$, and it meets $D$ at a point of the fiber
over $p$.
Since $D_p$ is empty, this point is $o_p$, and $F'_p$ is the only component of
$\bar\rho^*(p)$ through $o_p$.
Hence $\bar\rho^*(p)=F'_p$, and $\rho^*(p)$ is reduced and irreducible.

Suppose that $D_p$ is not empty.
The boundary $D$ is connected \cite[Lemma~2.1.1(ii)]{M24}.
Let $\Xi$ be a connected component of the union of the curves of $D_p$.
The curve $\Xi$ lies in the fiber over $p$.
So it meets no curve of $D$ outside $D_p$ other than $T$.
The section $T$ meets this fiber only at $o_p$, which lies only on $F'_p$.
If $F'_p$ were not contained in $\Xi$, then $\Xi$ would be a connected component of $D$
different from $D$.
So every connected component contains $F'_p$.
Hence $F'_p\in D_p$, and the union of the curves of $D_p$ is connected.
The fiber $\rho^{-1}(p)$ is not empty, so $D_p$ does not contain all components of
$\bar\rho^*(p)$.
By \cref{lem:zariski}, the intersection matrix of the components of $D_p$ is negative
definite.
\end{proof}

A \emph{$(-1)$-curve} is a smooth rational curve with self-intersection number $-1$.

\begin{lemma}\label{lem:minusone}
Let $\bar\rho\colon V\to\bar C$ be a $\mathbb P^1$-fibration, and let $F$ be a reducible
fiber of $\bar\rho$.
Then some component of $F$ is a $(-1)$-curve.
If a component $E$ of multiplicity $1$ of $F$ is a $(-1)$-curve, then another
component of $F$ is a $(-1)$-curve.
\end{lemma}

Both assertions are \cite[Lemma~1.4.2, (2) and~(3)]{GMM}.

\begin{lemma}\label{lem:contraction}
Let $\bar\rho\colon V\to\bar C$ be a $\mathbb P^1$-fibration, and let $E$ be a $(-1)$-curve in
a fiber of $\bar\rho$.
Then there is a morphism $\chi\colon V\to V_1$ onto a smooth projective surface that
contracts $E$ to a point $o$, and $\chi$ is the blow-up of $V_1$ at $o$.
Moreover $\bar\rho=\bar\rho_1\circ\chi$ for a $\mathbb P^1$-fibration $\bar\rho_1\colon
V_1\to\bar C$.
\end{lemma}

\begin{proof}
The morphism $\chi$ exists by Castelnuovo's theorem
\cite[Chapter~V, Theorem~5.7]{Hartshorne}.
We show that $\bar\rho$ factors through $\chi$.
Let $U$ be an affine open neighborhood of $\bar\rho(E)$ in $\bar C$.
The complement of $\chi(\bar\rho^{-1}(U))$ in $V_1$ is the image of the closed set
$V\setminus\bar\rho^{-1}(U)$, which does not meet $E$.
This image is closed, because $\chi$ is proper.
So $\chi(\bar\rho^{-1}(U))$ is an open neighborhood $W_1$ of $o$, and $\chi^{-1}(W_1)$ is
$\bar\rho^{-1}(U)$.
The pull-back by $\bar\rho$ of a regular function on $U$ is regular on $\chi^{-1}(W_1)$.
So it defines a regular function on $W_1\setminus\{o\}$, which extends over $o$
\cite[Chapter~II, Proposition~6.3A]{Hartshorne}.
This gives a morphism from $W_1$ to $U$, which glues with $\bar\rho\circ\chi^{-1}$ on
$V_1\setminus\{o\}$.
The resulting morphism $\bar\rho_1$ is a $\mathbb P^1$-fibration, because its general fiber
is that of $\bar\rho$.
\end{proof}

\subsection{The number \texorpdfstring{$\beta_p$}{beta}}\label{subsec:beta}
We express $\beta_p$ by the intersection matrix of the boundary components in the fiber
over $p$, and we show that it does not depend on the completion and vanishes exactly at
the fibers that are reduced and irreducible.

Let $V$ be a completion of an $\mathbb A^1$-fibration $\rho\colon S\to C$ on a
smooth affine surface, with the notation of \cref{lem:boundary}, and let $p$ be a point
of $C$.
The divisor $G_p$ and the number $\beta_p$ are those of \cref{def:betaintro}.
If $D_p$ is not empty, let $N_p$ be the negative of the intersection matrix of the
components of $D_p$.
The matrix $N_p$ is positive definite by \cref{lem:boundary}(c), so $G_p$ exists and is
unique.
We put $\alpha_p=T\cdot G_p$ if $D_p$ is not empty, and $\alpha_p=0$ otherwise.
We index the rows and columns of $N_p$ by the components of $D_p$.
The coefficient of a component $E$ in $G_p$ is the entry $(N_p^{-1})_{EF'_p}$.
Hence $\alpha_p=(N_p^{-1})_{F'_pF'_p}$.
Every component $E$ of $D_p$ is a smooth rational curve, because the fiber over $p$ is
reducible \cite[Lemma~1.4.2(1)]{GMM}.
So $K_V\cdot E=-2-E^2$ by the adjunction formula, and
\begin{equation}\label{eq:beta}
\beta_p=\sum_{E\in D_p}(N_p^{-1})_{EF'_p}\,(-2-E^2)+\alpha_p .
\end{equation}

All entries of $N_p^{-1}$ are positive.
Indeed, let $\lambda$ be a real vector, indexed by the components of $D_p$, such that the
entries of $N_p\lambda$ are nonnegative.
Write $\lambda=\lambda^+-\lambda^-$, where $\lambda^+$ and $\lambda^-$ have nonnegative
entries and disjoint supports.
The off-diagonal entries of $N_p$ are nonpositive, so
$(\lambda^-)^{\mathsf T}N_p\lambda^-\le(\lambda^-)^{\mathsf T}N_p\lambda^+\le0$.
Since $N_p$ is positive definite, $\lambda^-=0$.
If moreover $\lambda_E=0$ for some $E$, then
$0\le(N_p\lambda)_E=\sum_{E'\ne E}(N_p)_{EE'}\lambda_{E'}\le0$.
So $\lambda_{E'}=0$ for every component $E'$ that meets $E$, and $\lambda=0$, because
$D_p$ is connected.
Applied to the columns of $N_p^{-1}$, this shows that their entries are positive.
So all coefficients of $G_p$ are positive.

Let $Z_p$ be the $\mathbb Q$-divisor supported on $D_p$ with
$Z_p\cdot E=(K_V+2T)\cdot E$ for every $E\in D_p$.
Then the coefficient of $F'_p$ in $Z_p$ is $-\alpha_p-\beta_p$, by the following computation.
On the one hand, $Z_p\cdot G_p$ is minus the coefficient of $F'_p$ in $Z_p$, by the
definition of $G_p$.
On the other hand, $Z_p\cdot G_p=(K_V+2T)\cdot G_p=\beta_p+\alpha_p$, because $G_p$ is
supported on $D_p$.
Hence
\begin{equation}\label{eq:coefficient}
Z_p=-(\alpha_p+\beta_p)F'_p+(\text{a combination of the other components of }D_p).
\end{equation}

\begin{proposition}\label{prop:independence}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface, and let
$p$ be a point of $C$.
Then $\beta_p$ does not depend on the completion of $(S,\rho)$.
\end{proposition}

\begin{proof}
The idea is to connect two completions by blow-ups of points of the boundary,
and to follow $G_p$ through one blow-up.
Let $V$ and $V'$ be completions.
The graph of the identity of $S$ is an open subset of its closure in $V\times V'$.
Blow-ups with smooth centers in the complement of the graph make this closure a smooth
projective surface $V''$ \cite[Section~1.2, p.~12]{GMM}, with morphisms $V''\to V$ and
$V''\to V'$ that restrict to the identity of $S$.
The preimage of $S$ under $V''\to V$ is $S$, because the graph is closed in $S\times V'$.
By \cite[Chapter~V, Corollary~5.4]{Hartshorne}, the morphism $V''\to V$ is a composite of
blow-ups of points.
The centers lie over $D$, because this morphism is an isomorphism over $S$.
So every intermediate surface contains $S$, and with the composite to $\bar C$ it is a
completion.
The same holds for $V''\to V'$.
It therefore suffices to compare a completion $V$ with its blow-up
$\chi\colon\widehat V\to V$ at a point $o$ of $D$.
Let $E_0$ be the exceptional curve.
Then $E_0^2=-1$ and $K_{\widehat V}=\chi^*K_V+E_0$.
For divisors $X$ and $X'$ on $V$, we have $\chi^*X\cdot\chi^*X'=X\cdot X'$ and
$\chi^*X\cdot E_0=0$.
The proper transform of a curve is its pull-back minus a multiple of $E_0$, and the
multiple is $1$ for a curve through $o$ that is smooth at $o$
\cite[Chapter~V, Propositions~3.2, 3.3 and~3.6]{Hartshorne}.
We write $\widehat T$, $\widehat G_p$ and $\widehat\beta_p$ for the section, the divisor
and the number of \cref{def:betaintro} on $\widehat V$.

\emph{The case $o\notin T$.}
Then $\widehat T=\chi^*T$.
If $o$ does not lie over $p$, the fiber over $p$ is unchanged, and
$\widehat G_p=\chi^*G_p$.
If $o$ lies over $p$, it lies on a curve of $D_p$.
Then the boundary components of $\widehat V$ in the fiber over $p$ are $E_0$ and the
proper transforms of the components of $D_p$.
The component meeting $\widehat T$ is the proper transform of $F'_p$.
The divisor $\chi^*G_p$ is supported on these curves.
The intersection number of $\chi^*G_p$ with the proper transform of $E$ is $G_p\cdot E$,
and with $E_0$ it is $0$.
So $\widehat G_p=\chi^*G_p$ again.
In both cases $\widehat\beta_p=(\chi^*K_V+E_0+\chi^*T)\cdot\chi^*G_p=\beta_p$.

\emph{The case $o\in T$.}
Then $\widehat T=\chi^*T-E_0$.
If $o$ does not lie over $p$, then $\widehat G_p=\chi^*G_p$, and
$\widehat\beta_p=\beta_p$ as before, because $E_0\cdot\chi^*G_p=0$.
Let $o$ lie over $p$, so that $o=o_p$.
Then $E_0$ is a component of the fiber over $p$ in the boundary of $\widehat V$, and it is
the component meeting $\widehat T$.
If $D_p$ is empty, then $\widehat G_p=E_0$, and
$\widehat\beta_p=(K_{\widehat V}+\widehat T)\cdot E_0=-1+1=0$.
Otherwise consider $\chi^*G_p+E_0$.
The proper transform of $E\in D_p$ meets $E_0$ only if $E=F'_p$, because $F'_p$ is the only
component through $o_p$.
So the intersection number of $\chi^*G_p+E_0$ with this proper transform is
$G_p\cdot E+1=0$ for $E=F'_p$ and $G_p\cdot E=0$ for $E\ne F'_p$.
The intersection number of $\chi^*G_p+E_0$ with $E_0$ is $-1$.
So $\widehat G_p=\chi^*G_p+E_0$, and
\[
\widehat\beta_p=(\chi^*K_V+\chi^*T)\cdot(\chi^*G_p+E_0)=(K_V+T)\cdot G_p=\beta_p .
\]
\end{proof}

\begin{proposition}\label{prop:positive}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface, and let
$p$ be a point of $C$.
Then $\beta_p\ge0$, with equality if and only if $\rho^*(p)$ is reduced and irreducible.
\end{proposition}

\begin{proof}
Let $V$ be a completion.
We may assume that no component of $D_p$ is a $(-1)$-curve.
Indeed, suppose that a component of $D_p$ is a $(-1)$-curve.
Its contraction gives a smooth projective surface, through which $\bar\rho$ factors, by
\cref{lem:contraction}.
The new surface is a completion, because the contracted curve lies in $D$.
By \cref{prop:independence}, $\beta_p$ does not change.
After finitely many contractions, no component of $D_p$ is a $(-1)$-curve.

Suppose that $D_p$ is not empty.
Every component $E$ of $D_p$ has $E^2<0$ by \cref{lem:boundary}(c).
The curve $E$ is smooth and rational and not a $(-1)$-curve, so $E^2\le-2$.
Since the entries of $N_p^{-1}$ are positive, \eqref{eq:beta} gives $\beta_p\ge\alpha_p>0$.
Suppose that $D_p$ is empty.
Then $\beta_p=0$, and $\rho^*(p)$ is reduced and irreducible by \cref{lem:boundary}(c).

It remains to show that $D_p$ is empty if $\rho^*(p)$ is reduced and irreducible.
Suppose that $\rho^*(p)$ is reduced and irreducible and that $D_p$ is not empty.
Then the fiber $\bar\rho^*(p)$ is reducible, and none of its $(-1)$-curves is in $D_p$.
The only component of $\bar\rho^*(p)$ that is not in $D_p$ is the closure of
$\rho^{-1}(p)$, and its multiplicity is $1$.
By \cref{lem:minusone}, this closure is a $(-1)$-curve, and another component of
$\bar\rho^*(p)$ is a $(-1)$-curve.
This other component lies in $D_p$, a contradiction.
\end{proof}

\subsection{The inequality}\label{subsec:inequality}
We prove the inequality $\sum_p\beta_p<2-2g$ (\cref{thm:beta}) and a converse that
characterizes the affine complements (\cref{prop:converse}).
Both use the divisor $A=T+\sum_pG_p$, which is orthogonal to the boundary components in the
fibers.
\Cref{thm:beta} contains \cref{thm:inequality}, because a trivial canonical class is torsion
and every $\beta_p$ is nonnegative (\cref{prop:positive}).
The computation of $A^2$ and the inequality $A^2>0$ are stated in \cref{lem:square}, for
data that need not come from an $\mathbb A^1$-fibration.

\begin{lemma}\label{lem:square}
Let $\bar\rho\colon V\to C$ be a $\mathbb P^1$-fibration onto a smooth projective curve $C$
of genus $g$, with a section $T$.
For every point $p$ of $C$, let $F'_p$ be the component of $\bar\rho^*(p)$ that meets $T$.
Let $D_p$ be a proper subset of the set of components of $\bar\rho^*(p)$ such that $D_p$ is
empty or contains $F'_p$, and the union of its curves is connected.
Suppose that $D_p$ is empty for all but finitely many $p$.
Put $D=T\cup\bigcup_pD_p$ and $S=V\setminus D$.
Define $G_p$, $\alpha_p$ and $\beta_p$ as in \cref{def:betaintro} and \cref{subsec:beta}
(all three are $0$ if $D_p$ is empty), and put $A=T+\sum_pG_p$.
Then the following hold.
\begin{enumerate}
\item $A\cdot E=0$ for every component $E$ of every $D_p$, and $A^2=T^2+\sum_p\alpha_p$.
\item Suppose that a positive multiple of $K_V$ is linearly equivalent to a divisor
supported on $D$.
This holds if the canonical class of $S$ is torsion in $\operatorname{Pic}(S)$.
Then
\[
A^2=2-2g-\sum_p\beta_p .
\]
\item If $S$ is affine, then $A^2>0$.
\end{enumerate}
\end{lemma}

\begin{proof}
The definitions make sense.
Indeed, $T\cdot\bar\rho^*(p)=1$, so the proof of \cref{lem:boundary}(c) shows that $F'_p$ is
unique and has multiplicity $1$.
The intersection matrix of the components of $D_p$ is negative definite by
\cref{lem:zariski}.
The entries of $N_p^{-1}$ are positive, because $D_p$ is connected.
The proofs of \eqref{eq:beta} and \eqref{eq:coefficient} use only these facts, so both
formulas hold here.

(a) For $E\in D_p$, we have $A\cdot E=T\cdot E+G_p\cdot E=0$, by the definition of $G_p$.
Since every $G_p$ is supported on $D_p$, we get $A^2=A\cdot T=T^2+\sum_p\alpha_p$.

(b) The hypothesis on $K_V$ holds if the canonical class of $S$ is torsion.
Indeed, then some tensor power of the canonical bundle of $S$ has a nowhere vanishing
section.
As a rational section of the same power of the canonical bundle of $V$, it has a divisor
supported on $D$.

Under the hypothesis, $K_V$ is numerically equivalent to a $\mathbb Q$-divisor supported on $D$, which is the
union of $T$ and of the curves of the sets $D_p$.
The coefficient of $T$ in this $\mathbb Q$-divisor is $-2$, because a general fiber $\ell$
has $K_V\cdot\ell=-2$ and $T\cdot\ell=1$, and $\ell$ is disjoint from the curves of all
$D_p$.
So $K_V$ is numerically equivalent to $-2T+\sum_pZ_p$, with $\mathbb Q$-divisors $Z_p$
supported on $D_p$, almost all zero.
For $E\in D_p$, the divisors $Z_{p'}$ with $p'\ne p$ do not meet $E$, so
$Z_p\cdot E=(K_V+2T)\cdot E$.
By \eqref{eq:coefficient}, the coefficient of $F'_p$ in $Z_p$ is $-\alpha_p-\beta_p$.
The section $T$ meets only the component $F'_p$ of $D_p$, transversally in one point, so
\[
(K_V+2T)\cdot T=\sum_pZ_p\cdot T=-\sum_p(\alpha_p+\beta_p).
\]
The curve $T$ is isomorphic to $C$, so $K_V\cdot T+T^2=2g-2$ by the adjunction formula.
Subtracting this from the displayed equation gives
$T^2=2-2g-\sum_p(\alpha_p+\beta_p)$.
By (a), $A^2=T^2+\sum_p\alpha_p=2-2g-\sum_p\beta_p$.

(c) Let $B$ be the divisor of \cref{lem:nef}, and let $\gamma>0$ be its coefficient of $T$.
The $\mathbb Q$-divisor $B-\gamma A$ is the sum of $\mathbb Q$-divisors $B_p$ supported on
$D_p$.
Since $A\cdot B_p=0$ and $B_p\cdot B_{p'}=0$ for $p\ne p'$, we get
\[
0<B^2=\gamma^2A^2+\sum_pB_p^2\le\gamma^2A^2 ,
\]
where $B_p^2\le0$ by the negative definiteness of the intersection matrix of $D_p$.
Hence $A^2>0$.
\end{proof}

\begin{theorem}\label{thm:beta}
Let $S$ be a smooth affine surface whose canonical class is torsion in
$\operatorname{Pic}(S)$.
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration onto a smooth projective curve $C$ of
genus $g$, and let $V$ be a completion of $(S,\rho)$, with the notation of
\cref{lem:boundary} and \cref{def:betaintro}.
Put $G_p=0$ if $D_p$ is empty, and let $A=T+\sum_pG_p$.
Then the following hold.
\begin{enumerate}
\item $A\cdot E=0$ for every component $E$ of every $D_p$, and
\[
A^2=T^2+\sum_p\alpha_p=2-2g-\sum_p\beta_p .
\]
\item $\sum_{p\in C}\beta_p<2-2g$.
Hence $C$ is isomorphic to $\mathbb P^1$, and $\sum_p\beta_p<2$.
\end{enumerate}
\end{theorem}

\begin{proof}
The idea is that the torsion of the canonical class determines $A^2$, and that an effective
nef divisor $B$ with support $D$ has $B^2>0$, which forces $A^2>0$.
By \cref{lem:boundary}, $T$ is a section of $\bar\rho$, the boundary $D$ is the union of $T$
and of the curves of the sets $D_p$, and each $D_p$ is as in \cref{lem:square}.
Hence \cref{lem:square} applies to $V$, and (a) is \cref{lem:square}(a) and~(b).
Since $S$ is affine, \cref{lem:square}(c) gives $A^2>0$, which is the inequality
$\sum_p\beta_p<2-2g$.
Since $\beta_p\ge0$ for all $p$ by \cref{prop:positive}, we get $2-2g>0$, so $g=0$.
\end{proof}

\begin{remark}\label{rem:rational}
If the canonical bundle of $S$ is trivial, a short argument with locally nilpotent
derivations also shows that $C\cong\mathbb P^1$.
The vector field below is constructed in \cite[proof of Proposition~6.2]{KK17}.
An argument with the kernel of a locally nilpotent derivation and a complete base curve is
in \cite[Section~2.10, answer to Problem~5(2)]{GMM}.
We show that $C$ carries no nonzero regular $1$-form, which gives $g=0$.
Let $\omega$ be a nowhere vanishing regular $2$-form on $S$, and suppose that $C$ carries a
nonzero regular $1$-form $\eta$.
Since $\omega$ vanishes nowhere, there is a regular vector field $v$ on $S$ with
$\iota_v\omega=\rho^*\eta$.
Let $U$ be an open subset of $C$ with $\rho^{-1}(U)\cong U\times\mathbb A^1$, and let $z$ be
a fiber coordinate.
Then $v=b\,\partial/\partial z$ for a nonzero $b\in\mathcal O(U)$: if $\omega=\varepsilon\,du\wedge dz$
and $\eta=h\,du$ for a local coordinate $u$ on $U$, then $b=-h/\varepsilon$.
So $v$ is a nonzero locally nilpotent derivation of $\mathcal O(S)\subset\mathcal O(U)[z]$.
Its kernel consists of the regular functions on $S$ that are pull-backs of rational
functions on $C$.
These are constant, because $\rho$ maps $S$ onto the complete curve $C$.
By \cite[Lemma~2.2.1(3)]{GMM}, $\mathcal O(S)$ is then a polynomial ring in one variable,
which contradicts $\dim S=2$.
Hence $g=0$.
The argument gives no restriction on the singular fibers.
\end{remark}

\begin{proposition}\label{prop:converse}
Let $\bar\rho\colon V\to C$ be a $\mathbb P^1$-fibration onto a curve $C$ of genus $g$,
with a section $T$.
For every point $p$ of $C$, let $F'_p$ be the component of $\bar\rho^*(p)$ that meets $T$.
Let $D_p$ be a proper subset of the set of components of $\bar\rho^*(p)$ such that $D_p$ is
empty or contains $F'_p$, and the union of its curves is connected.
Suppose that $D_p$ is empty for all but finitely many $p$.
Put $D=T\cup\bigcup_pD_p$ and $S=V\setminus D$.
Define $\alpha_p$, $\beta_p$, $G_p$ and $A$ as in \cref{lem:square}.
Then $S$ is affine if and only if $A^2>0$ and $S$ contains no complete curve.
If the canonical class of $S$ is torsion, then $A^2=2-2g-\sum_p\beta_p$, and $S$ is affine if
and only if $\sum_p\beta_p<2-2g$ and $S$ contains no complete curve.
\end{proposition}

\begin{proof}
If the canonical class of $S$ is torsion, then $A^2=2-2g-\sum_p\beta_p$ by
\cref{lem:square}(b).
The last assertion follows from this formula and the first assertion.

Suppose that $S$ is affine.
Then $S$ contains no complete curve, because a regular function on a complete curve is
constant and $S$ is affine.
Moreover $A^2>0$ by \cref{lem:square}(c).

Conversely, suppose that $A^2>0$ and that $S$ contains no complete curve.
For every $p$ with $D_p$ not empty, let $R_p$ be the $\mathbb Q$-divisor supported on
$D_p$ with $R_p\cdot E=-1$ for every $E\in D_p$.
The coefficients of $R_p$ are the entries of $N_p^{-1}\mathbf 1$, where $\mathbf 1$ is the
vector with all entries $1$, and they are positive.
For a rational number $\varepsilon>0$, put $A_\varepsilon=A-\varepsilon\sum_pR_p$.
Then $A_\varepsilon\cdot E=\varepsilon$ for every $E\in D_p$, and
\[
A_\varepsilon\cdot T=A^2-\varepsilon\sum_p\bigl(N_p^{-1}\mathbf 1\bigr)_{F'_p} .
\]
Fix $\varepsilon$ so small that this number and all coefficients of $A_\varepsilon$ are
positive.
Some positive multiple of $A_\varepsilon$ is an integral divisor with positive coefficients,
and its intersection number with every component of $D$ is positive.
Every irreducible curve on $V$ meets $D$, because a curve that does not meet $D$ would be a
complete curve in $S$.
By \cref{lem:affine}, the surface $S$ is affine.
\end{proof}

\begin{remark}\label{rem:lecture}
The proofs of \cref{thm:beta} and \cref{prop:converse} follow \cite[Section~2.5]{M04}.
Miyanishi treats the case where the base is $\mathbb P^1$ and $T$ is the minimal section of
a Hirzebruch surface, with irreducible fibers of which three are multiple.
He defines the divisor $A$ by the same orthogonality to the boundary components in the
fibers.
The triviality of the canonical class is expressed by a linear relation among the
coefficients of the canonical divisor on the fiber components.
The affineness is expressed by an inequality that reads $A^2>0$ in the notation of
\cref{thm:beta}.

Let $\rho^*(p)=mF$ be a multiple fiber.
Miyanishi takes $V$ to be a blow-up of the Hirzebruch surface $\Sigma_n$ with minimal
section $M$, and he writes $K_V\sim-2M-(n+2)\ell+k\bar F+\cdots$ \cite[p.~117]{M04}, where
$M$ and $\ell$ denote the pull-backs to $V$ of the minimal section and of a general fiber.
The terms not written are supported on the components of $D_p$ other than $F'_p$ and on the
other singular fibers, so they are orthogonal to $G_p$.
He then reduces to the case $T=M$ \cite[p.~119]{M04}.
He writes $\alpha$ for the coefficient of $F'_p$ in $A$ \cite[Lemma~2.5.7]{M04}, so
$\alpha=\alpha_p=T\cdot G_p$.
We have $\bar F\cdot G_p=1/m$, because $\bar\rho^*(p)\cdot G_p=0$, $F'_p\cdot G_p=-1$ and
$G_p$ is orthogonal to the other components of $D_p$.
Hence $\beta_p=(K_V+T)\cdot G_p=-2\alpha+k/m+\alpha=k/m-\alpha$.
Miyanishi excludes the multiplicities $\{2,2,m\}$ with $m>5$, because he cannot prove an
inequality between $k$ and $\alpha m$, and he states it as
\cite[Conjecture~2.5.8]{M04}, printed there as $\alpha m>k$.
The rows of the table in \cite[Lemma~2.5.7]{M04} satisfy $k>\alpha m$.
In our notation $k>\alpha m$ is the inequality $\beta_p>0$, which holds by
\cref{prop:positive} because the fiber is not reduced.
The case $\{2,2,m\}$ itself is covered by \cref{cor:platonic}.
\end{remark}
\section{Fiber coordinates and leading coefficients}\label{sec:setting}

This section puts an $\mathbb A^1$-fibration with a nowhere vanishing $2$-form into a
standard form near a component of multiplicity $1$ of a fiber, and defines leading
coefficients.
The formula for their orders at a point of $C$ is \cref{prop:formula}.

Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface.
By the proof of \cref{lem:fibers}(b), its generic fiber is the affine line over
$\mathbb C(C)$.
Its coordinate ring is $\mathbb C(C)[y]$ for an element $y$ of $\mathbb C(S)$, which we
call a \emph{coordinate of the generic fiber}.
Over an open subset $U$ of $C$ with $\rho^{-1}(U)\cong U\times\mathbb A^1$ over $U$, the
second coordinate of this isomorphism is a \emph{fiber coordinate} over $U$.
Two coordinates $y$ and $y'$ of the generic fiber satisfy $y'=\varepsilon y+b$ with
$\varepsilon\in\mathbb C(C)^\times$ and $b\in\mathbb C(C)$.
Every regular function on $S$ lies in $\mathbb C(C)[y]$.

\begin{lemma}\label{lem:chart}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface with a
nowhere vanishing regular $2$-form $\omega$.
\begin{enumerate}
\item Suppose that every fiber of $\rho$ has a component of multiplicity $1$.
Choose a component of multiplicity $1$ in every fiber, and let $S^\circ$ be the complement in $S$ of the
other components of all fibers.
Then $S^\circ$ is affine, and the restriction $\rho^\circ\colon S^\circ\to C$ of $\rho$ is a
Zariski locally trivial $\mathbb A^1$-bundle.
It is trivial over every open subset of $C$ isomorphic to $\mathbb A^1$.
\item In (a), let $U$ be an open subset of $C$ over which $\rho^\circ$ is trivial, and
let $u$ be a regular function on $U$ whose differential vanishes nowhere on $U$.
Then there is a regular function $w$ on $(\rho^\circ)^{-1}(U)$ such that
$(\rho,w)\colon(\rho^\circ)^{-1}(U)\to U\times\mathbb A^1$ is an isomorphism and
$\omega=du\wedge dw$.
\item Let $u$ be a nonconstant rational function on $C$.
Then the generic fiber of $\rho$ has a coordinate $y$ with $\omega=du\wedge dy$.
Two coordinates of the generic fiber with this property differ by an element of
$\mathbb C(C)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) By \cref{lem:fibers}(b), only finitely many curves are removed from $S$.
Hence $S^\circ$ is affine by \cref{lem:complement}, and $\rho^\circ$ is an affine morphism
because $C$ is separated.
The divisor $(\rho^\circ)^*(p)$ is the chosen component of $\rho^*(p)$, with
multiplicity $1$, so every fiber of $\rho^\circ$ is reduced and irreducible.
The generic fiber of $\rho^\circ$ is that of $\rho$, the affine line over $\mathbb C(C)$.
The morphism $\rho^\circ$ is flat and surjective, because $\rho$ is flat and every fiber of
$\rho^\circ$ is nonempty.
So $\rho^\circ$ is a Zariski locally trivial $\mathbb A^1$-bundle by
\cite[Theorem~1]{KM78}.

Let $C'\subset C$ be an open subset isomorphic to $\mathbb A^1$, and cover it by open
subsets $C'_i$ over which $\rho^\circ$ is trivial, with fiber coordinates $y_i$.
On $C'_i\cap C'_j$, we have $y_j=\varepsilon_{ij}y_i+b_{ij}$ with $\varepsilon_{ij}$ a unit
and $b_{ij}$ a regular function on $C'_i\cap C'_j$.
Indeed, every automorphism of a polynomial ring $R[z]$ over a domain $R$ that fixes
$R$ has this form.
Since $\operatorname{Pic}(\mathbb A^1)=0$, all $\varepsilon_{ij}$ equal $1$ after the $y_i$
are multiplied by units on $C'_i$.
Since $C'$ is affine, $H^1(C',\mathcal O_{C'})=0$.
Hence $b_{ij}=b_j-b_i$ with $b_i$ regular on $C'_i$.
Then the functions $y_i-b_i$ glue to a fiber coordinate on $(\rho^\circ)^{-1}(C')$.

(b) Let $w_0$ be a fiber coordinate of a trivialization
$(\rho^\circ)^{-1}(U)\cong U\times\mathbb A^1$.
The curve $U$ is not complete, since it carries the nonconstant regular function $u$,
so $U$ is affine.
Because $du$ generates the module of $1$-forms on $U$, the forms $du$ and $dw_0$ form a
basis of the $1$-forms on $U\times\mathbb A^1$.
Hence $\omega=\varepsilon\,du\wedge dw_0$, where $\varepsilon$ is a regular function
without zeros on $U\times\mathbb A^1$.
So $\varepsilon$ is a unit of $\mathcal O(U)[w_0]$, and therefore a unit of $\mathcal O(U)$.
Put $w=\varepsilon w_0$.
The functions $\varepsilon$ and $u$ lie in $\mathcal O(U)$, so $du\wedge d\varepsilon=0$.
Hence $du\wedge dw=\varepsilon\,du\wedge dw_0=\omega$.

(c) By \cref{lem:fibers}(b), there is a nonempty open subset of $C$ over which $\rho$ is
trivial.
Shrink it so that $u$ is regular on it and $du$ vanishes nowhere on it.
The proof of (b), with $\rho$ in place of $\rho^\circ$, gives a
fiber coordinate $y$ over this subset with $\omega=du\wedge dy$.
It is a coordinate of the generic fiber.
If $y'=\varepsilon y+b$ is another one, then $du\wedge dy'=\varepsilon\,du\wedge dy$, because
$du\wedge d\varepsilon=du\wedge db=0$.
So $\omega=du\wedge dy'$ holds if and only if $\varepsilon=1$.
\end{proof}

\begin{lemma}\label{lem:component}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface with a
nowhere vanishing regular $2$-form $\omega$.
Let $p$ be a closed point of $C$, let $\Gamma$ be a component of multiplicity $1$ of
$\rho^*(p)$, and let $u$ be a regular function on a neighborhood of $p$ with a simple zero
at $p$.
Then there is an affine open neighborhood $U$ of $p$ such that the following hold, where
$S_\Gamma$ is the complement in $\rho^{-1}(U)$ of the components of $\rho^*(p)$ other than
$\Gamma$.
\begin{enumerate}
\item The function $u$ is regular on $U$, the form $du$ has no zero on $U$, and $p$ is the
only zero of $u$ on $U$.
\item The fibers over $U\setminus\{p\}$ are reduced and irreducible.
\item There is a regular function $w$ on $S_\Gamma$ that is a coordinate of the generic
fiber and satisfies
\begin{equation}\label{eq:chart}
(\rho,w)\colon S_\Gamma\to U\times\mathbb A^1\text{ is an isomorphism},
\qquad \omega=du\wedge dw .
\end{equation}
\end{enumerate}
If $\Gamma_1,\dots,\Gamma_r$ are components of multiplicity $1$ of $\rho^*(p)$, then $U$
can be chosen so that (a)--(c) hold for every $\Gamma_i$, with $S_{\Gamma_i}$ and a function
$w_i$ in place of $S_\Gamma$ and $w$.
\end{lemma}

\begin{proof}
Choose $U$ affine such that $u$ is regular on $U$, $du$ has no zero on $U$, and $u$ has
no zero on $U$ other than $p$.
By \cref{lem:fibers}(b), after $U$ is shrunk, the fibers over $U\setminus\{p\}$ are
reduced and irreducible.
The surface $\rho^{-1}(U)$ is affine, because $\rho$ is affine.
\Cref{lem:chart}(a), applied to $\rho^{-1}(U)\to U$ with $\Gamma$ as the chosen
component, shows that $S_\Gamma\to U$ is trivial after $U$ is shrunk again.
Then \cref{lem:chart}(b) gives a regular function $w$ on $S_\Gamma$ with
\eqref{eq:chart}.
This function is a coordinate of the generic fiber.
For $\Gamma_1,\dots,\Gamma_r$, we shrink $U$ once for each of them.
\end{proof}

\begin{definition}\label{def:degree}
Let $f$ be a nonzero regular function on $S$, and write
\[
f=a_ny^n+\dots+a_0,\qquad a_i\in\mathbb C(C),\ a_n\ne0 ,
\]
in a coordinate $y$ of the generic fiber.
The integer $n$ is the \emph{fiber degree} of $f$.
\end{definition}

The fiber degree does not depend on $y$, because two coordinates of the generic fiber are
related by an affine substitution.

\begin{lemma}\label{lem:leading}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface with a
nowhere vanishing regular $2$-form $\omega$, and let $f$ be a regular function on $S$ of
fiber degree $n$.
For a nonconstant rational function $u$ on $C$ and a coordinate $y$ of the generic fiber
with $\omega=du\wedge dy$, let $a_n$ be the coefficient of $y^n$ in $f$.
Then the rational section $a_n(\partial/\partial u)^{\otimes n}$ of $T_C^{\otimes n}$ does
not depend on the choice of $u$ and $y$.
\end{lemma}

\begin{proof}
Let $u'$ and $y'$ be another choice, and let $du/du'$ be the rational function on $C$
with $du=(du/du')\,du'$.
The coordinate $(du/du')\,y$ satisfies $\omega=du'\wedge d((du/du')\,y)$, because
$du'\wedge d(du/du')=0$.
By \cref{lem:chart}(c), $y'=(du/du')\,y+b$ with $b\in\mathbb C(C)$.
So the coefficient of $y'^n$ in $f$ is $a_n(du'/du)^n$.
Since $\partial/\partial u=(du'/du)\,\partial/\partial u'$, the two choices give the
same section $a_n(du'/du)^n(\partial/\partial u')^{\otimes n}$.
\end{proof}

We call the section $a_n(\partial/\partial u)^{\otimes n}$ of \cref{lem:leading} the
\emph{leading coefficient} of $f$, and we write $v_p(a_n)$ for its order at a closed point
$p$ of $C$.
If $u$ is a local coordinate at $p$, then $\partial/\partial u$ generates $T_C$ near $p$,
and $v_p(a_n)$ is the order of the rational function $a_n$ at $p$.

\subsection{The order of a leading coefficient}\label{subsec:formula}
We compute the order of the leading coefficient of a regular function near a singular
fiber from the intersection numbers of its divisor with the boundary of a completion.

Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface, let $p$
be a point of $C$, and let $U$ be an open neighborhood of $p$.
Let $\omega$ be a nowhere vanishing regular $2$-form on $\rho^{-1}(U)$.
For an affine open neighborhood $U'\subset U$ of $p$, the surface $\rho^{-1}(U')$ is affine,
because $\rho$ is affine.
The restriction $\rho^{-1}(U')\to U'$ of $\rho$ is an $\mathbb A^1$-fibration.
So \cref{def:degree} and \cref{lem:leading} define the fiber degree and the leading
coefficient of a regular function on $\rho^{-1}(U)$.
The fiber degree and the leading coefficient do not depend on $U'$, because they are
computed on the generic fiber.

\begin{proposition}\label{prop:formula}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface, let $p$
be a point of $C$, and let $\omega$ be a nowhere vanishing regular $2$-form on
$\rho^{-1}(U)$ for an open neighborhood $U$ of $p$.
Let $V$ be a completion of $(S,\rho)$ in which $D_p$ is not empty, with the
notation of \cref{lem:boundary,def:betaintro,subsec:beta}.
This holds in every completion if $\rho^*(p)$ is singular, by \cref{lem:boundary}(c).
Let $f$ be a regular function on $\rho^{-1}(U)$ of fiber degree $n\ge1$ with leading
coefficient $a_n$, and let $Z_f$ be the closure in $V$ of the divisor of $f$ on
$\rho^{-1}(U)$.
Let $(T\cdot Z_f)_{o_p}$ be the local intersection number of $T$ and $Z_f$ at $o_p$.
Then
\[
v_p(a_n)=n\beta_p+\sum_{E\in D_p}(N_p^{-1})_{F'_pE}\,(Z_f\cdot E)+(T\cdot Z_f)_{o_p}.
\]
The last two terms are nonnegative, and both are zero if and only if $Z_f$ does not meet
the curves of $D_p$.
\end{proposition}

\begin{proof}
The idea is to obtain the order of $f$ along $F'_p$ from the intersection numbers of the
divisor of $f$ with the curves of $D_p$, and to compare $f$ with a power of a fiber
coordinate at the point $o_p$.
Every term of the formula is unchanged if $U$ is replaced by a smaller neighborhood of
$p$, because $Z_f$ changes only by curves that do not meet the fiber over $p$.
So we may assume that $U$ is affine and that $D_{p'}$ is empty for every point $p'\ne p$
of $U$.
Then $D\cap\bar\rho^{-1}(U)$ is the union of $T\cap\bar\rho^{-1}(U)$ and of the curves of
$D_p$.
Let $u$ be a rational function on $C$ with a simple zero at $p$.
By \cref{lem:chart}(c), applied to $\rho^{-1}(U)\to U$, there is a coordinate $y$ of the
generic fiber with $\omega=du\wedge dy$.
Then $f=\sum_{i=0}^na_iy^i$ with $a_i\in\mathbb C(C)$.
Since $u$ has a simple zero at $p$, $v_p(a_n)$ is the order of $a_n$ at $p$.

\emph{Orders along $T$.}
By \cref{lem:fibers}(b), $\rho$ is trivial over a nonempty open subset of $U$.
Two coordinates of the generic fiber differ by an affine substitution with coefficients in
$\mathbb C(C)$.
So $y$ is a fiber coordinate over a smaller nonempty open subset $U_0$ of $U$.
Let $c$ be a general point of $U_0$, and put $\ell=\bar\rho^*(c)$.
By \cref{lem:boundary} and the proof of its part (b), the fiber $\ell$ is isomorphic to
$\mathbb P^1$, and it meets $D$ only at its point $x_c$ on $T$, transversally.
The restriction of $y$ to $\ell\setminus\{x_c\}\cong\mathbb A^1$ is a coordinate, so it
has a simple pole at $x_c$.
For general $c$, the curve $T$ is the only component of the divisor of $y$ through $x_c$.
Since $\ell$ meets $T$ transversally at $x_c$, the order of $y$ along $T$ is $-1$.
So $1/y$ is a local equation of $T$ at $x_c$.
For general $c$, the function $u-u(c)$ is a local coordinate of $C$ at $c$, and it is a
local equation of the reduced fiber $\ell$ at $x_c$.
These two functions form a system of local coordinates at $x_c$, and
$\omega=du\wedge dy=-y^2\,du\wedge d(1/y)$.
Hence $\omega$ has order $-2$ along $T$.
Every $a_i$ with $a_i\ne0$ has order $0$ along $T$, because $T$ maps onto $\bar C$.
So $a_iy^i$ has order $-i$ along $T$, and $f$ has order $-n$ along $T$.

\emph{Orders along $D_p$.}
For a component $E$ of $D_p$, let $\operatorname{ord}_E(f)$ be the order of $f$ along $E$.
The components of the divisor of $f$ on $V$ that meet $\bar\rho^{-1}(U)$ lie among $T$,
the curves of $D_p$ and the components of $Z_f$.
So the divisor of $f$ on $V$ is $Z_f-nT+\sum_{E\in D_p}\operatorname{ord}_E(f)\,E$, plus
curves that do not meet the fiber over $p$.
The intersection number of this divisor with every component $E'$ of $D_p$ is $0$, so
\[
\Bigl(\sum_{E\in D_p}\operatorname{ord}_E(f)\,E+nG_p\Bigr)\cdot E'=-Z_f\cdot E' .
\]
The $\mathbb Q$-divisor in parentheses is supported on $D_p$, so its coefficient of $F'_p$
is $\sum_E(N_p^{-1})_{F'_pE}(Z_f\cdot E)$.
The coefficient of $F'_p$ in $G_p$ is $\alpha_p=(N_p^{-1})_{F'_pF'_p}$
(\cref{subsec:beta}).
Hence
\begin{equation}\label{eq:orderF}
\operatorname{ord}_{F'_p}(f)=-n\alpha_p+\sum_{E\in D_p}(N_p^{-1})_{F'_pE}\,(Z_f\cdot E).
\end{equation}

\emph{The canonical divisor.}
The form $\omega$ is a rational $2$-form on $V$, so its divisor is a canonical divisor.
On $\bar\rho^{-1}(U)$ this divisor is supported on $D$.
Hence it equals $-2T+Z_p$ plus curves that do not meet the fiber over $p$, with $Z_p$ a
divisor supported on $D_p$.
Hence $Z_p\cdot E=(K_V+2T)\cdot E$ for every component $E$ of $D_p$.
By \eqref{eq:coefficient}, the coefficient of $F'_p$ in $Z_p$ is $-\alpha_p-\beta_p$.

\emph{The expansion at $o_p$.}
Let $\tau$ be a local equation of $T$ at $o_p$.
By \cref{lem:boundary}(c), the only components of $\bar\rho^*(p)$ and of $D$ through
$o_p$ are $F'_p$ and $T$, and they meet transversally.
So $u$ is a local equation of $F'_p$ at $o_p$, and $u$ and $\tau$ form a system of local
coordinates at $o_p$.
We identify the completion of the local ring of $V$ at $o_p$ with $\mathbb C[[u,\tau]]$.
The ring $\mathbb C[[u,\tau]]$ contains the completion $\mathbb C[[u]]$ of the local ring
of $C$ at $p$, and its fraction field is a subfield of the field $\mathbb C((u))((\tau))$
of Laurent series in $\tau$ over $\mathbb C((u))$.
The orders of $\omega$ and $f$ along $T$ and $F'_p$, computed above, give a unit
$\varepsilon$ and an element $\psi$ of the local ring of $V$ at $o_p$ whose divisor near
$o_p$ is $Z_f$, such that
\[
\omega=\varepsilon\,u^{-\alpha_p-\beta_p}\tau^{-2}\,du\wedge d\tau,\qquad
f=u^{\operatorname{ord}_{F'_p}(f)}\tau^{-n}\psi .
\]
Let $\varepsilon_0\in\mathbb C[[u]]$ be the constant term of $\varepsilon$ as a power
series in $\tau$.
The series $\varepsilon_0$ is a unit of $\mathbb C[[u]]$.

Write $y=\sum_jy_j\tau^j$ with $y_j\in\mathbb C((u))$.
The equality $du\wedge dy=\omega$ gives
$\partial y/\partial\tau=\varepsilon\,u^{-\alpha_p-\beta_p}\tau^{-2}$, where
$\partial/\partial\tau$ differentiates the Laurent series term by term.
The left side is $\sum_jjy_j\tau^{j-1}$.
Comparing the coefficients of $\tau^{j-1}$ for $j\le-1$ gives $y_j=0$ for $j\le-2$ and
$y_{-1}=-\varepsilon_0u^{-\alpha_p-\beta_p}$.
So the lowest term of $y^i$ is $(-\varepsilon_0u^{-\alpha_p-\beta_p})^i\tau^{-i}$.
In $f=\sum_ia_iy^i$, only the term with $i=n$ has a term in $\tau^{-n}$, and no term
has a lower power of $\tau$.
Let $\psi_0\in\mathbb C[[u]]$ be the constant term of $\psi$ as a power series in $\tau$.
Comparing the coefficients of $\tau^{-n}$ in the two expressions of $f$ gives
\[
a_n(-\varepsilon_0)^nu^{-n(\alpha_p+\beta_p)}=u^{\operatorname{ord}_{F'_p}(f)}\,\psi_0 .
\]
The order of $\psi_0$ in $u$ is the length of $\mathbb C[[u,\tau]]/(\tau,\psi)$.
This is the length of the quotient of the local ring of $V$ at $o_p$ by the local equations
of $T$ and $Z_f$, because a module of finite length equals its completion.
So it is $(T\cdot Z_f)_{o_p}$ \cite[Chapter~V, Section~1, before Proposition~1.4]{Hartshorne}.
Hence
\[
v_p(a_n)=n(\alpha_p+\beta_p)+\operatorname{ord}_{F'_p}(f)+(T\cdot Z_f)_{o_p},
\]
and \eqref{eq:orderF} gives the formula.

The divisor $Z_f$ is effective and has no component in $D$.
So every $Z_f\cdot E$ and $(T\cdot Z_f)_{o_p}$ is nonnegative, and $Z_f\cdot E=0$ if and
only if $Z_f$ does not meet $E$.
The entries of $N_p^{-1}$ are positive, so the sum over $E$ is nonnegative, and it is zero
if and only if $Z_f$ does not meet the curves of $D_p$.
If $Z_f$ does not meet the curves of $D_p$, then $Z_f$ does not pass through the point
$o_p$ of $F'_p$, so the last term is also zero.
\end{proof}

\begin{corollary}\label{cor:lower}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface, let $p$
be a point of $C$, and let $\omega$ be a nowhere vanishing regular $2$-form on
$\rho^{-1}(U)$ for an open neighborhood $U$ of $p$.
Then every regular function on $\rho^{-1}(U)$ of fiber degree $n\ge1$ with leading
coefficient $a_n$ satisfies $v_p(a_n)\ge n\beta_p$.
If $\rho^*(p)$ is reduced and irreducible, this inequality reads $v_p(a_n)\ge0$.
\end{corollary}

\begin{proof}
Let $V$ be a completion of $(S,\rho)$.
If $D_p$ is empty, we replace $V$ by its blow-up at $o_p$, which is a
completion in which $D_p$ consists of the exceptional curve.
The number $\beta_p$ does not change, by \cref{prop:independence}.
Then \cref{prop:formula} gives $v_p(a_n)\ge n\beta_p$.
If $\rho^*(p)$ is reduced and irreducible, then $\beta_p=0$ by \cref{prop:positive}.
\end{proof}
\section{Components of multiplicity one}\label{sec:reduced}

This section shows that $\beta_p$ equals a number $\eta_p$ for a reduced fiber
(\cref{prop:game}).
The number $\eta_p$ is the minimum over weights $q$ of the largest weighted sum
$\sum_jh_{ij}q_j$ of the pole orders $h_{ij}$ of the differences of fiber coordinates
(\cref{def:eta}), and it can be computed by a recursion (\cref{prop:recursion}).
As in \cref{subsec:formula}, the results of this section use the $2$-form only on
$\rho^{-1}(U_1)$ for an open neighborhood $U_1$ of a point $p$ of $C$.
We may take $U_1$ affine, and we then apply the lemmas below, which are stated for a form on
$S$, to the $\mathbb A^1$-fibration $\rho^{-1}(U_1)\to U_1$ on the smooth affine surface
$\rho^{-1}(U_1)$.

\begin{lemma}\label{lem:valuation}
Let $R$ be a discrete valuation ring with fraction field $K$ and normalized valuation
$v$.
Let $k\ge2$ and $h\ge1$, and let $c_1,\dots,c_k\in K$ satisfy $v(c_i-c_j)\le-h$ for all
$i\ne j$.
If a polynomial $\Phi=\sum_{i=0}^na_iz^i\in K[z]$ of degree $n$ satisfies
$\Phi(z+c_i)\in R[z]$ for $i=1,\dots,k$, then
\[
v(a_n)\ge\frac{hn(k-1)}{k}.
\]
\end{lemma}

\begin{proof}
The idea is to bound $v(a_n)$ by the distances of the roots of $\Phi$ from each $c_i$, and
to note that a root is close to at most one of the $c_i$.
Extend $v$ to a valuation, also written $v$, of an algebraic closure of $K$, and write
$\Phi=a_n\prod_{l=1}^n(z-z_l)$.
The Gauss valuation of a polynomial is the minimum of the valuations of its coefficients.
It is multiplicative, and its value on $z-b$ is $\min(0,v(b))$.
Apply it to $\Phi(z+c_i)=a_n\prod_l(z-(z_l-c_i))$, whose Gauss valuation is
nonnegative.
For every $i$ this gives
\begin{equation}\label{eq:roots}
v(a_n)\ge\sum_{l=1}^nd_i(z_l),\qquad d_i(z_0)=\max(0,-v(z_0-c_i)).
\end{equation}
Let $i\ne j$ and let $z_0$ be an element of the algebraic closure.
From $c_i-c_j=(z_0-c_j)-(z_0-c_i)$ we get
$\min(v(z_0-c_i),v(z_0-c_j))\le-h$, so $\max(d_i(z_0),d_j(z_0))\ge h$.
Hence at most one index $i$ has $d_i(z_0)<h$, and
$\sum_{i=1}^kd_i(z_0)\ge h(k-1)$.
Summing \eqref{eq:roots} over $i$ gives $kv(a_n)\ge nh(k-1)$.
\end{proof}

If the residue field of $R$ is infinite, then $\Phi(z+c_i)\in R[z]$ for all $i$ if and
only if $\Phi$ maps the union of the sets $c_i+R$ into $R$.
The valuations of the leading coefficients of such polynomials are computed by Bhargava's
$v$-orderings \cite[Proposition~1.1]{CEF}.

\begin{lemma}\label{lem:closed}
Let $U$ be a smooth affine curve, let $u$ be a regular function on $U$ whose differential
vanishes nowhere, and let $\xi$ be a closed regular $1$-form on
$U\times\mathbb A^1=\operatorname{Spec}\mathcal O(U)[w]$.
Then $\xi=d\Psi+b\,du$ for some $\Psi\in\mathcal O(U)[w]$ and $b\in\mathcal O(U)$.
\end{lemma}

\begin{proof}
Since $du$ generates the $1$-forms on $U$, the $1$-forms on $U\times\mathbb A^1$ form a free
module with basis $du$ and $dw$.
Write $\xi=\xi_1\,du+\xi_2\,dw$ with $\xi_1,\xi_2\in\mathcal O(U)[w]$.
Let $\Psi\in\mathcal O(U)[w]$ be the polynomial in $w$ without constant term whose derivative
with respect to $w$ is $\xi_2$.
It exists and is unique because the ground field has characteristic $0$.
For $\Psi=\sum_j\Psi^{(j)}w^j$ with $\Psi^{(j)}\in\mathcal O(U)$ we have
$d\Psi=\sum_jw^j\,d\Psi^{(j)}+\xi_2\,dw$, and every $d\Psi^{(j)}$ is a multiple of $du$.
So $\xi-d\Psi=b\,du$ with $b\in\mathcal O(U)[w]$.
Since $\xi$ is closed, $0=db\wedge du=(\partial b/\partial w)\,dw\wedge du$.
Hence $b$ does not involve $w$, that is, $b\in\mathcal O(U)$.
\end{proof}

\begin{lemma}\label{lem:poles}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface with a
nowhere vanishing regular $2$-form $\omega$, and let $p$ be a closed point of $C$.
Let $\Gamma_1$ and $\Gamma_2$ be distinct components of multiplicity $1$ of
$\rho^*(p)$.
Let $U$ be an open neighborhood of $p$, and let $u$ be a regular function on $U$ whose
differential vanishes nowhere and whose only zero is $p$.
For $i=1,2$ let $S_{\Gamma_i}$ be the complement in $\rho^{-1}(U)$ of the components of
$\rho^*(p)$ other than $\Gamma_i$, and let $w_i$ be a regular function on
$S_{\Gamma_i}$ such that \eqref{eq:chart} holds with $S_{\Gamma_i}$ and $w_i$ in place of
$S_\Gamma$ and $w$.
\begin{enumerate}
\item The difference $w_2-w_1$ is a rational function on $C$ with a pole at $p$.
\item If $\omega$ is exact, then the pole of $w_2-w_1$ at $p$ has order at least
$2$.
\end{enumerate}
\end{lemma}

\begin{proof}
The pole in (a) comes from the separatedness of $S$.
In (b), the residue of the difference at $p$ vanishes because $\omega$ is exact.

(a) Both $w_1$ and $w_2$ are coordinates of the generic fiber with $\omega=du\wedge dw_i$.
By \cref{lem:chart}(c), $B=w_2-w_1$ lies in $\mathbb C(C)$.
Suppose that $B$ is regular at $p$, and shrink $U$ so that $B$ is regular on $U$.
For $i=1,2$ let $\iota_i\colon U\to S_{\Gamma_i}\subset S$ be the section of $\rho$ given by
$w_1=0$ and by $w_2=B$, respectively.
Both $S_{\Gamma_1}$ and $S_{\Gamma_2}$ contain $\rho^{-1}(U\setminus\{p\})$, and there
$w_2=B$ is equivalent to $w_1=0$.
So $\iota_1$ and $\iota_2$ agree on $U\setminus\{p\}$.
Since $S$ is separated and $U$ is reduced, $\iota_1=\iota_2$.
But $\iota_1(p)\in\Gamma_1$ and $\iota_2(p)\in\Gamma_2$, and $\Gamma_1\cap\Gamma_2$ is empty by
\cref{lem:fibers}(a).
This contradiction shows that $B$ has a pole at $p$.

(b) Write $\omega=d\theta$ with a regular $1$-form $\theta$ on $S$.
Shrink $U$ to an affine neighborhood of $p$.
On $S_{\Gamma_i}\cong U\times\mathbb A^1$, the form $\theta+w_i\,du$ is closed, because
$d(w_i\,du)=dw_i\wedge du=-\omega$.
By \cref{lem:closed}, $\theta+w_i\,du=d\Psi_i+b_i\,du$ with
$\Psi_i\in\mathcal O(U)[w_i]$ and $b_i\in\mathcal O(U)$.
On $\rho^{-1}(U\setminus\{p\})$, where both charts are defined, the difference is
\[
(w_2-w_1)\,du=d(\Psi_2-\Psi_1)+(b_2-b_1)\,du .
\]
Pull this back by the section $\iota_1$ of $\rho$ over $U\setminus\{p\}$ given by $w_1=0$.
Since $\rho\circ\iota_1$ is the identity, the left side stays $(w_2-w_1)\,du$.
So $(w_2-w_1)\,du=d((\Psi_2-\Psi_1)\circ\iota_1)+(b_2-b_1)\,du$ on $U\setminus\{p\}$.
Here $(\Psi_2-\Psi_1)\circ\iota_1$ is a regular function on $U\setminus\{p\}$.
The residue at $p$ of the differential of a rational function is zero, and so is the
residue of the regular form $(b_2-b_1)\,du$.
Hence the residue of $(w_2-w_1)\,du$ at $p$ is zero.
This residue is the coefficient of $u^{-1}$ in the Laurent series of $w_2-w_1$.
By (a), $w_2-w_1$ has a pole at $p$.
A pole of order $1$ would give a nonzero coefficient of $u^{-1}$, so the pole has order at
least $2$.
\end{proof}

\begin{definition}\label{def:poles}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface, let $p$ be a
closed point of $C$, and let $\omega$ be a nowhere vanishing regular $2$-form on
$\rho^{-1}(U_1)$ for an open neighborhood $U_1$ of $p$.
Let $\Gamma_1,\dots,\Gamma_k$ be the components of multiplicity $1$ of $\rho^*(p)$, and let
$w_1,\dots,w_k$ be coordinates as in \cref{lem:component} for the restriction of $\rho$ to
$\rho^{-1}(U_1)$, with $U_1$ affine.
For $i\ne j$ let $h_{ij}\ge1$ be the order of the pole of $w_i-w_j$ at $p$, which exists by
\cref{lem:poles}(a), and put $h_{ii}=0$.
\end{definition}
\begin{lemma}\label{lem:independence}
In the situation of \cref{def:poles}, the following hold.
\begin{enumerate}
\item The integers $h_{ij}$ do not depend on the choice of the local coordinate $u$ at $p$,
of the coordinates $w_i$, or of $\omega$.
\item $h_{ij}\le\max(h_{il},h_{lj})$ for all $i$, $j$ and $l$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Two coordinates for $\Gamma_i$ differ by an element of $\mathbb C(C)$ that is
regular on $U\times\mathbb A^1$, hence at $p$.
Another local coordinate $u'$ multiplies every $w_i$ by the unit $du/du'$ at $p$ and adds
functions regular at $p$.
Every other nowhere vanishing $2$-form on $\rho^{-1}(U)$, for an affine open neighborhood
$U$ of $p$, is $\varepsilon\omega$ with a unit $\varepsilon$ of the coordinate ring of
$\rho^{-1}(U)$.
The fiber degree of a product is the sum of the fiber degrees, so a unit has fiber degree
$0$, and $\varepsilon$ lies in $\mathbb C(C)$.
It is a unit at $p$, because $\varepsilon$ and $1/\varepsilon$ are regular on the fiber over
$p$.
The new form multiplies every $w_i$ by $\varepsilon$.
So each change of choices multiplies $w_i-w_j$ by a unit at $p$ and adds a function regular at
$p$, and the order of its pole at $p$ stays the same.

(b) We have $w_i-w_j=(w_i-w_l)+(w_l-w_j)$.
The order of the pole of a sum is at most the larger of the orders of the poles of the
summands.
\end{proof}

\begin{definition}\label{def:eta}
Let $k\ge1$, let $H=(h_{ij})$ be a symmetric $k\times k$ matrix of integers with $h_{ii}=0$
and $h_{ij}\ge1$ for $i\ne j$, and let $\Pi_k$ be the set of vectors $q=(q_1,\dots,q_k)$
with $q_j\ge0$ and $\sum_jq_j=1$.
Put
\begin{equation}\label{eq:game}
\eta(H)=\min_{q\in\Pi_k}\max_{1\le i\le k}\sum_{j=1}^kh_{ij}q_j .
\end{equation}
The minimum exists, because the function minimized is continuous and $\Pi_k$ is compact.
In the situation of \cref{def:poles}, let $\eta_p$ be the number $\eta$ of the matrix
$(h_{ij})$ if $k\ge1$, and put $\eta_p=0$ if $k=0$.
\end{definition}

\begin{proposition}\label{prop:recursion}
Let $H=(h_{ij})$ be a matrix as in \cref{def:eta}, and suppose that
$h_{ij}\le\max(h_{il},h_{lj})$ for all $i$, $j$ and $l$.
\begin{enumerate}
\item There is a vector $q\in\Pi_k$ with positive rational entries such that
$\sum_jh_{ij}q_j=\eta(H)$ for $i=1,\dots,k$.
In particular, $\eta(H)$ is rational.
\item Let $k\ge2$, and put $h_{\max}=\max_{i,j}h_{ij}$.
Call $i$ and $j$ equivalent if $h_{ij}<h_{\max}$.
This is an equivalence relation, with classes $I_1,\dots,I_{k'}$, where $k'\ge2$.
Let $\eta_a$ be the number $\eta$ of the matrix $(h_{ij})_{i,j\in I_a}$.
Then $\eta_a<h_{\max}$ for all $a$, and
\begin{equation}\label{eq:recursion}
\frac1{h_{\max}-\eta(H)}=\sum_{a=1}^{k'}\frac1{h_{\max}-\eta_a} .
\end{equation}
In particular, $\eta(H)<h_{\max}$.
\end{enumerate}
\end{proposition}

\begin{proof}
The idea is to split the indices into classes at mutual distance $h_{\max}$ and to
weight the classes so that all row sums agree.
First let $q\in\Pi_k$ be a vector such that all sums $\sum_jh_{ij}q_j$ equal a number
$\eta'$.
For every $q'\in\Pi_k$, the symmetry of $H$ gives
\[
\max_i\sum_jh_{ij}q'_j\ge\sum_iq_i\sum_jh_{ij}q'_j=\sum_jq'_j\sum_ih_{ji}q_i=\eta' .
\]
With $q'=q$ the left side is $\eta'$, so $\eta(H)=\eta'$.
It remains to find a vector $q$ with positive rational entries whose row sums agree, and
to show that their common value satisfies \eqref{eq:recursion} if $k\ge2$.

We use induction on $k$.
For $k=1$, take $q_1=1$.
Let $k\ge2$.
The relation of (b) is an equivalence relation, because $h_{ii}=0<h_{\max}$, and because
$h_{il}<h_{\max}$ and $h_{lj}<h_{\max}$ imply $h_{ij}\le\max(h_{il},h_{lj})<h_{\max}$.
Two indices in different classes have $h_{ij}=h_{\max}$.
Since $h_{ij}=h_{\max}$ for some $i\ne j$, we have $k'\ge2$.
Hence every class has fewer than $k$ elements.
By induction, the matrix $(h_{ij})_{i,j\in I_a}$ has a vector $q^{(a)}$ with positive
rational entries, summing to $1$, whose row sums all equal the rational number $\eta_a$.
We have $\eta_a<h_{\max}$.
Indeed, $\eta_a=0$ if $I_a$ has one element, and otherwise $\eta_a$ is less than the largest
entry of $(h_{ij})_{i,j\in I_a}$ by induction, which is less than $h_{\max}$.
Put $\lambda_a=(h_{\max}-\eta_a)^{-1}$ for $a=1,\dots,k'$, and
$q_j=\lambda_aq^{(a)}_j/\sum_{a'}\lambda_{a'}$ for $j\in I_a$.
These numbers are positive and rational, and their sum is $1$.
For $i\in I_a$, the row sum is
\[
\sum_jh_{ij}q_j=\frac{\lambda_a\eta_a}{\sum_{a'}\lambda_{a'}}
+h_{\max}\Bigl(1-\frac{\lambda_a}{\sum_{a'}\lambda_{a'}}\Bigr)
=h_{\max}-\frac1{\sum_{a'}\lambda_{a'}} ,
\]
which does not depend on $a$.
By the first paragraph, this common value is $\eta(H)$, which gives \eqref{eq:recursion}.
Since the $\lambda_a$ are positive, it also gives $\eta(H)<h_{\max}$.
\end{proof}

\begin{remark}\label{rem:game}
By von Neumann's minimax theorem \cite[Theorem~2.3.1]{KP17}, the number $\eta(H)$ of
\eqref{eq:game} is the value of the two-person zero-sum game with payoff matrix $H$
\cite[Section~2.2]{KP17}.
The recursion \eqref{eq:recursion} has the form of a formula of Johnson \cite{J09}, as
stated by Fares and Petite \cite[Theorem~4.3]{FP}.
It concerns the logarithmic capacity $\mathrm{cap}(E)$ of a finite union $E$ of compact
subsets $E_i$ of $\mathbb Q_\ell$, for a prime $\ell$, such that the differences of points
in different subsets have valuation $r$:
\[
\frac1{\log_\ell\mathrm{cap}(E)+r}=\sum_i\frac1{\log_\ell\mathrm{cap}(E_i)+r} .
\]
This follows from the case $r=0$ \cite[Theorem~4.3]{FP} by scaling, with the normalization
of \cite[Definition~3.1]{FP}.
In \cite[Corollary~4.4]{FP} it is stated for $r\ge1$, with $-r$ in place of $r$.
Here $\eta$ takes the place of $\log_\ell\mathrm{cap}$, and $-h_{\max}$ takes the place of
$r$.
We have not found in the literature the number $\eta_p$ for the pole orders $h_{ij}$, or its
relation to $\beta_p$ (\cref{prop:game}(d)).
\end{remark}

\begin{lemma}\label{lem:product}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface with a
nowhere vanishing regular $2$-form $\omega$.
Let $p$ be a closed point of $C$ such that $\rho^*(p)$ is reduced, with components
$\Gamma_1,\dots,\Gamma_k$, where $k\ge2$.
Let $U$ be an open neighborhood of $p$, and let $u$ be a regular function on $U$ whose
differential vanishes nowhere and whose only zero is $p$.
For $i=1,\dots,k$, let $S_{\Gamma_i}$ be the complement in $\rho^{-1}(U)$ of the components
of $\rho^*(p)$ other than $\Gamma_i$, and let $w_i$ be a regular function on $S_{\Gamma_i}$
such that \eqref{eq:chart} holds with $S_{\Gamma_i}$ and $w_i$ in place of $S_\Gamma$ and $w$.
Let $h_{ij}$ be the order of the pole of $w_i-w_j$ at $p$ for $i\ne j$, and $h_{ii}=0$.
Let $n_1,\dots,n_k\ge0$ and $e$ be integers with $\sum_jh_{ij}n_j=e$ for $i=1,\dots,k$, and
put $n=\sum_jn_j$.
Put $f=u^e\prod_{j=1}^kw_j^{n_j}$.
After $U$ is replaced by a smaller open neighborhood of $p$, the following hold.
\begin{enumerate}
\item The function $f$ is regular on $\rho^{-1}(U)$, of fiber degree $n$, and its leading
coefficient $a_n$ satisfies $v_p(a_n)=e$.
\item The divisor of $f$ on $\rho^{-1}(U)$ is $\sum_jn_j\iota_j(U)$, where
$\iota_j\colon U\to S_{\Gamma_j}$ is the section of $\rho$ given by $w_j=0$.
\end{enumerate}
\end{lemma}

\begin{proof}
On $S_{\Gamma_i}$, every factor $w_j$ with $j\ne i$ is $w_i$ plus a rational function on
$C$ with a pole of order $h_{ij}$ at $p$, and the condition on $e$ makes the product of
these poles cancel against $u^e$.
By \cref{lem:chart}(c), every difference $c_{ij}=w_j-w_i$ lies in $\mathbb C(C)$.
For $i\ne j$ it is not zero, by \cref{lem:poles}(a).
Shrink $U$ so that every $c_{ij}$ with $i\ne j$ is regular and has no zero on
$U\setminus\{p\}$.

(a) Fix $i$.
On $S_{\Gamma_i}$ we have $w_j=w_i+c_{ij}$, so
\[
f=\varepsilon_i\,w_i^{n_i}\prod_{j\ne i}\bigl(1+c_{ij}^{-1}w_i\bigr)^{n_j},
\qquad
\varepsilon_i=u^e\prod_{j\ne i}c_{ij}^{n_j}.
\]
The order of $\varepsilon_i$ at $p$ is $e-\sum_{j\ne i}h_{ij}n_j=0$.
Since $u$ and every $c_{ij}$ have no zero or pole on $U\setminus\{p\}$, the function
$\varepsilon_i$ is a unit on $U$.
Every $c_{ij}^{-1}$ with $j\ne i$ is regular on $U$ and vanishes at $p$.
Hence $f$ is regular on $S_{\Gamma_i}\cong U\times\mathbb A^1$.
The surfaces $S_{\Gamma_1},\dots,S_{\Gamma_k}$ cover $\rho^{-1}(U)$, because $\rho^*(p)$ is
reduced.
So $f$ is regular on $\rho^{-1}(U)$.
As a polynomial in the coordinate $w_1$ of the generic fiber,
$f=u^e\prod_j(w_1+c_{1j})^{n_j}$ has degree $n$ and leading coefficient $u^e$.
Since $\omega=du\wedge dw_1$ and $u$ is a local coordinate at $p$, we get $v_p(a_n)=e$.

(b) In the formula of (a), the factor $1+c_{ij}^{-1}w_i$ equals $1$ on $\Gamma_i$, where
$c_{ij}^{-1}=0$.
Over $U\setminus\{p\}$ it equals $c_{ij}^{-1}w_j$, a unit times the fiber coordinate
$w_j$.
So it vanishes exactly on $\iota_j(U\setminus\{p\})$, to order $1$.
Hence the divisor of $f$ on $S_{\Gamma_i}$ is $n_i\iota_i(U)+\sum_{j\ne i}n_j\iota_j(U\setminus\{p\})$.
For $j\ne i$, the point $\iota_j(p)$ lies on $\Gamma_j$, outside $S_{\Gamma_i}$.
So this divisor is the restriction of $\sum_jn_j\iota_j(U)$ to $S_{\Gamma_i}$.
\end{proof}

\begin{proposition}\label{prop:game}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface onto a
smooth projective curve $C$, and let $p$ be a closed point of $C$.
Let $\omega$ be a nowhere vanishing regular $2$-form on $\rho^{-1}(U_1)$ for an open
neighborhood $U_1$ of $p$.
Define leading coefficients with $\omega$, let $k$ be the number of components of
multiplicity $1$ of $\rho^*(p)$, and let $h_{ij}$ and $\eta_p$ be as in \cref{def:poles,def:eta}.
\begin{enumerate}
\item Let $U'\subset U_1$ be an open neighborhood of $p$.
Every regular function on $\rho^{-1}(U')$ of fiber degree $n\ge1$ with leading coefficient
$a_n$ satisfies $v_p(a_n)\ge n\eta_p$.
\item If $\rho^*(p)$ is reduced, there are a neighborhood $U\subset U_1$ of $p$, an integer
$n\ge1$ and a regular function on $\rho^{-1}(U)$ of fiber degree $n$ whose leading
coefficient has order $n\eta_p$ at $p$.
\item If $k\ge2$, then $\eta_p\ge1-1/k$, with equality if and only if $h_{ij}=1$ for all
$i\ne j$. If $k=2$, then $\eta_p=h_{12}/2$.
\item If $\rho^*(p)$ is reduced, then $\beta_p=\eta_p$.
\end{enumerate}
\end{proposition}

\begin{proof}
We may assume that $U_1$ is affine.
Suppose first that $k\le1$, so that $\eta_p=0$.
Then (a) holds by \cref{cor:lower}, since $\beta_p\ge0$ by \cref{prop:positive}.
In (b) and (d) we have $k=1$.
In (b), the coordinate $w_1$ is regular on $\rho^{-1}(U)=S_{\Gamma_1}$, with fiber degree $1$
and leading coefficient $1$.
In (d), the fiber is reduced and irreducible, so $\beta_p=0$ by \cref{prop:positive}.
Suppose now that $k\ge2$.
Let $R$ be the local ring of $C$ at $p$.
Choose $u$, $U$ and $w_1,\dots,w_k$ as in \cref{lem:component} for the restriction of
$\rho$ to $\rho^{-1}(U_1)$, and put $c_i=w_1-w_i$.
In (a) we also take $U$ inside $U'$.
Then $c_i\in\mathbb C(C)$ by \cref{lem:chart}(c), and $v_p(c_i-c_j)=-h_{ij}$ for $i\ne j$.

(a) Let $f$ be a function as in (a).
Then $f=\Phi(w_1)$ for a polynomial $\Phi\in\mathbb C(C)[z]$ of degree $n$, because $w_1$ is
a coordinate of the generic fiber.
The leading coefficient of $\Phi$ is $a_n$, because $\omega=du\wedge dw_1$ and $u$ is a local
coordinate at $p$.
The function $\Phi(w_i+c_i)$ is regular on $S_{\Gamma_i}\cong U\times\mathbb A^1$, so
$\Phi(z+c_i)\in\mathcal O(U)[z]\subset R[z]$ for all $i$.
The proof of \cref{lem:valuation} gives \eqref{eq:roots} for the roots
$z_1,\dots,z_n$ of $\Phi$.
Fix a root $z_0$, and choose $j$ with $d_j(z_0)$ minimal.
If $d_i(z_0)<h_{ij}$ for some $i\ne j$, then $d_j(z_0)<h_{ij}$ as well.
So $v(z_0-c_i)$ and $v(z_0-c_j)$ exceed $-h_{ij}$, and so does $v(c_i-c_j)$, a
contradiction.
Hence $d_i(z_0)\ge h_{ij}$ for all $i$.
Assign every root $z_0$ to an index $j$ with $d_j(z_0)$ minimal, and let $n_j$ be the number
of roots assigned to $j$.
Then \eqref{eq:roots} gives $v_p(a_n)\ge\sum_jh_{ij}n_j$ for every $i$, and the maximum over
$i$ of the right side is at least $n\eta_p$, by \eqref{eq:game} with $q_j=n_j/n$.

(b) By \cref{lem:independence}(b) and \cref{prop:recursion}(a), there is a vector $q\in\Pi_k$ with rational entries such that
$\sum_jh_{ij}q_j=\eta_p$ for all $i$.
Choose $n\ge1$ such that all $n_j=nq_j$ are integers.
Then $e=n\eta_p=\max_i\sum_jh_{ij}n_j$ is an integer.
Shrink $U$ so that every $c_j$ is regular on $U\setminus\{p\}$, and put
$\Phi=u^e\prod_j(z-c_j)^{n_j}$.
The polynomial $\Phi(z+c_i)=u^e\prod_j(z-(c_j-c_i))^{n_j}$ has coefficients regular
on $U\setminus\{p\}$, and its Gauss valuation at $p$ is $e-\sum_jh_{ij}n_j\ge0$.
So its coefficients are regular on $U$, and $\Phi(w_1)$ is regular on every
$S_{\Gamma_i}$.
These surfaces cover $\rho^{-1}(U)$, because the fiber is reduced.
The leading coefficient is $u^e$.

(c) For every $q$, the mean over $i$ of the sums $\sum_jh_{ij}q_j$ is
$\frac1k\sum_jq_j\sum_{i\ne j}h_{ij}\ge(k-1)/k$, so the maximum is at least $1-1/k$.
If all $h_{ij}$ with $i\ne j$ equal $1$, the vector with all $q_j=1/k$ gives the value
$1-1/k$.
If $h_{i_1i_2}\ge2$ for some $i_1\ne i_2$, the mean equals $(k-1)/k$ only if
$q_{i_1}=q_{i_2}=0$, and then the sum for $i=i_1$ is at least $1$.
So the maximum exceeds $1-1/k$ for every $q$, and so does the minimum, which is attained.
For $k=2$, the two sums are $h_{12}q_2$ and $h_{12}q_1$, and the minimum of their maximum
is $h_{12}/2$.

(d) The idea is that a function built from a vector with equal row sums has no zeros on
the boundary, so that \cref{prop:formula} computes $\beta_p$ from it.
By \cref{lem:independence}(b), \cref{prop:recursion}(a) gives a vector $q$ with positive
rational entries, summing to $1$, such that $\sum_jh_{ij}q_j=\eta_p$ for all $i$.
Choose $n\ge1$ such that all $n_j=nq_j$ are integers, and put $e=n\eta_p$.
Then $\sum_jh_{ij}n_j=e$ for all $i$.
By \cref{lem:product}, after $U$ is shrunk, $f=u^e\prod_jw_j^{n_j}$ is a regular function on
$\rho^{-1}(U)$ of fiber degree $n$ with $v_p(a_n)=e=n\eta_p$.
Its divisor is $\sum_jn_j\iota_j(U)$.
Let $V$ be a completion of $(S,\rho)$ (\cref{def:completion}).
Every section $\iota_j$ is a proper morphism from $U$ to $\bar\rho^{-1}(U)$
\cite[Chapter~II, Corollary~4.8(e)]{Hartshorne}, because the identity of $U$ is proper and
$\bar\rho$ is separated.
So $\iota_j(U)$ is closed in $\bar\rho^{-1}(U)$, and the closure in $V$ of the divisor of
$f$ does not meet $D_p$.
The fiber over $p$ is singular, because it is reducible.
By \cref{prop:formula}, $v_p(a_n)=n\beta_p$.
Hence $\beta_p=\eta_p$.
\end{proof}

By (b), the bound of (a) is the best bound that uses only the functions regular near a
reduced fiber.
\section{Components of higher multiplicity}\label{sec:multiple}

For a fiber $mL$ with $L\cong\mathbb A^1$, this section computes $\beta_p$ on a cyclic cover
of degree $m$ (\cref{prop:mL}).
It proves $\beta_p\ge\max(\delta_p,\eta_p)$ (\cref{thm:lowerbound}), where $\delta_p$ is
defined in \cref{def:delta} and $\eta_p$ in \cref{sec:reduced}.
It constructs a regular function with $v_p(a_n)=n\beta_p$ (\cref{thm:attained}), and it
proves \cref{thm:meaning,thm:fibers,cor:platonic}.

\subsection{The cyclic cover}\label{subsec:cover}
Let $\rho^*(p)$ have a component of multiplicity $m$.
Over the cover of degree $m$ of $C$ branched at $p$, this component becomes $m$ components
of multiplicity $1$, which a deck transformation permutes cyclically.

\begin{lemma}\label{lem:cover}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface with a
nowhere vanishing regular $2$-form $\omega$.
Let $p$ be a closed point of $C$, and let $\Gamma$ be a component of $\rho^*(p)$ of
multiplicity $m\ge2$.
Let $U$ be an affine open neighborhood of $p$ over which all fibers other than
$\rho^*(p)$ are reduced and irreducible, and let $u$ be a regular function on $U$ whose
differential vanishes nowhere and whose only zero is $p$.
Let $S_\Gamma$ be the complement in $\rho^{-1}(U)$ of the components of $\rho^*(p)$ other
than $\Gamma$.
Let $\widetilde U=\operatorname{Spec}\mathcal O(U)[t]/(t^m-u)$, and let
$\nu\colon\widetilde S\to S_\Gamma$ be the normalization of $S_\Gamma$ in
$\mathbb C(S)[t]/(t^m-u)$.
Then the following hold.
\begin{enumerate}
\item The curve $\widetilde U$ is smooth and affine, $dt$ vanishes nowhere on
$\widetilde U$, and $t$ vanishes only at one point $\tilde p$, which lies over $p$.
\item The ring $\mathbb C(S)[t]/(t^m-u)$ is a field, $\widetilde S$ is a smooth affine
surface, and $\nu$ is finite and \'etale.
So $\nu^*\omega$ is a nowhere vanishing regular $2$-form on $\widetilde S$.
The function $t$ defines an $\mathbb A^1$-fibration $\tilde\rho\colon\widetilde S\to
\widetilde U$ whose fibers other than $\tilde\rho^*(\tilde p)$ are reduced and
irreducible.
Every coordinate of the generic fiber of $\rho$ is a coordinate of the generic fiber of
$\tilde\rho$.
\item The fiber $\tilde\rho^*(\tilde p)$ is $\widetilde\Gamma_0+\dots+
\widetilde\Gamma_{m-1}$, where the $\widetilde\Gamma_i$ are disjoint curves, each mapped
by $\nu$ isomorphically onto $\Gamma$.
\item Let $\zeta$ be a primitive $m$-th root of unity.
The automorphism of $\widetilde U$ over $U$ that multiplies $t$ by $\zeta$ lifts to an
automorphism $\sigma$ of $\widetilde S$ with $\nu\circ\sigma=\nu$.
The curves $\widetilde\Gamma_i$ can be numbered so that
$\sigma(\widetilde\Gamma_i)=\widetilde\Gamma_{i+1}$, with indices modulo $m$.
We also write $\sigma$ for the automorphism of $\widetilde U$ that multiplies $t$ by $\zeta$.
\end{enumerate}
\end{lemma}

\begin{proof}
The idea is that near a point of $\Gamma$ the function $u$ is a unit times the $m$-th power of a local equation, so the normalization of $S_\Gamma$ in the $m$-th root of $u$ is \'etale.
Then the fiber over $\Gamma$ is an \'etale cover of $\Gamma\cong\mathbb A^1$.
An \'etale cover of $\mathbb A^1$ is trivial on each connected component.

(a) The ring $\mathcal O(U)[t]/(t^m-u)$ is a free $\mathcal O(U)$-module with basis
$1,t,\dots,t^{m-1}$.
Over $U\setminus\{p\}$, the function $u$ is a unit.
Hence $t^m-u$ has the unit derivative $mt^{m-1}$ there, and $\widetilde U$ is \'etale over
$U\setminus\{p\}$.
The local ring of $U$ at $p$ is a discrete valuation ring whose maximal ideal is generated by $u$.
Hence $t^m-u$ is an Eisenstein polynomial, irreducible over $\mathbb C(U)$, and
$\widetilde U$ is an integral curve.
Its fiber over $p$ is $\operatorname{Spec}\mathbb C[t]/(t^m)$, a single point
$\tilde p$.
The local ring at $\tilde p$ is a one-dimensional local domain whose maximal ideal is
generated by $t$, because $u=t^m$.
So it is a discrete valuation ring, and $\widetilde U$ is smooth.
The module of $1$-forms on $\widetilde U$ is generated by $dt$ and by $du=mt^{m-1}\,dt$.
So $dt$ generates it and vanishes nowhere.
The zeros of $t$ lie over the zeros of $u$, so $\tilde p$ is the only zero of $t$.

(b) By \cref{lem:fibers}(b), $\mathbb C(S)=\mathbb C(C)(y)$ for a coordinate $y$ of the
generic fiber of $\rho$.
The field $\mathbb C(C)$ is algebraically closed in $\mathbb C(S)$, since $y$ is
transcendental over $\mathbb C(C)$.
The coefficients of a monic factor of $t^m-u$ over $\mathbb C(S)$ are algebraic over
$\mathbb C(C)$, so they lie in $\mathbb C(C)$.
Since $t^m-u$ is irreducible over $\mathbb C(C)$, it is irreducible over $\mathbb C(S)$,
and $\mathbb C(S)(t)=\mathbb C(S)[t]/(t^m-u)$ is a field.
The normalization $\widetilde S$ is the spectrum of the integral closure of
$\mathcal O(S_\Gamma)$ in $\mathbb C(S)(t)$.
It is an affine normal surface, finite over $S_\Gamma$, because $\mathcal O(S_\Gamma)$ is
a finitely generated $\mathbb C$-algebra.
It contains $t$, which is integral over $\mathcal O(S_\Gamma)$.
Hence $t$ defines a morphism $\tilde\rho\colon\widetilde S\to\widetilde U$.

On $S_\Gamma$, the function $u$ vanishes exactly on $\Gamma$, and its divisor is
$m\Gamma$, because $u$ is a local coordinate at $p$.
Over the open set $S_\Gamma\setminus\Gamma$, where $u$ is a unit, the algebra
$\mathcal O(S_\Gamma\setminus\Gamma)[t]/(t^m-u)$ is \'etale over
$\mathcal O(S_\Gamma\setminus\Gamma)$ and hence normal.
So it is the integral closure there.
Hence $\nu$ is \'etale over $S_\Gamma\setminus\Gamma$.
Let $x$ be a point of $\Gamma$.
Since $S_\Gamma$ is smooth, $\Gamma$ has a local equation $\vartheta$ at $x$, and $u=\varepsilon
\vartheta^m$ with $\varepsilon$ a unit of the local ring at $x$.
Choose an affine open neighborhood $W$ of $x$ on which $\vartheta$ and $\varepsilon$ are regular
and $\varepsilon$ has no zero.
The algebra $\mathcal B=\mathcal O(W)[z]/(z^m-\varepsilon)$ is finite and \'etale over
$\mathcal O(W)$, because $\varepsilon$ is a unit, so $\mathcal B$ is normal.
The map $z\mapsto t/\vartheta$ identifies $\mathcal B\otimes_{\mathcal O(W)}\mathbb C(W)$ with
$\mathbb C(S)(t)$, because $(t/\vartheta)^m=\varepsilon$ and $t=\vartheta\cdot(t/\vartheta)$.
So $\mathcal B$ is a normal domain with fraction field $\mathbb C(S)(t)$, integral over
$\mathcal O(W)$.
Hence $\mathcal B$ is the integral closure of $\mathcal O(W)$ in $\mathbb C(S)(t)$, and $\nu$
is \'etale over $W$.

Since $\nu$ is \'etale and $S_\Gamma$ is smooth, $\widetilde S$ is smooth and $\nu^*\omega$ vanishes
nowhere.
Over $\widetilde U\setminus\{\tilde p\}$, the surface $\widetilde S$ is the fiber product
$(S_\Gamma\setminus\Gamma)\times_{U\setminus\{p\}}(\widetilde U\setminus\{\tilde p\})$,
by the description of $\nu$ over $S_\Gamma\setminus\Gamma$.
Its fibers there are the fibers of $\rho$ over $U\setminus\{p\}$, which are reduced and
irreducible affine lines.
In particular, the generic fiber of $\tilde\rho$ is obtained from that of $\rho$ by
extending the scalars from $\mathbb C(C)$ to $\mathbb C(\widetilde U)$.
So it is the affine line with coordinate $y$.
The finite morphism $\nu$ is dominant, hence surjective.
Since $\tilde p$ is the only point over $p$, the fiber of $\tilde\rho$ over $\tilde p$ is
nonempty.
Thus $\tilde\rho$ is surjective, and it is an $\mathbb A^1$-fibration.

(c) The morphism $\nu^{-1}(\Gamma)\to\Gamma$ is finite and \'etale of degree $m$.
Each connected component of $\nu^{-1}(\Gamma)$ is a finite \'etale cover of
$\Gamma\cong\mathbb A^1$.
A connected finite \'etale cover of $\mathbb A^1$ has degree $1$.
Indeed, let the cover have degree $m'$, and let its smooth completion have genus $g'$ and
$r'\ge1$ points over the point at infinity of $\mathbb P^1$.
By the Riemann--Hurwitz formula $2g'-2=-2m'+(m'-r')$, so $m'+r'\le2$ and $m'=1$.
Hence $\nu^{-1}(\Gamma)$ is a disjoint union of $m$ curves $\widetilde\Gamma_i$, each
mapped isomorphically onto $\Gamma$.
It is the set of zeros of $t$, because $t^m=u$.
The pull-back of the reduced divisor $\Gamma$ by the \'etale morphism $\nu$ is the
reduced divisor $\sum_i\widetilde\Gamma_i$.
So the divisor of $t^m=u$ on $\widetilde S$ is $m\sum_i\widetilde\Gamma_i$, and the divisor
of $t$ is $\tilde\rho^*(\tilde p)=\sum_i\widetilde\Gamma_i$.

(d) The field $\mathbb C(S)(t)$ is a Galois extension of $\mathbb C(S)$ whose Galois group
is generated by the automorphism $t\mapsto\zeta t$, because $t^m-u$ is irreducible and $\mathbb C$
contains the $m$-th roots of unity.
This automorphism preserves the integral closure of $\mathcal O(S_\Gamma)$ in
$\mathbb C(S)(t)$.
So it defines an automorphism $\sigma$ of $\widetilde S$ with $\nu\circ\sigma=\nu$, and
$\sigma$ multiplies $t$ by $\zeta$.
Let $x$ be a point of $\Gamma$, and let $W$, $\vartheta$, $\varepsilon$ and $\mathcal B$ be as in the
proof of (b).
The points of $\widetilde S$ over $x$ correspond to the $m$ roots of
$z^m=\varepsilon(x)$, which are nonzero.
The automorphism $\sigma$ multiplies the class of $z$, which is $t/\vartheta$, by $\zeta$.
So the group generated by $\sigma$, of order $m$, acts freely and transitively on these
$m$ points.
Each $\widetilde\Gamma_i$ contains exactly one of them, by (c).
Hence $\sigma$ permutes the $\widetilde\Gamma_i$ cyclically, and we may number them so
that $\sigma(\widetilde\Gamma_i)=\widetilde\Gamma_{i+1}$.
\end{proof}

\begin{lemma}\label{lem:polesup}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface with a
nowhere vanishing regular $2$-form $\omega$, and let $p$ be a closed point of $C$.
Let $\Gamma$ be a component of $\rho^*(p)$ of multiplicity $m\ge2$, and use the
notation of \cref{lem:cover}.
Then $\tilde p$ has an open neighborhood $\widetilde U_0$ with $\sigma(\widetilde U_0)=
\widetilde U_0$.
For $i\in\mathbb Z/m\mathbb Z$, let $\widetilde S_i$ be the complement in
$\tilde\rho^{-1}(\widetilde U_0)$ of the curves $\widetilde\Gamma_l$ with $l\ne i$.
Then there are regular functions $w_i$ on $\widetilde S_i$ such that
$(\tilde\rho,w_i)\colon\widetilde S_i\to\widetilde U_0\times\mathbb A^1$ is an isomorphism,
$\nu^*\omega=dt\wedge dw_i$, and $w_{i+1}\circ\sigma=\zeta^{-1}w_i$.
Every difference $w_j-w_i$ with $i\ne j$ is a rational function on $\widetilde U$ with a
pole of order at least $2$ at $\tilde p$.
\end{lemma}

\begin{proof}
The functions $w_i$ are obtained from one of them by the symmetry $\sigma$, and the same
symmetry makes the residue of a difference $w_j-w_i$ at $\tilde p$ vanish.
By \cref{lem:cover}, the fibers of $\tilde\rho$ other than $\tilde\rho^*(\tilde p)$
are reduced and irreducible, and $\widetilde\Gamma_0$ is a component of multiplicity $1$
of $\tilde\rho^*(\tilde p)$.
By \cref{lem:chart}(a), applied to $\tilde\rho$ with $\widetilde\Gamma_0$ as the chosen
component over $\tilde p$, there is an open neighborhood $\widehat U$ of $\tilde p$ over
which $\widetilde S\setminus(\widetilde\Gamma_1\cup\dots\cup\widetilde\Gamma_{m-1})$ is
trivial.
Since $\sigma$ fixes $\tilde p$, the intersection $\widetilde U_0$ of the sets
$\sigma^i(\widehat U)$ is an open neighborhood of $\tilde p$ with
$\sigma(\widetilde U_0)=\widetilde U_0$.
By \cref{lem:cover}(a), the differential $dt$ vanishes nowhere on $\widetilde U_0$.
\Cref{lem:chart}(b), applied to $\tilde\rho$, $\nu^*\omega$ and $t$, gives $w_0$ on
$\widetilde S_0$.

The automorphism $\sigma$ maps $\tilde\rho^{-1}(\widetilde U_0)$ onto itself and
$\widetilde\Gamma_l$ onto $\widetilde\Gamma_{l+1}$.
Hence $\sigma^i$ maps $\widetilde S_0$ isomorphically onto $\widetilde S_i$.
Put $w_i=\zeta^{-i}(w_0\circ\sigma^{-i})$ on $\widetilde S_i$.
Then $(\tilde\rho,w_i)$ is an isomorphism onto $\widetilde U_0\times\mathbb A^1$, since it
is the composite of $\sigma^{-i}$, of $(\tilde\rho,w_0)$, and of the automorphism of
$\widetilde U_0\times\mathbb A^1$ given by $\sigma^i$ and multiplication by $\zeta^{-i}$.
We have $t\circ\sigma^{-i}=\zeta^{-i}t$ and $\nu\circ\sigma^{-i}=\nu$.
So pulling back $\nu^*\omega=dt\wedge dw_0$ by $\sigma^{-i}$ gives
$\nu^*\omega=\zeta^{-i}dt\wedge d(w_0\circ\sigma^{-i})=dt\wedge dw_i$.
Since $\sigma^m$ is the identity and $\zeta^m=1$, the definition of $w_i$ depends only
on $i$ modulo $m$, and
$w_{i+1}\circ\sigma=\zeta^{-i-1}(w_0\circ\sigma^{-i})=\zeta^{-1}w_i$.

By \cref{lem:poles}(a), applied to $\tilde\rho$ and $\nu^*\omega$ with the components
$\widetilde\Gamma_i$ and $\widetilde\Gamma_j$, every difference $w_j-w_i$ with $i\ne j$ is a rational function on
$\widetilde U$ with a pole at $\tilde p$.
We expand rational functions on $\widetilde U$ as Laurent series in $t$ at $\tilde p$.
Since $\sigma$ fixes $\tilde p$ and $t\circ\sigma=\zeta t$, composition with $\sigma$
replaces $t$ by $\zeta t$ in these Laurent series.
Fix $l$ with $1\le l<m$, and put $B_i=w_{i+l}-w_i$, with indices modulo $m$.
Then $B_{i+1}\circ\sigma=\zeta^{-1}B_i$.
Comparing the coefficients of $t^{-1}$ in $B_{i+1}(\zeta t)=\zeta^{-1}B_i(t)$ shows that
$B_{i+1}$ and $B_i$ have the same coefficient of $t^{-1}$.
So all $B_i$ have the same coefficient of $t^{-1}$.
Their sum $\sum_{i=0}^{m-1}(w_{i+l}-w_i)$ is zero, because $i\mapsto i+l$ permutes the
residues modulo $m$.
Hence this coefficient is zero, and the pole of every $B_i$ has order at least $2$.
Every difference $w_j-w_i$ with $i\ne j$ is one of the $B_i$, with $l\equiv j-i$.

\end{proof}

\begin{proposition}\label{prop:mL}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface onto a
smooth projective curve $C$.
Let $p$ be a closed point of $C$ with $\rho^*(p)=mL$, where $m\ge2$ and $L$ is an
irreducible curve.
Let $\omega$ be a nowhere vanishing regular $2$-form on $\rho^{-1}(U_1)$ for an affine open
neighborhood $U_1$ of $p$, and define leading coefficients with $\omega$.
Let $U\subset U_1$ be an affine open neighborhood of $p$ and $u$ a function on $U$ as in
\cref{lem:cover}, which exist by \cref{lem:component}(a) and~(b), and take the notation of \cref{lem:cover,lem:polesup} for the
restriction of $\rho$ to $\rho^{-1}(U_1)$ with $\Gamma=L$.
For $i\ne j$ in $\mathbb Z/m\mathbb Z$, let $\tilde h_{ij}$ be the order of the pole of
$w_i-w_j$ at $\tilde p$.
These integers do not depend on the choice of the functions $w_i$ in \cref{lem:polesup}.
\begin{enumerate}
\item The integers $\tilde h_{ij}$ satisfy $\tilde h_{i+1,j+1}=\tilde h_{ij}\ge2$.
\item The number $\beta_p$ of \cref{def:betaintro} is
\[
\beta_p=\frac{m-1}m+\frac1{m^2}\sum_{j=1}^{m-1}\tilde h_{0j}\ \ge\ \frac{(m-1)(m+2)}{m^2},
\]
with equality if and only if $\tilde h_{ij}=2$ for all $i\ne j$.
\item There are an open neighborhood $U_0$ of $p$ and a regular function on $\rho^{-1}(U_0)$
of fiber degree $n=m^2$ whose leading coefficient $a_n$ satisfies $v_p(a_n)=n\beta_p$.
\end{enumerate}
\end{proposition}

\begin{proof}
The idea is to build on the cover a function $\tilde f$ whose $m$-th power is $\nu^*f$ for a
function $f$ on $S$.
The closure of the divisor of $f$ in a completion does not meet $D_p$, and
\cref{prop:formula} computes $\beta_p$ from the leading coefficient of $f$.

Let $w_i'$ be other functions with the properties of \cref{lem:polesup}, on the surfaces
$\widetilde S_i'$ defined with a neighborhood $\widetilde U_0'$ in place of $\widetilde U_0$.
By \cref{lem:chart}(c), applied to $\tilde\rho$ and $\nu^*\omega$, the difference
$b=w_i'-w_i$ lies in $\mathbb C(\widetilde U)$.
Its composite with $\tilde\rho$ is regular on $\widetilde S_i\cap\widetilde S_i'$, which
contains a nonempty open subset of $\widetilde\Gamma_i$.
So $b$ is regular at $\tilde p$.
Hence $w_i'-w_j'$ and $w_i-w_j$ differ by a function regular at $\tilde p$, and they have the
same pole order.

(a) By \cref{lem:cover}(d), the morphism $\tilde\rho\circ\sigma$ is the composite of
$\tilde\rho$ with the automorphism of $\widetilde U$ that multiplies $t$ by $\zeta$.
This automorphism fixes $\tilde p$.
So composition with $\sigma$ preserves the order at $\tilde p$ of a rational function on
$\widetilde U$.
From $w_{i+1}\circ\sigma=\zeta^{-1}w_i$ we get
$(w_{i+1}-w_{j+1})\circ\sigma=\zeta^{-1}(w_i-w_j)$, and hence
$\tilde h_{i+1,j+1}=\tilde h_{ij}$.
By \cref{lem:polesup}, $\tilde h_{ij}\ge2$.

(b) and (c).
By (a), the sum $e=\sum_{j\ne i}\tilde h_{ij}$ does not depend on $i$, and
$e=\sum_{j=1}^{m-1}\tilde h_{0j}$.
We apply \cref{lem:product} to the $\mathbb A^1$-fibration $\tilde\rho$ with the form
$\nu^*\omega$, at the point $\tilde p$.
Its hypotheses hold by \cref{lem:cover}(a)--(c) and \cref{lem:polesup}, for
$\widetilde U_0$, $t$, the functions $w_0,\dots,w_{m-1}$, all $n_j=1$ and the integer $e$.
So there is an open neighborhood $W\subset\widetilde U_0$ of $\tilde p$ over which the
function $\tilde f=t^e\prod_{i=0}^{m-1}w_i$ is regular.
Its divisor on $\tilde\rho^{-1}(W)$ is the sum of the images of the sections of $\tilde\rho$
given by $w_i=0$, for $i\in\mathbb Z/m\mathbb Z$.
We replace $\widetilde U_0$ by the intersection of the sets $\sigma^i(W)$.
This keeps $\sigma(\widetilde U_0)=\widetilde U_0$ and the conclusions of
\cref{lem:product}.

The points of $\widetilde U$ over a point $x$ of $U\setminus\{p\}$ are the $m$ points with
$t^m=u(x)$.
The multiplication of $t$ by $\zeta$ permutes them transitively.
The only point over $p$ is $\tilde p$.
So $\widetilde U_0$ is the preimage of its image $U_0$ in $U$.
The set $U_0$ is open, because its complement is the image of the closed set
$\widetilde U\setminus\widetilde U_0$ under the finite morphism $\widetilde U\to U$.
Since $L$ is the only component of $\rho^*(p)$, the surface $S_L$ of \cref{lem:cover} is
$\rho^{-1}(U)$.
Hence $\tilde\rho^{-1}(\widetilde U_0)=\nu^{-1}(\rho^{-1}(U_0))$.

The function $\tilde f^m$ is invariant under $\sigma$.
Indeed, $t\circ\sigma=\zeta t$ and $w_i\circ\sigma=\zeta^{-1}w_{i-1}$, so
$\tilde f\circ\sigma=\zeta^{e-m}\tilde f=\zeta^e\tilde f$.
By \cref{lem:cover}(b), the function field of $\widetilde S$ is
$\mathbb C(S)(t)=\mathbb C(S)[t]/(t^m-u)$, with basis $1,t,\dots,t^{m-1}$ over
$\mathbb C(S)$.
By \cref{lem:cover}(d), the automorphism $\sigma$ fixes $\mathbb C(S)$ and multiplies $t$ by
$\zeta$.
So an element $\sum_{i=0}^{m-1}g_it^i$ with $g_i\in\mathbb C(S)$ is invariant under $\sigma$
only if $g_i=0$ for $i\ne0$.
Hence $\tilde f^m=\nu^*f$ for a rational function $f$ on $S$.
Let $W'$ be an affine open subset of $\rho^{-1}(U_0)$.
Then $\nu^{-1}(W')$ is the spectrum of the integral closure of $\mathcal O(W')$ in
$\mathbb C(S)(t)$, because $\nu$ is a normalization.
So $f$ is integral over $\mathcal O(W')$, and $f\in\mathcal O(W')$ because the smooth
surface $W'$ is normal.
Hence $f$ is regular on $\rho^{-1}(U_0)$.

We compute the leading coefficient of $f$.
Let $y$ be a coordinate of the generic fiber of $\rho$ with $\omega=du\wedge dy$
(\cref{lem:chart}(c)).
By \cref{lem:cover}(b), $y$ is a coordinate of the generic fiber of $\tilde\rho$.
On $\widetilde S$ we have
$\nu^*\omega=du\wedge dy=dt\wedge d(mt^{m-1}y)$, because $du=mt^{m-1}\,dt$.
So $\tilde y=mt^{m-1}y$ is a coordinate of the generic fiber of $\tilde\rho$ with
$\nu^*\omega=dt\wedge d\tilde y$.
Since $f$ is regular on $\rho^{-1}(U_0)$, it is a polynomial in $y$ with coefficients in
$\mathbb C(C)$.
Let $n$ be its degree, and let $a_n$ be the coefficient of $y^n$.
In terms of $\tilde y$, the function $\nu^*f$ has the leading coefficient
$\tilde a_n=a_n/(mt^{m-1})^n$, where $a_n$ is viewed as a function of $t^m=u$.
Write $v_{\tilde p}$ for the order at $\tilde p$ of a rational function on $\widetilde U$.
Since $u$ vanishes to order $m$ at $\tilde p$, we get
\begin{equation}\label{eq:upstairs}
v_{\tilde p}(\tilde a_n)=mv_p(a_n)-(m-1)n .
\end{equation}
On the other hand, every $w_i-\tilde y$ lies in $\mathbb C(\widetilde U)$ by
\cref{lem:chart}(c), applied to $\tilde\rho$ and $\nu^*\omega$.
So $\tilde f$ is a polynomial of degree $m$ in $\tilde y$ with leading coefficient $t^e$,
and $\nu^*f=\tilde f^m$ has degree $m^2$ and leading coefficient $t^{em}$.
Hence $n=m^2$, and \eqref{eq:upstairs} gives $em=mv_p(a_n)-(m-1)m^2$, that is,
$v_p(a_n)=e+m(m-1)$.

Let $V$ be a completion of $(S,\rho)$ (\cref{def:completion}).
We show that the closure in $V$ of the divisor of $f$ on $\rho^{-1}(U_0)$ does not meet
$D_p$.
The zero set of $f$ is the image under $\nu$ of the zero set of $\tilde f$, because $\nu$ is
surjective.
The zero set of $\tilde f$ is the union of the images of the sections
$\tilde\iota_i\colon\widetilde U_0\to\widetilde S_i$ of $\tilde\rho$ given by $w_i=0$.
The morphism $\widetilde U_0\to U_0$ is finite, hence proper
\cite[Chapter~II, Exercise~4.1]{Hartshorne}.
The morphism $\bar\rho^{-1}(U_0)\to U_0$ is separated.
So the morphism $\nu\circ\tilde\iota_i$ from $\widetilde U_0$ to $\bar\rho^{-1}(U_0)$ over
$U_0$ is proper \cite[Chapter~II, Corollary~4.8(e)]{Hartshorne}, and its image is closed.
Hence the zero set of $f$ is closed in $\bar\rho^{-1}(U_0)$.
It lies in $S$, so its closure in $V$ does not meet $D_p$.

The fiber over $p$ is singular, because it is not reduced.
By \cref{prop:formula}, $v_p(a_n)=n\beta_p$.
So $m^2\beta_p=e+m(m-1)$, which is the formula of (b).
Also $f$ is a function as in (c).
The inequality and the case of equality in (b) follow from $\tilde h_{0j}\ge2$ and (a).
\end{proof}

\subsection{The lower bound}\label{subsec:lowerbound}
We bound $\beta_p$ from below by a number $\delta_p$ that depends only on the
multiplicities of the components of the fiber.

\begin{definition}\label{def:delta}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration, let $p$ be a point of $C$, and let
$\rho^*(p)=\sum_j\mu_j\Gamma_j$.
We define
\[
\delta_p=
\begin{cases}
1-\dfrac1k&\text{if the fiber is reduced with $k$ components,}\\[2.5ex]
\max\limits_{\mu_j\ge2}\Bigl(1+\dfrac{\mu_j-2}{\mu_j^2}\Bigr)
&\text{if the fiber is not reduced.}
\end{cases}
\]
\end{definition}
The number $\delta_p$ is $0$ for a reduced and irreducible fiber, less than $1$ for a
reduced fiber, and at least $1$ for a fiber that is not reduced.

Removing a component from a fiber decreases $\beta_p$.
Together with \cref{prop:game}(d) and \cref{prop:mL}, this gives the lower bound.

\begin{lemma}\label{lem:remove}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface onto a
smooth projective curve $C$, and let $p$ be a closed point of $C$.
Let $\omega$ be a nowhere vanishing regular $2$-form on $\rho^{-1}(U_1)$ for an open
neighborhood $U_1$ of $p$.
Let $\Gamma$ be a component of $\rho^*(p)$, and suppose that $\rho^*(p)$ has another
component.
Put $S'=S\setminus\Gamma$, and let $\rho'\colon S'\to C$ be the restriction of $\rho$.
Then $\rho'$ is an $\mathbb A^1$-fibration on the smooth affine surface $S'$.
The numbers $\beta_p(\rho)$ and $\beta_p(\rho')$ of \cref{def:betaintro} for $\rho$ and for
$\rho'$ satisfy $\beta_p(\rho')<\beta_p(\rho)$.
\end{lemma}

\begin{proof}
The idea is that a completion of $S$ is also one of $S'$, in which the closure of $\Gamma$ is
added to $D_p$.
The divisor $G_p$ then changes by a positive multiple of a divisor on which $K_V+T$ is
negative.

The surface $S'$ is affine, as the complement of a curve in $S$ (\cref{lem:complement}).
The morphism $\rho'$ is surjective, because $\rho^*(p)$ has a component other than $\Gamma$,
and its general fibers are those of $\rho$.
So $\rho'$ is an $\mathbb A^1$-fibration.
Let $V$ be a completion of $(S,\rho)$, with boundary $D$, and let
$\bar\Gamma$ be the closure of $\Gamma$ in $V$.
Then $V$ is a completion of $(S',\rho')$, with boundary $D\cup\bar\Gamma$.
The section $T$ and the component $F'_p$ are the same for $\rho$ and $\rho'$.
The components of $\bar\rho^*(p)$ in the boundary of $S'$ are those of $D_p$ and $\bar\Gamma$.
The fiber $\rho^*(p)$ is reducible, so $\beta_p(\rho)>0$ by \cref{prop:positive}.
Hence $D_p$ is nonempty, by \cref{def:betaintro}.
By \cref{lem:boundary}, applied to $\rho$ and to $\rho'$, we have $F'_p\in D_p$, and the
intersection matrices of $D_p$ and of $D_p\cup\{\bar\Gamma\}$ are negative definite.

By \cref{lem:boundary}, $T\cdot E$ is $1$ for $E=F'_p$ and $0$ for the other components $E$
of $\bar\rho^*(p)$.
The curve $\bar\Gamma$ meets $D_p$.
Indeed, $\Gamma$ is isomorphic to $\mathbb A^1$ by \cref{lem:fibers}(a), so $\Gamma$ is not
complete, and $\bar\Gamma$ meets $D$.
Since $\bar\Gamma\ne F'_p$, we have $T\cdot\bar\Gamma=0$, so $\bar\Gamma$ does not meet $T$.
It also does not meet the boundary components over other points of $\bar C$.
Since the coefficients of $G_p$ are positive (\cref{def:betaintro}), we get
$G_p\cdot\bar\Gamma>0$.

Since the intersection matrix of $D_p$ is nondegenerate, there is a unique
$\mathbb Q$-divisor $G_\Gamma$ supported on $D_p$ with $(\bar\Gamma+G_\Gamma)\cdot E=0$ for
every component $E$ of $D_p$.
Then $(\bar\Gamma+G_\Gamma)^2<0$, because $\bar\Gamma+G_\Gamma$ is a nonzero divisor
supported on $D_p\cup\{\bar\Gamma\}$.
Since $G_\Gamma$ is supported on $D_p$, we have $(\bar\Gamma+G_\Gamma)\cdot G_\Gamma=0$, and
hence $(\bar\Gamma+G_\Gamma)\cdot\bar\Gamma=(\bar\Gamma+G_\Gamma)^2$.
Put
\[
G'_p=G_p-\frac{G_p\cdot\bar\Gamma}{(\bar\Gamma+G_\Gamma)^2}\,(\bar\Gamma+G_\Gamma).
\]
Then $G'_p\cdot E=G_p\cdot E$ for every component $E$ of $D_p$, and $G'_p\cdot\bar\Gamma=0$.
So $G'_p$ is the divisor $G_p$ of \cref{def:betaintro} for $\rho'$, and
\[
\beta_p(\rho')-\beta_p(\rho)=-\frac{G_p\cdot\bar\Gamma}{(\bar\Gamma+G_\Gamma)^2}\,
(K_V+T)\cdot(\bar\Gamma+G_\Gamma).
\]

We compute $T\cdot(\bar\Gamma+G_\Gamma)$.
The number $T\cdot G_\Gamma$ is the coefficient of $F'_p$ in $G_\Gamma$, by the values of
$T\cdot E$ for the components $E$ of $D_p$.
Since $G_p\cdot E=-1$ for $E=F'_p$ and $G_p\cdot E=0$ for the other components of $D_p$, we
get $G_p\cdot G_\Gamma=-T\cdot G_\Gamma$.
Since $G_p$ is supported on $D_p$, we have $G_p\cdot(\bar\Gamma+G_\Gamma)=0$.
Hence $T\cdot(\bar\Gamma+G_\Gamma)=T\cdot G_\Gamma=-G_p\cdot G_\Gamma=G_p\cdot\bar\Gamma$.

We compute $K_V\cdot(\bar\Gamma+G_\Gamma)$ with the $2$-form.
Shrink $U_1$ so that $\bar\rho^{-1}(U_1)$ meets no component of $D$ other than $T$ and
those of $D_p$.
Then $\bar\rho^{-1}(U_1)\setminus(T\cup D_p)=\rho^{-1}(U_1)$.
On $\bar\rho^{-1}(U_1)$, the form $\omega$ is a rational section of the canonical sheaf of
$V$, regular and without zeros on $\rho^{-1}(U_1)$.
So its divisor there is $cT+Z_p$ with an integer $c$ and a divisor $Z_p$ supported on $D_p$.
For every complete curve $E'$ in $\bar\rho^{-1}(U_1)$, this gives
$K_V\cdot E'=(cT+Z_p)\cdot E'$.
A general fiber $\ell$ of $\bar\rho$ over $U_1$ is a smooth rational curve with $\ell^2=0$
(\cref{lem:boundary}).
So $K_V\cdot \ell=-2$ by the adjunction formula \cite[Chapter~V, Proposition~1.5]{Hartshorne},
while $(cT+Z_p)\cdot \ell=c$.
Hence $c=-2$.
Applied to $E'=\bar\Gamma$ and to the components $E'$ of $D_p$, this gives
\[
K_V\cdot(\bar\Gamma+G_\Gamma)=-2\,T\cdot(\bar\Gamma+G_\Gamma)+Z_p\cdot(\bar\Gamma+G_\Gamma)
=-2\,G_p\cdot\bar\Gamma ,
\]
because $Z_p$ is supported on $D_p$.

Together, $(K_V+T)\cdot(\bar\Gamma+G_\Gamma)=-G_p\cdot\bar\Gamma$, and
\[
\beta_p(\rho')-\beta_p(\rho)=\frac{(G_p\cdot\bar\Gamma)^2}{(\bar\Gamma+G_\Gamma)^2}<0 .\qedhere
\]
\end{proof}

\begin{theorem}\label{thm:lowerbound}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface onto a
smooth projective curve $C$, and let $p$ be a closed point of $C$.
Suppose that a nowhere vanishing regular $2$-form is given on $\rho^{-1}(U_1)$ for an open
neighborhood $U_1$ of $p$, and define $\eta_p$ (\cref{sec:reduced}) with this form.
Let $\delta_p$ be as in \cref{def:delta}.
Then $\beta_p\ge\max(\delta_p,\eta_p)$.
Moreover, $\beta_p=\max(\delta_p,\eta_p)$ if and only if one of the following holds.
\begin{enumerate}
\item The fiber $\rho^*(p)$ is reduced.
\item In the notation of \cref{prop:mL}, the fiber $\rho^*(p)$ is $mL$, where $m\ge2$ and $L$
is irreducible, and $\tilde h_{ij}=2$ for all $i\ne j$.
\end{enumerate}
In case~(a), we have $\beta_p=\eta_p$, and $\beta_p=\delta_p$ if and only if the integers
$h_{ij}$ of \cref{def:poles} equal $1$ for all $i\ne j$.
In case~(b), we have $\beta_p=\delta_p=(m-1)(m+2)/m^2$ and $\eta_p=0$.
In particular, $\beta_p>\max(\delta_p,\eta_p)$ if $\rho^*(p)$ is not reduced and has at
least two components.
\end{theorem}

\begin{proof}
The idea is to remove components of the fiber.
This decreases $\beta_p$ by \cref{lem:remove}.
What remains is either a reduced fiber, where \cref{prop:game}(d) gives $\beta_p=\eta_p$, or
a fiber $mL$, where \cref{prop:mL} bounds $\beta_p$.
We may assume that $U_1$ is affine, as \cref{prop:mL} requires.
For a set of components of $\rho^*(p)$ that does not contain all of them, the complement in
$S$ of their union is a smooth affine surface (\cref{lem:complement}).
The restriction of $\rho$ to it is an $\mathbb A^1$-fibration with the restricted $2$-form,
by \cref{lem:remove} applied to one component at a time.
By the same lemma, its number $\beta_p$ is at most $\beta_p(\rho)$, with equality only if
no component was removed.
Let $k=\#\{j:\mu_j=1\}$ for $\rho^*(p)=\sum_j\mu_j\Gamma_j$.

\emph{The bound by $\eta_p$.}
If $k\le1$, then $\eta_p=0\le\beta_p$ by \cref{prop:positive}, with equality if and only if
the fiber is reduced and irreducible.
Let $k\ge2$, and let $\rho''$ be the restriction of $\rho$ to the complement $S''$ of the
components of multiplicity at least $2$.
Its fiber over $p$ is $\sum_{\mu_j=1}\Gamma_j$, which is reduced.
The surfaces $S_{\Gamma_i}$ of \cref{lem:component} are the same for $\rho$ and for
$\rho''$.
So the integers $h_{ij}$ and the number $\eta_p$ are the same for $\rho$ and for $\rho''$.
By \cref{prop:game}(d), $\beta_p(\rho'')=\eta_p$.
Hence $\beta_p\ge\eta_p$, with equality if and only if the fiber is reduced.

\emph{The bound by $\delta_p$.}
If $\rho^*(p)$ is reduced with $k$ components, then $\delta_p=1-1/k\le\eta_p$ by
\cref{prop:game}(c), with equality if and only if $k=1$ or $h_{ij}=1$ for all $i\ne j$.
If $\rho^*(p)$ is not reduced, let $\Gamma$ be a component of $\rho^*(p)$ of multiplicity $m\ge2$, and let
$\rho_\Gamma$ be the restriction of $\rho$ to the complement of the other components.
Its fiber over $p$ is $m\Gamma$.
By \cref{prop:mL}, $\beta_p(\rho_\Gamma)\ge(m-1)(m+2)/m^2=1+(m-2)/m^2$, with equality if
and only if the integers $\tilde h_{ij}$ of $\rho_\Gamma$ all equal $2$.
Hence $\beta_p\ge1+(m-2)/m^2$, strictly if $\rho^*(p)\ne m\Gamma$.
Taking the maximum over $\Gamma$ gives $\beta_p\ge\delta_p$.

\emph{Equality.}
If the fiber is reduced, then $\beta_p=\eta_p\ge\delta_p$, so that
$\beta_p=\max(\delta_p,\eta_p)$.
Moreover, $\beta_p=\delta_p$ if and only if $h_{ij}=1$ for all $i\ne j$.
If $\rho^*(p)=mL$ with $m\ge2$, then $k=0$ and $\eta_p=0<1\le\delta_p$.
In this case $\beta_p=\max(\delta_p,\eta_p)$ if and only if $\beta_p=\delta_p$, that is, if
and only if all $\tilde h_{ij}$ equal $2$, by \cref{prop:mL}.
If $\rho^*(p)$ is not reduced and has at least two components, then $\beta_p>\eta_p$ by the
equality statement proved above for $\eta_p$.
The bound by $\delta_p$ is strict for every component $\Gamma$ of multiplicity at least $2$,
so $\beta_p>\delta_p$.
\end{proof}

\subsection{Attainment of the bound}\label{subsec:attained}
We show that the bound of \cref{cor:lower} is attained at every fiber, with results of
Artin \cite{A62} on curves whose positive cycles have arithmetic genus at most $0$.
For a divisor $\Lambda$ on a smooth projective surface $V$, Artin calls the number
$1+(\Lambda^2+K_V\cdot\Lambda)/2$ the arithmetic genus of $\Lambda$ \cite[\S1]{A62}.

\begin{lemma}\label{lem:arithmetic}
Let $\bar\rho\colon V\to\bar C$ be a $\mathbb P^1$-fibration, and let $F$ be a fiber of
$\bar\rho$.
Then every nonzero effective divisor $\Lambda$ whose components are components of $F$ satisfies
$\Lambda^2+K_V\cdot\Lambda\le-2$.
\end{lemma}

\begin{proof}
We contract $(-1)$-curves of the fiber until it is irreducible, and we follow
$\Lambda^2+K_V\cdot\Lambda$ through each contraction.
We use induction on the number of components of $F$.
By \cref{subsec:completions}, $F\cdot E=0$ for every component $E$ of $F$, and $K_V\cdot F=-2$.

Suppose that $F$ has one component $E$, and write $F=\mu E$ with $\mu\ge1$.
Then $\mu E^2=F\cdot E=0$ and $\mu(K_V\cdot E)=K_V\cdot F=-2$.
The Riemann--Roch theorem \cite[Chapter~V, Theorem~1.6]{Hartshorne}, applied to the divisor
$-E$, shows that $E^2+K_V\cdot E$ is even.
So $K_V\cdot E\ne-1$, and hence $\mu=1$ and $K_V\cdot E=-2$.
Every $\Lambda$ as in the lemma is $bE$ with an integer $b\ge1$, and $\Lambda^2+K_V\cdot\Lambda=-2b\le-2$.

Suppose that $F$ has at least two components.
By \cref{lem:minusone}, some component $E_0$ of $F$ is a $(-1)$-curve.
By \cref{lem:contraction}, there is a morphism $\chi\colon V\to V_1$ onto a
smooth projective surface that is the blow-up of a point with exceptional curve $E_0$, and
$\bar\rho=\bar\rho_1\circ\chi$ for a $\mathbb P^1$-fibration $\bar\rho_1\colon V_1\to\bar C$.
The fiber $F_1$ of $\bar\rho_1$ with $\chi^*F_1=F$ has one component fewer than $F$.
Let $\Lambda_1$ be the divisor $\sum_\Theta b_\Theta\,\chi(\Theta)$ on $V_1$, where $b_\Theta$ is
the coefficient of $\Theta$ in $\Lambda$ and $\Theta$ runs over the components of $F$ other than
$E_0$.
The divisors $\Lambda$ and $\chi^*\Lambda_1$ agree outside $E_0$, so $\Lambda=\chi^*\Lambda_1+aE_0$ with an
integer $a$.
We have $K_V\sim\chi^*K_{V_1}+E_0$, $E_0^2=-1$, $\chi^*X\cdot\chi^*X'=X\cdot X'$ and
$\chi^*X\cdot E_0=0$ for divisors $X$ and $X'$ on $V_1$
\cite[Chapter~V, Propositions~3.2 and~3.3]{Hartshorne}.
Hence
\[
\Lambda^2+K_V\cdot\Lambda=\Lambda_1^2+K_{V_1}\cdot\Lambda_1-a(a+1).
\]
Since $a$ is an integer, $a(a+1)\ge0$.
If $\Lambda_1\ne0$, the induction hypothesis gives $\Lambda_1^2+K_{V_1}\cdot\Lambda_1\le-2$.
If $\Lambda_1=0$, then $\Lambda=aE_0$ with $a\ge1$, and $\Lambda^2+K_V\cdot\Lambda=-a(a+1)\le-2$.
\end{proof}

\begin{theorem}\label{thm:attained}
Let $\rho\colon S\to C$ be an $\mathbb A^1$-fibration on a smooth affine surface, let $p$
be a point of $C$, and let $\omega$ be a nowhere vanishing regular $2$-form on
$\rho^{-1}(U_1)$ for an open neighborhood $U_1$ of $p$.
Define leading coefficients with $\omega$.
Then there are an open neighborhood $U\subset U_1$ of $p$, an integer $n\ge1$ and a regular
function on $\rho^{-1}(U)$ of fiber degree $n$ whose leading coefficient $a_n$ satisfies
$v_p(a_n)=n\beta_p$.
\end{theorem}

\begin{proof}
The idea is to find, near the fiber over $p$, a section of the line bundle of a multiple of
$T+G_p$ that has no zero on the curves of $D_p$.
A result of Artin \cite[Theorem~(2.3), Corollary~(2.6)]{A62} trivializes this line bundle near these curves, and the vanishing of the
first cohomology of the structure sheaf near the fiber lifts the trivializing section.
Then \cref{prop:formula} computes the order of the leading coefficient.

Let $V$ be a completion of $(S,\rho)$, with the notation of
\cref{lem:boundary} and \cref{def:betaintro}.
If $D_p$ is empty, we replace $V$ by its blow-up at $o_p$, as in the proof of
\cref{cor:lower}.
So we may assume that $D_p$ is nonempty.
Let $\Xi$ be the union of the curves of $D_p$, and put $F=\bar\rho^*(p)$.
By \cref{lem:boundary}(c), $\Xi$ is connected, and the intersection matrix of its components
is negative definite.
The coefficients of $G_p$ are positive rational numbers (\cref{subsec:beta}).
Fix an integer $n_0\ge1$ such that $n_0G_p$ has integral coefficients.
Then all coefficients of $n_0G_p$ are positive integers.
For every component $E$ of $D_p$, we have $T\cdot E=-G_p\cdot E$ by \cref{lem:boundary}(c)
and \cref{def:betaintro}, so $n_0(T+G_p)\cdot E=0$.

\emph{A trivialization near $\Xi$.}
By \cref{lem:arithmetic}, every nonzero effective divisor supported on $\Xi$ has arithmetic
genus at most $0$.
Together with the negative definiteness, this is condition~(b) of
\cite[Theorem~(2.3)]{A62} for the curve $\Xi$ on the smooth projective surface $V$.
By \cite[Corollary~(2.6)]{A62}, the divisor $n_0(T+G_p)$ is linearly equivalent to a divisor
$\Sigma$ that does not meet $\Xi$.
Let $f_1$ be a rational function on $V$ with $n_0(T+G_p)=\Sigma+\operatorname{div}(f_1)$, and let $W$
be the complement of the support of $\Sigma$ in $V$.
Then $W$ is an open neighborhood of $\Xi$, and $\operatorname{div}(f_1)=n_0(T+G_p)$ on $W$.

\emph{Vanishing of a cohomology group.}
For $j\ge1$, we regard $jF$ also as the closed subscheme of $V$ with ideal sheaf
$\mathcal O_V(-jF)$.
By \cref{lem:arithmetic}, every nonzero effective divisor $\Lambda\le jF$ has arithmetic genus at
most $0$, so $H^1(jF,\mathcal O_{jF})=0$ by \cite[Theorem~(1.7)]{A62}.
The morphism $\bar\rho$ is projective.
Indeed, the graph $V\to V\times\bar C$ is a closed immersion, because $\bar C$ is separated.
It is followed by the closed immersion of $V\times\bar C$ into the product of a projective
space with $\bar C$ given by a projective embedding of $V$.
Let $R$ be the local ring of $\bar C$ at $p$, with maximal ideal $\mathfrak m$ generated by a
local coordinate $u$.
Near the fiber over $p$, the divisor of $u$ is $F$, so the ideal generated by $u^j$ is
$\mathcal O_V(-jF)$.
Hence the closed subscheme $V\times_{\bar C}\operatorname{Spec}(R/\mathfrak m^j)$ of $V$ is
$jF$.
So the theorem on formal functions \cite[Chapter~III, Theorem~11.1]{Hartshorne} shows that the
completion of the stalk at $p$ of $R^1\bar\rho_*\mathcal O_V$ is the inverse limit of the
groups $H^1(jF,\mathcal O_{jF})$, which is $0$.
The sheaf $R^1\bar\rho_*\mathcal O_V$ is coherent \cite[Chapter~III, Theorem~8.8(b)]{Hartshorne}.
Let $M$ be its stalk at $p$.
It is a finitely generated $R$-module, and $M/\mathfrak mM$ equals
$\widehat M/\mathfrak m\widehat M$.
The completion $\widehat M$ is $0$, so $M=0$ by Nakayama's lemma.

The support of the coherent sheaf $R^1\bar\rho_*\mathcal O_V$ is closed and does not
contain $p$.
Choose an affine open neighborhood $U\subset U_1$ of $p$ that does not meet this
support and contains no point $p'\ne p$ with $D_{p'}$ nonempty.
Put $V_U=\bar\rho^{-1}(U)$.
By \cref{lem:boundary}(b), the boundary components that meet $V_U$ are $T$ and the curves of
$D_p$, so $V_U\setminus(T\cup \Xi)=\rho^{-1}(U)$.
Since $U$ is affine, $H^1(V_U,\mathcal O_V)$ is the group of sections over $U$ of
$R^1\bar\rho_*\mathcal O_V$ \cite[Chapter~III, Corollary~8.2 and Proposition~8.5]{Hartshorne}, which
is $0$.
For $j\ge1$, the exact sequence
$0\to\mathcal O_V((j-1)T)\to\mathcal O_V(jT)\to\mathcal O_V(jT)\otimes\mathcal O_T\to0$ on $V_U$
gives an exact sequence
\[
H^1(V_U,\mathcal O_V((j-1)T))\to H^1(V_U,\mathcal O_V(jT))\to
H^1(V_U,\mathcal O_V(jT)\otimes\mathcal O_T).
\]
The last group is the first cohomology group of a quasi-coherent sheaf on the curve
$T\cap V_U$ \cite[Chapter~III, Lemma~2.10]{Hartshorne}.
This curve is isomorphic to the affine curve $U$, so the group is $0$
\cite[Chapter~III, Theorem~3.5]{Hartshorne}.
By induction on $j$, we get $H^1(V_U,\mathcal O_V(n_0T))=0$.

\emph{The function.}
On $V_U$, the divisor $n_0(T+G_p)-n_0G_p$ is $n_0T$, so there is an exact sequence
\[
0\to\mathcal O_V(n_0T)\to\mathcal O_V(n_0(T+G_p))\to\mathcal Q\to0 ,
\qquad \mathcal Q=\mathcal O_V(n_0(T+G_p))\otimes\mathcal O_{n_0G_p} .
\]
We identify the sections of $\mathcal O_V(n_0(T+G_p))$ over an open set with $0$ and the
rational functions whose divisor plus $n_0(T+G_p)$ is effective on this set.
The function $1/f_1$ is a section of $\mathcal O_V(n_0(T+G_p))$ over $W\cap V_U$.
Since $\mathcal Q$ is supported on $\Xi$, which lies in $W\cap V_U$, the image of $1/f_1$ in
$\mathcal Q$ extends by $0$ to a section of $\mathcal Q$ over $V_U$.
Since $H^1(V_U,\mathcal O_V(n_0T))=0$, this section is the image of a section $f$ of
$\mathcal O_V(n_0(T+G_p))$ over $V_U$.
Then $f-1/f_1$ is a section of $\mathcal O_V(n_0T)$ over $W\cap V_U$.
On $W\cap V_U$, where $\operatorname{div}(f_1)=n_0(T+G_p)$, the function $f_1f$ is regular.
The function $f_1f-1=f_1(f-1/f_1)$ is either $0$ or satisfies
\[
\operatorname{div}(f_1f-1)=\operatorname{div}(f_1)+\operatorname{div}(f-1/f_1)\ge
n_0(T+G_p)-n_0T=n_0G_p .
\]
Since every coefficient of $n_0G_p$ is positive, $f_1f-1$ vanishes on $\Xi$.
Hence $f_1f$ is a unit of the local ring of $V$ at every point of $\Xi$.

Put $B=\operatorname{div}(f)+n_0(T+G_p)$ on $V_U$, an effective divisor.
On $W\cap V_U$ it equals $\operatorname{div}(f_1f)$, so its support does not meet $\Xi$.
The divisor of $f$ on $\rho^{-1}(U)=V_U\setminus(T\cup \Xi)$ is the restriction of $B$, so
$f$ is regular on $\rho^{-1}(U)$ \cite[Chapter~II, Proposition~6.3A]{Hartshorne}.
The closure $Z_f$ in $V$ of this divisor meets $V_U$ in a subset of the support of $B$.
Since $\Xi$ lies in $V_U$, the curve $Z_f$ does not meet $\Xi$.
The section $T$ meets $\Xi$, so it is not a component of $B$, and the order of $f$ along $T$ is
$-n_0$.
A nonzero rational function on $C$ has order $0$ along $T$, because $T$ maps onto
$\bar C$.
So $f$ does not lie in $\mathbb C(C)$, and its fiber degree $n$ is at least $1$.
By \cref{prop:formula}, applied to $f$ on $\rho^{-1}(U)$, the leading coefficient of $f$
satisfies $v_p(a_n)=n\beta_p$.
\end{proof}

For reduced fibers and for irreducible fibers, \cref{prop:game}(b) and~(d) and
\cref{prop:mL}(c) give functions as in \cref{thm:attained} without the results of
\cite{A62}.

\begin{theorem}\label{thm:meaning}
Let $S$ be a smooth affine surface with trivial canonical bundle, let
$\rho\colon S\to C$ be an $\mathbb A^1$-fibration onto a smooth projective curve $C$, and
let $p$ be a point of $C$.
Let $\omega$ be a nowhere vanishing regular $2$-form on $S$, and define leading
coefficients with $\omega$.
Then
\[
\beta_p=\min_f\frac{v_p(a_n)}{n},
\]
where $f$ runs over the regular functions of fiber degree $n\ge1$ on $\rho^{-1}(U)$ for
open neighborhoods $U$ of $p$, and $a_n$ is the leading coefficient of $f$.
\end{theorem}

\begin{proof}
Every $f$ satisfies $v_p(a_n)\ge n\beta_p$ by \cref{cor:lower}, and the function of
\cref{thm:attained} satisfies $v_p(a_n)=n\beta_p$.
\end{proof}

\subsection{Proofs of the results on the fibers}\label{subsec:corollaries}
\Cref{thm:fibers,cor:platonic} follow from the inequality $\sum_p\delta_p<2$, which
\cref{thm:beta,thm:lowerbound} give.

\begin{proof}[Proof of \cref{thm:fibers}]
By \cref{thm:beta}, $C$ is isomorphic to $\mathbb P^1$ and $\sum_p\beta_p<2$.
The surface $S$ carries a nowhere vanishing regular $2$-form, because its canonical bundle
is trivial.
So \cref{thm:lowerbound} gives $\delta_p\le\beta_p$ for every $p$, and $\sum_p\delta_p<2$.
A fiber with a component of multiplicity $m\ge2$ has
\[
\delta_p\ge\frac{(m-1)(m+2)}{m^2}=1+\frac{m-2}{m^2}\ge1 .
\]
A reduced fiber with $k\ge2$ components has $\delta_p=1-1/k\ge1/2$.

(a) Two fibers that are not reduced would give $\sum_p\delta_p\ge2$.

(b) If all fibers are reduced, four reducible fibers would give $\sum_p\delta_p\ge2$.
For three reducible fibers with $k_1$, $k_2$ and $k_3$ components, the inequality
$\sum_i(1-1/k_i)<2$ is equivalent to $1/k_1+1/k_2+1/k_3>1$.
Order the numbers so that $k_1\le k_2\le k_3$.
Then $k_1=2$, since otherwise the sum is at most $1$.
If $k_2=2$, then $k_3$ is arbitrary.
If $k_2=3$, then $1/k_3>1/6$, so $k_3\in\{3,4,5\}$.
If $k_2\ge4$, then $1/k_2+1/k_3\le1/2$, which is excluded.

(c) Let $\rho^*(p)$ be a fiber that is not reduced, so that $\delta_p\ge1$.
By (a), every other singular fiber is reduced, hence reducible, and contributes at least
$1/2$.
Two of them would give $\sum_p\delta_p\ge2$, so at most one other fiber is singular.
Suppose that $\rho^*(p)$ has a component of multiplicity $m\ge3$, and that the other
singular fiber has $k$ components.
By the display above, $\delta_p\ge1+(m-2)/m^2$.
Then $1+(m-2)/m^2+1-1/k<2$, that is, $1/k>(m-2)/m^2$.
Hence $k<m^2/(m-2)$.
\end{proof}

\Cref{tab:delta} lists, for $m\le8$, the contribution $1+(m-2)/m^2$ of a component of
multiplicity $m$ to $\delta_p$ and the largest $k$ with $k<m^2/(m-2)$
(\cref{thm:fibers}(c)).
The values $1+(m-2)/m^2$ are not monotone in $m$.
The largest of them, $9/8$, occurs for $m=4$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lccccccc@{}}
\toprule
$m$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$ & $8$ \\
\midrule
$1+(m-2)/m^2$ & $1$ & $10/9$ & $9/8$ & $28/25$ & $10/9$ & $54/49$ & $35/32$ \\
largest $k$ with $k<m^2/(m-2)$ & & $8$ & $7$ & $8$ & $8$ & $9$ & $10$ \\
\bottomrule
\end{tabular}
\vspace{6pt}
\caption{Bounds for a component of multiplicity $m$.
For $m=2$, \cref{thm:fibers}(c) gives no bound.}
\label{tab:delta}
\end{table}

\begin{remark}\label{rem:pullback}
\Cref{thm:fibers}(a) does not hold for surfaces whose canonical class is only torsion,
because the bound $\beta_p\ge\delta_p$ of \cref{thm:lowerbound} can fail.
Blow up the Hirzebruch surface $\Sigma_1$, with its $(-1)$-section $T$, three times over
each of two fibers.
The three centers are the following, in this order:
\begin{enumerate}
\item a point of the fiber that is not on $T$;
\item the intersection point of the two components of the fiber;
\item a point of the last exceptional curve that lies on no other curve of the fiber.
\end{enumerate}
Each of the two fibers becomes $F'+E_1+2E_2+2E_3$, where $F'$ is the proper transform of the
original fiber and $E_i$ is the $i$-th exceptional curve.
The curves $F'$, $E_2$, $E_1$ form a chain of $(-2)$-curves.
Remove $T$ and the two chains, and let $S$ be the complement.
Then $A^2=-1+\frac34+\frac34=\frac12$, so by \cref{prop:converse} the surface $S$ is affine
unless it contains a complete curve $\Theta$.
Contract $T$ to a point $o$ of $\mathbb P^2$, and choose affine coordinates $(a,b)$ in which
the two fibers are the lines $a=0$ and $a=1$ and the first centers are $(0,0)$ and $(1,0)$.
Then $o$ is the point at infinity of the lines $a=\text{const}$.
The third centers are the points of the two curves $E_2$ through which the proper
transforms of the curves $a=\kappa_1b^2$ and $a-1=\kappa_2b^2$ pass, with
$\kappa_1\kappa_2\ne0$.
The curve $\Theta$ does not lie in a fiber, because the components of fibers outside $D$
meet $D$.
So $\Theta$ is the proper transform of a plane curve of some degree $d_\Theta$ that does
not pass through $o$.
Since $\Theta$ does not meet $F'$, $E_1$ and $E_2$, this plane curve and its successive
proper transforms have the same multiplicity $\mu$ at the three centers over each line, and
$d_\Theta=2\mu$.
Then $\Theta^2=-2\mu^2$ and $K_V\cdot\Theta=0$, so the arithmetic genus of $\Theta$ is
$1-\mu^2$.
An irreducible curve has nonnegative arithmetic genus, and $\mu\ge1$ because $d_\Theta>0$,
so $\mu=1$.
Hence $\Theta$ comes from a conic that is tangent to the two lines at the first centers and
does not pass through $o$, that is, a conic $a(a-1)+\kappa b^2=0$ with $\kappa\ne0$.
This conic passes through the two third centers if and only if $\kappa=\kappa_1=-\kappa_2$.
We choose the third centers with $\kappa_1+\kappa_2\ne0$, and then $S$ is affine.
Its canonical class has order $2$ in $\operatorname{Pic}(S)$.
The surface $S$ has two fibers of the form $2\Gamma$ with $\Gamma\cong\mathbb A^1$, with
$G_p=\frac34F'+\frac12E_2+\frac14E_1$ and $\beta_p=\frac34<1=\delta_p$.

Now let $\rho\colon S\to C$ be any $\mathbb A^1$-fibration on a smooth affine surface onto a
smooth projective curve $C$ of genus $g$, with a completion $V$, and let $L$ be a line
bundle of degree $d$ on $C$.
The bound $\beta_p\ge\delta_p$ still holds if the canonical bundle of $S$ is isomorphic to
$\rho^*L$, because the proof of the bound uses a nowhere vanishing $2$-form only near the
fiber over $p$.
Moreover $K_V$ is linearly equivalent to $\bar\rho^*L$ plus a divisor supported on $D$.
The proof of \cref{lem:square}(b), in which $(K_V+2T)\cdot T$ increases by $d$, then gives
$A^2=2-2g+d-\sum_p\beta_p$, hence $\sum_p\beta_p<2-2g+d$.
\end{remark}

\begin{proof}[Proof of \cref{cor:platonic}]
Let $\varphi\colon S\to Y$ be the \'etale morphism, and let $\omega_Y$ be a nowhere vanishing
regular $2$-form on $Y$.
Then $\varphi^*\omega_Y$ is a nowhere vanishing regular $2$-form on $S$, so the canonical
bundle of $S$ is trivial, and \cref{thm:fibers}(a) applies.
\end{proof}

By \cref{cor:platonic}, a smooth affine surface with an $\mathbb A^1$-fibration over
$\mathbb P^1$ with at least two multiple fibers has no \'etale morphism to a smooth surface
$Y$ with trivial canonical bundle.
In Miyanishi's Theorem~3.5 \cite{M05}, the target is an affine surface with trivial
canonical divisor that is not assumed to be smooth.
\Cref{cor:platonic} covers this case, because an \'etale morphism from a smooth surface
maps into the smooth locus of the target.
\section{Exact forms}\label{sec:exact}

In this section, we prove \cref{thm:exact}.
If the $2$-form is exact, every singular fiber contributes at least $1$ to the inequality of
\cref{thm:inequality}, which leaves room for one singular fiber.
A residue computation then shows that this fiber has no component of multiplicity $1$.

\begin{proof}[Proof of \cref{thm:exact}]
Let $\omega=d\theta$ be the exact nowhere vanishing $2$-form, with $\theta$ a regular
$1$-form on $S$.
By \cref{thm:inequality}, $C$ is isomorphic to $\mathbb P^1$.

\emph{At most one fiber is singular.}
Let $p$ be a point of $C$ over which the fiber is singular.
We show that $\beta_p\ge1$.
If $\rho^*(p)$ is not reduced, then $\beta_p\ge\delta_p\ge1$ by \cref{thm:lowerbound} and
\cref{def:delta}.
Suppose that $\rho^*(p)$ is reduced, with $k\ge2$ components.
Since $\omega$ is exact, \cref{lem:poles}(b) shows that the integers $h_{ij}$ of
\cref{def:poles} satisfy $h_{ij}\ge2$ for all $i\ne j$.
Let $q$ be a vector with $q_j\ge0$ and $\sum_jq_j=1$.
As in the proof of \cref{prop:game}(c), the maximum over $i$ of the sums
$\sum_jh_{ij}q_j$ is at least their mean
\[
\frac1k\sum_jq_j\sum_{i\ne j}h_{ij}\ge\frac{2(k-1)}k\ge1 .
\]
So $\eta_p\ge1$ by \eqref{eq:game}, and $\beta_p=\eta_p$ by \cref{prop:game}(d).
Hence every singular fiber has $\beta_p\ge1$.
Since $\sum_p\beta_p<2$ by \cref{thm:inequality}, at most one fiber is singular.

\emph{Some fiber has no component of multiplicity $1$.}
Suppose, to the contrary, that every fiber has a component of multiplicity $1$.
Choose a component of multiplicity $1$ in every fiber.
Let $S^\circ$ be the complement in $S$ of the other components of all fibers, and let
$\rho^\circ=\rho|_{S^\circ}$ (\cref{lem:chart}(a)).
The form $\omega$ is exact on $S^\circ$, being the restriction of $d\theta$.
Let $u$ be an affine coordinate on $C\cong\mathbb P^1$, and put $u'=1/u$.
The open sets $C_0=\{u\ne\infty\}$ and $C_\infty=\{u'\ne\infty\}$ are isomorphic to
$\mathbb A^1$, so $\rho^\circ$ is trivial over each of them by \cref{lem:chart}(a).
By \cref{lem:chart}(b), there are coordinates $y$ over $C_0$ and $w$ over $C_\infty$ with
\[
(\rho^\circ)^{-1}(C_0)=\operatorname{Spec}\mathbb C[u,y],\quad
(\rho^\circ)^{-1}(C_\infty)=\operatorname{Spec}\mathbb C[u',w],\quad
\omega=du\wedge dy=du'\wedge dw .
\]
Over $C_0\cap C_\infty$, both $y$ and $w$ are fiber coordinates of trivializations.
As in the proof of \cref{lem:chart}(a), $w=\varepsilon y+B$ with $\varepsilon$ a unit of $\mathbb C[u,u^{-1}]$ and
$B\in\mathbb C[u,u^{-1}]$.
Since $du'\wedge dw=-u^{-2}\varepsilon\,du\wedge dy$, we get $\varepsilon=-u^2$.
Write $B=u^2B_+(u)+cu+B_-(u')$ with polynomials $B_+$ and $B_-$ and $c\in\mathbb C$.
Replacing $y$ by $y-B_+(u)$ and $w$ by $w-B_-(u')$ keeps the two forms of $\omega$.
It gives
\[
w=-u^2y+cu .
\]

If $c=0$, the curves $\{y=0\}$ over $C_0$ and $\{w=0\}$ over $C_\infty$ agree over
$C_0\cap C_\infty$.
They glue to a closed curve in $S^\circ$ isomorphic to $\mathbb P^1$.
This is impossible, because $S^\circ$ is affine by \cref{lem:chart}(a).
So $c\ne0$.

On the other hand, $d(y\,du)=-\omega$ and $d(w\,du')=-\omega$.
So the forms $\theta+y\,du$ and $\theta+w\,du'$ are closed over $C_0$ and over $C_\infty$,
respectively.
By \cref{lem:closed}, $\theta+y\,du=d\Psi_0+b_0(u)\,du$ and
$\theta+w\,du'=d\Psi_1+b_1(u')\,du'$, with $\Psi_0\in\mathbb C[u,y]$, $\Psi_1\in\mathbb C[u',w]$ and
polynomials $b_0$ and $b_1$.
Subtracting the two expressions gives
$w\,du'-y\,du=d(\Psi_1-\Psi_0)+b_1(u')\,du'-b_0(u)\,du$.
The forms $b_0(u)\,du$ and $b_1(u')\,du'$ are differentials of polynomials, so
$w\,du'-y\,du$ is the differential of a regular function on
$(\rho^\circ)^{-1}(C_0\cap C_\infty)$.
From $w=-u^2y+cu$ and $du'=-u^{-2}du$, we get
\[
w\,du'-y\,du=-c\,\frac{du}u .
\]
Restricting to the curve $\{y=0\}$ over $C_0\cap C_\infty$ shows that $c\,du/u$ is the
differential of a Laurent polynomial in $u$.
The differential of a Laurent polynomial has no term in $u^{-1}du$, so $c=0$.
This contradicts $c\ne0$.

\emph{Conclusion.}
Let $\rho^*(p_0)$ be a fiber without a component of multiplicity $1$.
All its components have multiplicity at least $2$, so the fiber is not reduced.
Hence it is singular, and it is the only singular fiber.
The complement $S\setminus\rho^{-1}(p_0)$ equals $\rho^{-1}(C\setminus\{p_0\})$.
It is affine, because $\rho$ is affine and $C\setminus\{p_0\}\cong\mathbb A^1$.
All fibers of its fibration over $C\setminus\{p_0\}$ are reduced and irreducible.
\Cref{lem:chart}(a), applied to this fibration, shows that it is trivial.
Hence $S\setminus\rho^{-1}(p_0)$ is isomorphic to $\mathbb A^1\times\mathbb A^1=
\mathbb A^2$.
\end{proof}

We compare the residue computation with the theorem of Kumar, Murthy and Nori
\cite[Theorem~1.3]{W97}.
After $y$ and $w$ are replaced by $y/c$ and $-w/c$, the gluing becomes $w=u^2y-u$.
This gluing defines $S_\Delta$ \cite[p.~591]{W97}.
The theorem states that $S_\Delta$ has no morphism to $\mathbb A^2$ that is \'etale over
$C_0=\{u\ne\infty\}$.
Its proof \cite[pp.~592--593]{W97} is sketched in two steps.
First, a morphism that is \'etale over $C_0$ is \'etale everywhere.
Hence the pull-back of the standard $2$-form of $\mathbb A^2$ is exact and a nonzero
constant multiple of $du\wedge dy$.
Second, a grading of the coordinate ring shows that $du\wedge dy$ is not exact.

\begin{corollary}\label{cor:etale}
Let $S$ be a smooth affine surface with an $\mathbb A^1$-fibration
$\rho\colon S\to C$ onto a smooth projective curve $C$ and an \'etale morphism
$(P,Q)\colon S\to\mathbb A^2$.
Then $C$ is isomorphic to $\mathbb P^1$, exactly one fiber $F$ of $\rho$ is singular, all
components of $F$ have multiplicity at least $2$, and $S\setminus F$ is isomorphic to
$\mathbb A^2$.
\end{corollary}

\begin{proof}
Since $(P,Q)$ is \'etale, the $2$-form $dP\wedge dQ$ vanishes nowhere on $S$.
It is exact, because $dP\wedge dQ=d(P\,dQ)$.
So the canonical bundle of $S$ is trivial, and \cref{thm:inequality} and \cref{thm:exact}
apply.
\end{proof}

\begin{remark}\label{rem:keller}
In the situation of \cref{cor:etale}, let $F$ be the singular fiber of $\rho$, and choose an
isomorphism $\iota\colon\mathbb A^2\to S\setminus F$.
Since $(P,Q)$ is \'etale, the Jacobian determinant of $(P,Q)\circ\iota$ is a polynomial
without zeros, hence a nonzero constant.
We show that $(P,Q)\circ\iota$ is not an automorphism.
If $(P,Q)\circ\iota$ were an automorphism $\psi$ of $\mathbb A^2$, then
$\iota\circ\psi^{-1}\circ(P,Q)\colon S\to S$ would be a morphism equal to the identity on
$S\setminus F$, hence on $S$.
This is impossible, because its image lies in $S\setminus F$.
So $(P,Q)\circ\iota$ is an \'etale endomorphism of the plane that is not an automorphism.
Hence a surface as in \cref{cor:etale} exists only if the plane Jacobian conjecture fails.
\end{remark}
\section{Examples}\label{sec:examples}
In this section we prove the following theorem, compute the numbers $\beta_p$ of the
fibers of further examples, and compare them with \cref{thm:inequality}.

\begin{theorem}\label{thm:examples}
The following hold.
\begin{enumerate}
\item Let $k_1,k_2,k_3$ be positive integers with $1/k_1+1/k_2+1/k_3>1$.
There is a smooth affine surface with trivial canonical bundle and an
$\mathbb A^1$-fibration over $\mathbb P^1$ whose fibers are all reduced, whose fibers over
three points have $k_1$, $k_2$ and $k_3$ components, and whose other fibers are
irreducible.
\item Let $m\ge2$.
There is a smooth affine surface with trivial canonical bundle and an
$\mathbb A^1$-fibration over $\mathbb P^1$ whose only singular fiber is $m$ times an
affine line and contributes $\beta_p=\delta_p=1+(m-2)/m^2$.
The surface can be chosen to carry an exact nowhere vanishing regular $2$-form.
\end{enumerate}
\end{theorem}
The surface of part (b) for $m=2$ is the hypersurface $x(x-1)+y^2z=0$ of
\cref{subsec:double}.
\Cref{tab:examples} lists the surfaces of this section.
All of them have a trivial canonical bundle and an $\mathbb A^1$-fibration over
$\mathbb P^1$.

\begin{table}[ht]
\centering
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.25\textwidth}lll@{}}
\toprule
Section & Singular fibers & $\beta_p$ & Affine & Exact $2$-form \\
\midrule
\Cref{subsec:reduced} & $r\le3$ reduced fibers with $k_1,\dots,k_r$ components & $1-1/k_i$ & yes & no \\
\Cref{subsec:double} & $2L$ & $1$ & yes & exactly for $c'=0$ \\
\Cref{subsec:family} & $mL$ with $m\ge2$ & $1+(m-2)/m^2$ & yes & exactly for $c'=0$ \\
\Cref{subsec:danielewski} & $mL$ with $m\ge2$ & $2-2/m$ & yes & yes \\
\Cref{subsec:diagonal} & $mL$ with $m\ge2$ & $2-2/m^2$ & yes & no \\
\Cref{subsec:order2} & reduced, two components, $h_{12}=2$ & $1$ & yes & no \\
\Cref{subsec:chains} & reduced, two components, $h_{12}=4$ & $2$ & no & --- \\
\bottomrule
\end{tabular}
\vspace{6pt}
\caption{The examples.
The surface of \cref{subsec:double} is the surface of \cref{subsec:family} for $m=2$.
In \cref{subsec:chains}, where the surface is not affine, $\beta_p$ is computed in the
completion $V$ of the example.
The curve $L$ is isomorphic to $\mathbb A^1$, and $h_{12}$ is the pole order of
\cref{def:poles}.
An affine surface in the table whose fibers are all reduced has no exact nowhere vanishing
$2$-form, by \cref{thm:exact}.}
\label{tab:examples}
\end{table}

\subsection{Reduced fibers}\label{subsec:reduced}
We show that every configuration of reduced fibers allowed by \cref{thm:inequality}
occurs, on complements of curves in blown-up Hirzebruch surfaces.

We fix the following notation for this subsection.
Let $n\ge0$, and let $\pi\colon\Sigma_n\to\mathbb P^1$ be the Hirzebruch surface
$\mathbb P(\mathcal O_{\mathbb P^1}\oplus\mathcal O_{\mathbb P^1}(-n))$.
Let $M$ be a section of $\pi$ with $M^2=-n$, and let $\ell$ be the class of a fiber.
We write $K$ with the surface as a subscript for a canonical divisor and $\sim$ for linear
equivalence.
The group $\operatorname{Pic}(\Sigma_n)$ is free on the classes of $M$ and $\ell$, with
$M\cdot\ell=1$ and $\ell^2=0$, and $K_{\Sigma_n}\sim-2M-(n+2)\ell$ \cite[p.~3]{D22}.
Let $T$ be a section of $\pi$. Since $T\cdot\ell=1$, we have $T\sim M+a\ell$ for an
integer $a$.
Let $r\ge0$, let $F_1,\dots,F_r$ be distinct fibers of $\pi$, and put $p_i=\pi(F_i)$.
For each $i$ let $k_i\ge2$, and let $x_{i1},\dots,x_{ik_i}$ be distinct points of
$F_i\setminus T$.
Let $\chi\colon V\to\Sigma_n$ be the blow-up of all the points $x_{ij}$, let
$E_{ij}=\chi^{-1}(x_{ij})$, and let $F_i'$ be the proper transform of $F_i$.
Since $\chi$ is an isomorphism over a neighborhood of $T$, we identify $T$ with
$\chi^{-1}(T)$. Put
\[
D=T+\sum_{i=1}^rF_i',\qquad S=V\setminus D,\qquad
\rho=\pi\circ\chi|_S\colon S\to\mathbb P^1.
\]

\begin{lemma}\label{lem:canonical}
In the notation of \cref{subsec:reduced}, the following hold.
\begin{enumerate}
\item The morphism $\rho$ is surjective. For a point $p$ of $\mathbb P^1$ other than
$p_1,\dots,p_r$, the fiber $\rho^*(p)$ is reduced and isomorphic to $\mathbb A^1$.
For each $i$, the fiber $\rho^*(p_i)$ is the sum of the $k_i$ disjoint curves
$E_{ij}\cap S$, each isomorphic to $\mathbb A^1$.
\item Let $\ell_S$ be the class in $\operatorname{Pic}(S)$ of a fiber of $\rho$.
The group $\operatorname{Pic}(S)$ is the quotient of the free abelian group on $\ell_S$ and
the classes $[E_{ij}\cap S]$ by the relations $\ell_S=\sum_j[E_{ij}\cap S]$ for
$i=1,\dots,r$. The class $\ell_S$ has infinite order, and
\[
K_S\sim(2a-n-2+r)\,\ell_S.
\]
\item The canonical bundle of $S$ is trivial if and only if $r=n+2-2a$.
Hence the canonical bundle of $S$ is trivial exactly when $(n,a,r)$ is one of $(0,1,0)$, $(1,1,1)$, $(2,2,0)$, or
$(n,0,n+2)$ with $n\ge0$.
In the case $(2,2,0)$, the surface $S$ contains the complete curve $M$ and is not affine.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) The section $T$ meets each fiber of $\pi$ transversally in one point, and the points
$x_{ij}$ lie off $T$. For $p\ne p_1,\dots,p_r$, the fiber of $\rho$ is therefore
$\pi^{-1}(p)\setminus T\cong\mathbb A^1$, and it is reduced because $\pi^*(p)$ is.
Since $F_i$ is smooth at each $x_{ij}$, we have
$\chi^*F_i=F_i'+\sum_jE_{ij}$, and so $\rho^*(p_i)=\sum_j(E_{ij}\cap S)$.
The curve $E_{ij}\cong\mathbb P^1$ is disjoint from $T$ and from $F_{i'}'$ for $i'\ne i$,
and it meets $F_i'$ transversally in one point. Hence $E_{ij}\cap S\cong\mathbb A^1$.

(b) The group $\operatorname{Pic}(V)$ is free on $\chi^*M$, $\chi^*\ell$ and
the classes $E_{ij}$, and $K_V\sim\chi^*K_{\Sigma_n}+\sum_{i,j}E_{ij}$
\cite[Chapter~V, Propositions~3.2 and~3.3]{Hartshorne}.
The restriction $\operatorname{Pic}(V)\to\operatorname{Pic}(S)$ is surjective, and its kernel
is generated by the classes $T\sim\chi^*M+a\,\chi^*\ell$ and
$F_i'\sim\chi^*\ell-\sum_jE_{ij}$ of the components of $D$, by
\cite[Chapter~II, Proposition~6.5(c) and Corollary~6.16]{Hartshorne} applied to one
component at a time.
Eliminating $\chi^*M$ gives the stated presentation, with $\ell_S$ the restriction of
$\chi^*\ell$.
Mapping $\ell_S$ and each $[E_{i1}\cap S]$ to $1$ and the other $[E_{ij}\cap S]$ to $0$
defines a homomorphism to $\mathbb Z$, so $\ell_S$ has infinite order.
Finally, $K_{\Sigma_n}\sim-2T+(2a-n-2)\ell$, so
$K_V\sim-2T+(2a-n-2)\,\chi^*\ell+\sum_{i,j}E_{ij}$ restricts to
$K_S\sim(2a-n-2+r)\ell_S$.

(c) The first assertion follows from (b), because $\ell_S$ has infinite order.
If $a=0$, the condition reads $r=n+2$. If $a\ne0$, then $T\ne M$, and
$T\cdot M=a-n\ge0$ because $T$ and $M$ are distinct irreducible curves. So $a\ge n$ and
$a\ge1$.
Since $r=n+2-2a\ge0$, we get $2a\le n+2$.
For $n=0,1,2$, this leaves $a=1,1,2$ and $r=0,1,0$.
For $n\ge3$, it leaves nothing, because $2n\le2a\le n+2$.
In the case $(2,2,0)$, we have $T\cdot M=0$, so $M$ is disjoint from $T$, and $r=0$.
Hence the complete curve $M$ lies in $S=\Sigma_2\setminus T$. A complete curve in an
affine variety is a point, since regular functions are constant on it. So $S$ is not
affine.
\end{proof}

When $S$ is affine, $V$ is a completion of $(S,\rho)$, with boundary $D$ and
section $T$.
For each $i$, the set $D_{p_i}$ consists of $F_i'$, which meets $T$.
We have $F_i'^2=-k_i$, because the self-intersection number drops by $1$ at each of the
$k_i$ blown-up points of $F_i$.
The divisor $G_{p_i}$ of \cref{def:betaintro} is $F_i'/k_i$, because $(F_i'/k_i)\cdot F_i'=-1$.
By \eqref{eq:beta},
\begin{equation}\label{eq:betareduced}
\beta_{p_i}=\frac{k_i-2}{k_i}+\frac1{k_i}=1-\frac1{k_i}.
\end{equation}
In the cases $(n,0,n+2)$ with $n\ge2$, the surface $S$ is not affine, as in the case $(2,2,0)$.
Otherwise $\rho$ would be an $\mathbb A^1$-fibration on a smooth affine surface with
trivial canonical bundle. Its $n+2\ge4$ reducible fibers would each contribute
$\beta_{p_i}\ge1/2$ by \eqref{eq:betareduced}.
Then $\sum_p\beta_p\ge2$, which contradicts \cref{thm:inequality}.

\begin{proposition}\label{prop:reduced}
Let $r\in\{0,1,2,3\}$, and let $k_1,\dots,k_r\ge2$ be integers with
$1/k_1+1/k_2+1/k_3>1$ if $r=3$. In the notation of \cref{subsec:reduced}, take
$(n,a)=(0,1)$ if $r=0$, $(1,1)$ if $r=1$, $(0,0)$ if $r=2$ and $(1,0)$ if $r=3$.
Then the fibers $F_i$ and the points $x_{ij}$ can be chosen so that $S$ is affine.
For this choice, $S$ is a smooth affine surface with trivial canonical bundle, and
$\rho\colon S\to\mathbb P^1$ is an $\mathbb A^1$-fibration whose fibers are all reduced
and whose reducible fibers are $\rho^*(p_1),\dots,\rho^*(p_r)$, with $k_1,\dots,k_r$
components.
\end{proposition}

\begin{proof}
For every choice of the points, \cref{lem:canonical}(a) describes the fibers as stated,
and \cref{lem:canonical}(c) shows that the canonical bundle of $S$ is trivial.
It remains to choose the points so that $S$ is affine.
We use \cref{lem:affine}.
In $V$, we have $T^2=2a-n$ and $F_i'^2=-k_i$. Moreover, $T\cdot F_i'=1$ and
$F_i'\cdot F_{i'}'=0$ for $i\ne i'$. For $H=\gamma_0T+\sum_i\gamma_iF_i'$, this gives
\begin{equation}\label{eq:ample}
H\cdot T=(2a-n)\gamma_0+\sum_{i=1}^r\gamma_i,\qquad H\cdot F_i'=\gamma_0-k_i\gamma_i.
\end{equation}
Let $\tilde\Theta$ be an irreducible curve on $V$ disjoint from $D$. Since $E_{ij}$ meets
$F_i'$, the curve $\tilde\Theta$ is not exceptional, so it is the proper transform of the
irreducible curve $\Theta=\chi(\tilde\Theta)$. A point of $\Theta\cap F_i$ other than
the points $x_{ij}$ would give a point of $\tilde\Theta\cap F_i'$. Hence
\begin{equation}\label{eq:curve}
\Theta\cap T=\emptyset,\qquad
\Theta\cap F_i\subset\{x_{i1},\dots,x_{ik_i}\}\quad\text{for }i=1,\dots,r.
\end{equation}
For each $r$, we choose the points and the coefficients $\gamma_i$, and we show that no
curve $\Theta$ satisfies \eqref{eq:curve}.

\emph{The case $r=0$.} Here $\Sigma_0=\mathbb P^1\times\mathbb P^1$ with the first
projection $\pi$, and $T\sim M+\ell$. Since $T\cdot M=1$, the section $T$ is the graph of an
automorphism of $\mathbb P^1$, so $S$ is isomorphic to $S_\Delta=\mathbb P^1\times\mathbb P^1\setminus\Delta$ for the
diagonal $\Delta$.
This is the surface of \cite[Proposition~1.1]{W97}.
Take $H=T$, so that $H\cdot T=2$. An irreducible curve $\Theta\sim d_1M+d_2\ell$ has $d_1,d_2\ge0$,
not both zero, and so $\Theta\cdot T=d_1+d_2>0$.

\emph{The case $r=1$.} Here $T\sim M+\ell$ on $\Sigma_1$, so $T^2=1$ and $T\cdot M=0$.
Choose the points $x_{1j}$ off $M$, which is possible because $F_1\setminus(T\cup M)$ is
infinite. Take $\gamma_1=1$ and $\gamma_0=k_1+1$. Then \eqref{eq:ample} gives $H\cdot T=k_1+2$
and $H\cdot F_1'=1$. A curve $\Theta\sim d_1M+d_2\ell$ has $\Theta\cdot T=d_2$, so
\eqref{eq:curve} gives $d_2=0$. Then $d_1>0$ and $\Theta\cdot M=-d_1<0$, so $\Theta=M$. But $M$ meets
$F_1$ in a point that is not blown up, which contradicts \eqref{eq:curve}.

\emph{The case $r=2$.} Here $\Sigma_0=\mathbb P^1\times\mathbb P^1$ with the first
projection $\pi$, and we choose the coordinate on the second factor so that
$T=\mathbb P^1\times\{\infty\}$. So $T^2=0$.
Write $x_{ij}=(p_i,b_{ij})$ with $b_{ij}\in\mathbb C$, and choose the points so that
$b_{1j}\ne b_{2j'}$ for all $j$ and $j'$.
Take $\gamma_1=\gamma_2=1$ and $\gamma_0=k_1+k_2$. Then all the numbers \eqref{eq:ample}
are positive. A curve $\Theta$ disjoint from $T$ has a finite image under the second
projection, so $\Theta=\mathbb P^1\times\{b\}$ with $b\in\mathbb C$. By \eqref{eq:curve},
the points $(p_1,b)$ and $(p_2,b)$ are blown up, so $b=b_{1j}=b_{2j'}$ for some $j$ and
$j'$, which the choice excludes.

\emph{The case $r=3$.} Here $T=M$ on $\Sigma_1$, so $T^2=-1$.
The integer $k_1k_2k_3(1/k_1+1/k_2+1/k_3-1)=k_2k_3+k_1k_3+k_1k_2-k_1k_2k_3$ is positive
by hypothesis. Take $\gamma_0=4k_1k_2k_3$ and $\gamma_i=\gamma_0/k_i-1$ for $i=1,2,3$.
Then \eqref{eq:ample} gives $H\cdot F_i'=k_i$ and
$H\cdot T=4(k_2k_3+k_1k_3+k_1k_2-k_1k_2k_3)-3\ge1$.
This step needs the hypothesis on the $k_i$: if the numbers \eqref{eq:ample} are
positive, then $\gamma_0<\sum_i\gamma_i<\sum_i\gamma_0/k_i$, so $1/k_1+1/k_2+1/k_3>1$.
To choose the points, let $[Z_0:Z_1:Z_2]$ be homogeneous coordinates on
$\mathbb P^2$, and let $\kappa\colon\Sigma_1\to\mathbb P^2$ be the contraction of $M$ to the
point $o=[0:0:1]$. It maps $\Sigma_1\setminus M$ isomorphically onto
$\mathbb P^2\setminus\{o\}$ and the fibers of $\pi$ onto the lines through $o$.
Take $F_1$, $F_2$ and $F_3$ to be the fibers that $\kappa$ maps onto the lines
$\{Z_1=0\}$, $\{Z_0=0\}$ and $\{Z_0=Z_1\}$. Take the points $x_{ij}$ with
\[
\kappa(x_{1j})=[1:0:b_{1j}],\qquad\kappa(x_{2j})=[0:1:b_{2j}],\qquad
\kappa(x_{3j})=[1:1:b_{3j}],
\]
with distinct real numbers $b_{1j}>0$, $b_{2j}>0$ and $b_{3j}<0$.
Suppose that $\Theta$ satisfies \eqref{eq:curve}. Then $\kappa(\Theta)$ is a curve of some
degree $J\ge1$ that does not pass through $o$. Its equation can be written as
\[
\Pi=Z_2^J+g_1(Z_0,Z_1)\,Z_2^{J-1}+\dots+g_J(Z_0,Z_1),
\]
with $g_1$ a linear form. The points of $\kappa(\Theta)$ on the line $\{Z_1=0\}$ are the
points $[1:0:\xi]$ where $\xi$ is a root of the monic polynomial $\Pi(1,0,\xi)$ of degree
$J$. By \eqref{eq:curve}, these roots lie among the $b_{1j}$. Let $\vartheta_{1j}\ge0$ be the
multiplicity of $b_{1j}$ as a root, so that $\sum_j\vartheta_{1j}=J$ and
$\sum_j\vartheta_{1j}b_{1j}=-g_1(1,0)$. Define $\vartheta_{2j}$ and $\vartheta_{3j}$ in the same
way with $\Pi(0,1,\xi)$ and $\Pi(1,1,\xi)$. Since $g_1(1,1)=g_1(1,0)+g_1(0,1)$, we obtain
\[
\sum_j\vartheta_{3j}b_{3j}=\sum_j\vartheta_{1j}b_{1j}+\sum_j\vartheta_{2j}b_{2j}.
\]
The left side is negative and the right side is positive, a contradiction.

In each case \cref{lem:affine} shows that $S$ is affine.
\end{proof}

By \eqref{eq:betareduced}, the reducible fibers of the surfaces of \cref{prop:reduced} have
$\beta_{p_i}=1-1/k_i=\delta_{p_i}$, and the other fibers have $\beta_p=0$ by
\cref{prop:positive}.
So $\sum_p\beta_p=\sum_i(1-1/k_i)$, which is less than $2$, as \cref{thm:inequality}
requires.
For $\{k_1,k_2,k_3\}=\{2,2,k\}$, the sum $2-1/k$ is arbitrarily close to $2$.

In these surfaces all $h_{ij}$ of \cref{def:poles} equal $1$, so $\eta_p=\delta_p$ by
\cref{prop:game}(c).
Indeed, each component of a reducible fiber is the exceptional curve of the blow-up of a
point of a fiber $F_i$ of $\Sigma_n$.
Let $u$ be a local coordinate of $\mathbb P^1$ at $p_i$, and let $w$ be a fiber coordinate
of $\Sigma_n\setminus T$ over a neighborhood of $p_i$.
Then the functions $(w-w(x_{ij}))/u$ are fiber coordinates on these components.
The normalization by the $2$-form multiplies them by a common unit and adds functions
regular at $p_i$.

\subsection{A fiber of multiplicity 2}\label{subsec:double}
We construct a surface with an exact nowhere vanishing $2$-form and a fiber of
multiplicity $2$, and we identify it with the hypersurface $x(x-1)+y^2z=0$.

\begin{lemma}\label{lem:curves}
Let $u$ and $y$ be affine coordinates on the two factors of $\mathbb P^1\times\mathbb P^1$, let
$T=\{y=\infty\}$ and $F_0=\{u=0\}$, and let
$\chi\colon V\to\mathbb P^1\times\mathbb P^1$ be a composite of blow-ups of points.
Suppose that the first center is the point $(u,y)=(0,0)$, with exceptional curve $E_1$, and that
every later center lies over the point $E_1\cap F_0'$ of the first blow-up, where $F_0'$ is
the proper transform of $F_0$.
Let $D$ be a union of curves on $V$ that contains $T$, $F_0'$ and $E_1$, and suppose that
every exceptional curve of $\chi$ not in $D$ meets $D$.
Then every irreducible curve on $V$ meets $D$.
\end{lemma}

\begin{proof}
Let $\tilde\Theta$ be an irreducible curve on $V$ that is not in $D$.
It is not exceptional, because the exceptional curves lie in $D$ or meet $D$.
Hence $\tilde\Theta$ is the proper transform of an irreducible curve $\Theta$ of
$\mathbb P^1\times\mathbb P^1$.
Suppose that $\tilde\Theta$ misses $T$.
Then $\Theta$ misses $T$, so $\Theta$ has a finite image under the second projection and
$\Theta=\{y=b\}$ with $b\in\mathbb C$.
For $b\ne0$, the curve $\Theta$ meets $F_0$ in the point $(0,b)$, which is not blown up, so
$\tilde\Theta$ meets $F_0'$.
For $b=0$, the proper transform of $\Theta$ after the first blow-up meets $E_1$ in a point
other than $E_1\cap F_0'$.
The later blow-ups are centered over $E_1\cap F_0'$, so $\tilde\Theta$ meets $E_1$.
\end{proof}

\begin{proposition}\label{prop:double}
Let $c$ and $c'$ be complex numbers with $c\ne0$, let $u$ be an affine coordinate on
$\mathbb P^1$, and put $u'=1/u$. There is a smooth affine surface $S$ with an
$\mathbb A^1$-fibration $\rho\colon S\to\mathbb P^1$ and the following properties.
\begin{enumerate}
\item The fiber of $\rho$ over the point $u=0$ is $2L$ for a curve $L\cong\mathbb A^1$, and
every other fiber is reduced and isomorphic to $\mathbb A^1$.
\item There is a regular function $y$ on $S\setminus L$ for which
$(u'\circ\rho,y)\colon S\setminus L\to\mathbb A^2$ is an isomorphism.
There are an open subset $S_0$ of $S$ containing $L$ and an isomorphism of $S_0$ onto the
open subset $\{\phi\ne0\}$ of $\mathbb A^2$ with coordinates $(\tau,s)$, where
$\phi=c+c'\tau+\tau^2s$. It maps $L$ onto $\{\tau=0\}$, and $y=\tau$ and $u\circ\rho=\tau^2\phi$ on
$S_0\setminus L$.
\item The $2$-form $du'\wedge dy$ on $S\setminus L$ extends to a nowhere vanishing regular
$2$-form $\omega$ on $S$. Every nowhere vanishing regular $2$-form on $S$ is a constant
multiple of $\omega$. In particular, the canonical bundle of $S$ is trivial.
\item The form $\omega$ is exact if and only if $c'=0$. If $c'=0$, then $\omega=d\theta$
for the regular $1$-form $\theta$ on $S$ that equals $y\,du'+2u'\,dy$ on $S\setminus L$.
\end{enumerate}
\end{proposition}

\begin{proof}
The surface $S$ is the complement of a curve in a blow-up of $\mathbb P^1\times\mathbb P^1$
at four points over one point.

\emph{Construction.} Let $u$ and $y$ be affine coordinates on the two factors of
$\mathbb P^1\times\mathbb P^1$, let $T=\{y=\infty\}$ and $F_0=\{u=0\}$, and let $F_0'$ be
the proper transform of $F_0$ on each of the surfaces below.
Put $u_1=u/y$, $u_2=u/y^2$, $u_3=(u_2-c)/y$ and $s=(u_3-c')/y$.
Blow up the point $(u,y)=(0,0)$, and let $E_1$ be the exceptional curve.
Blow up the point $(u_1,y)=(0,0)$, where $E_1$ meets $F_0'$, and let $E_2$ be the exceptional
curve.
Blow up the point $(u_2,y)=(c,0)$ of $E_2$, and let $E_3$ be the exceptional curve.
Blow up the point $(u_3,y)=(c',0)$ of $E_3$, and let $E_4$ be the exceptional curve.
Consider the charts with coordinates $(u_1,y)$, $(u_2,y)$ and $(u_3,y)$.
On each chart, the exceptional curve of the last blow-up is $\{y=0\}$, and no earlier
exceptional curve appears.
On the three charts, $F_0'$ is $\{u_1=0\}$, $\{u_2=0\}$ and $\{c+u_3y=0\}$, respectively.
So the last two centers lie on no other curve of the previous steps, because $c\ne0$.
Let $V_0$ be the chart of the last blow-up with coordinates $(\tau,s)$, where $\tau=y$.
On it, $E_4=\{\tau=0\}$, and $V_0$ contains every point of $E_4$ except $E_3\cap E_4$.
Let $\chi\colon V\to\mathbb P^1\times\mathbb P^1$ be the composite of the four
blow-ups. On $V_0$, we have
\[
u=u_1y=u_2y^2=(c+u_3y)y^2=\tau^2\phi,\qquad y=\tau,\qquad \phi=c+c'\tau+\tau^2s.
\]
Put $D=T+F_0'+E_1+E_2+E_3$ and $S=V\setminus D$, and let $\rho\colon S\to\mathbb P^1$ be
the composite of $\chi$ and the first projection. The surface $S$ is smooth.

\emph{Affineness.} The self-intersection number of a curve drops by $1$ at each blow-up of a
point on it.
So $T^2=0$, $E_4^2=-1$, and $F_0'$, $E_1$, $E_2$ and $E_3$ have self-intersection
number $-2$.
Two distinct curves among $T,F_0',E_1,\dots,E_4$ meet if and only if they form one of the
pairs $\{T,F_0'\}$, $\{F_0',E_2\}$, $\{E_1,E_2\}$, $\{E_2,E_3\}$, $\{E_3,E_4\}$.
Each of these pairs meets transversally in one point.
Let $p$ be the point $u=0$.
We use \cref{prop:converse} with the section $T$, with $D_p=\{F_0',E_1,E_2,E_3\}$, and with
$D_{p'}$ empty for $p'\ne p$.
The divisor $G_p=F_0'+E_2+(E_1+E_3)/2$ satisfies $G_p\cdot F_0'=-1$ and $G_p\cdot E_l=0$
for $l=1,2,3$.
So $\alpha_p=T\cdot G_p=1$, and the divisor $A=T+G_p$ has $A^2=T^2+\alpha_p=1>0$.
The curves $E_1,E_2,E_3$ lie in $D$, and $E_4$ meets $E_3$.
All centers after the first lie over $E_1\cap F_0'$.
So \cref{lem:curves} shows that every irreducible curve on $V$ meets $D$.
Hence $S$ contains no complete curve, and \cref{prop:converse} shows that $S$ is affine.

(a) and (b) Over $\{u\ne0\}$, the map $\chi$ is an isomorphism, so the fiber of
$\rho$ over a point $u\ne0$ is $\mathbb P^1\setminus\{\infty\}$, reduced.
The curve $E_4$ meets $D$ only in the point $E_3\cap E_4$, so $L=E_4\cap S$ is isomorphic to
$\mathbb A^1$ and lies in $V_0$.
The other components of $\chi^*F_0$ lie in $D$, so the fiber of $\rho$ over $u=0$ is
supported on $L$.
The set $V_0\cap D$ is $V_0\cap F_0'$. Indeed, $V_0$ lies over $\{y\ne\infty\}$. Its points
over $(0,0)$ lie on $E_4\setminus E_3$, which is disjoint from $E_1\cup E_2\cup E_3$.
On $V_0$, the zeros of $u=\tau^2\phi$ are $E_4\cap V_0=\{\tau=0\}$ and the curve $\{\phi=0\}$, which
does not meet $\{\tau=0\}$ since $c\ne0$. Hence $V_0\cap F_0'=\{\phi=0\}$, and
$S_0=V_0\cap S$ is the open subset $\{\phi\ne0\}$ of $V_0$.
On $S_0$, the function $\phi$ has no zeros, so the fiber over $u=0$ is
$\operatorname{div}(\tau^2\phi)=2L$. In particular, $\rho$ is an $\mathbb A^1$-fibration.
Finally, $S\setminus L$ is the complement in $V$ of $\chi^{-1}(T\cup F_0)$. So
$\chi$ maps it isomorphically onto
$(\mathbb P^1\times\mathbb P^1)\setminus(T\cup F_0)$, which is $\mathbb A^2$ with
coordinates $(u',y)$.

(c) On $S_0\setminus L$, we have $u'=\tau^{-2}\phi^{-1}$ and $y=\tau$. Since $d\phi=\tau^2ds$
modulo $d\tau$, we get $du'=-\phi^{-2}ds$ modulo $d\tau$, and so
\[
du'\wedge dy=-\phi^{-2}\,ds\wedge d\tau=\frac{d\tau\wedge ds}{\phi^2}.
\]
The right side is regular and has no zeros on $S_0$. Together with $du'\wedge dy$ on
$S\setminus L$, it defines a nowhere vanishing regular $2$-form $\omega$ on
$S=(S\setminus L)\cup S_0$. A regular function without zeros on $S$ restricts to a unit of
$\mathbb C[u',y]$, which is a constant. So every nowhere vanishing regular $2$-form on $S$
is a constant multiple of $\omega$.

(d) Let $\theta=y\,du'+2u'\,dy$ on $S\setminus L$. Then
$d\theta=dy\wedge du'+2\,du'\wedge dy=\omega$. On $S_0\setminus L$, we have
$\theta=\tau^{-1}d(\tau^2u')=\tau^{-1}d(\phi^{-1})$, that is,
\begin{equation}\label{eq:primitive}
\theta=-\frac{d\phi}{\tau\phi^2}=-\frac{c'\tau^{-1}\,d\tau+2s\,d\tau+\tau\,ds}{\phi^2}.
\end{equation}
If $c'=0$, the right side of \eqref{eq:primitive} is regular on $S_0$. Hence $\theta$ extends to a regular
$1$-form on $S$, and $d\theta=\omega$ on $S$ because both sides agree on $S\setminus L$.

Suppose that $c'\ne0$ and that $\omega=d\theta'$ for a regular $1$-form $\theta'$ on $S$.
On $S\setminus L=\operatorname{Spec}\mathbb C[u',y]$, the form $\theta'-\theta$ is closed.
By \cref{lem:closed}, it is $d\Psi+b\,du'$ with $\Psi\in\mathbb C[u',y]$ and
$b\in\mathbb C[u']$.
Since $b\,du'$ is the differential of a polynomial, $\theta'=\theta+d\Psi_0$ on
$S\setminus L$ for a polynomial $\Psi_0$.
Let $\Xi=\{s=0\}\cap S_0$, a curve with coordinate $\tau$ that meets $L$ in the point
$\tau=0$. We compare the residues at $\tau=0$ of the restrictions to $\Xi$.
The restriction of $\theta'$ is regular at $\tau=0$, so its residue is $0$.
The restriction of $d\Psi_0$ is the differential of a Laurent series in $\tau$, so its
residue is $0$. By \eqref{eq:primitive}, the restriction of $\theta$ is
$-c'\tau^{-1}(c+c'\tau)^{-2}\,d\tau$, with residue $-c'/c^2\ne0$.
This contradiction shows that $\omega$ is not exact for $c'\ne0$.
\end{proof}

The surface $V$ of the proof is a completion of $(S,\rho)$.
Its boundary components in the fiber over the point $p$ with $u=0$ are $F_0'$, $E_1$,
$E_2$ and $E_3$, and $F_0'$ is the one that meets $T$.
So the divisor $G_p$ of the affineness part of the proof is the divisor $G_p$ of
\cref{def:betaintro}.
All four curves have self-intersection number $-2$, so \eqref{eq:beta} gives
$\beta_p=\alpha_p=1$.
This value equals $\delta_p=(2-1)(2+2)/2^2$ of \cref{def:delta}.
The other fibers have $\beta_p=0$ by \cref{prop:positive}, so $\sum_p\beta_p=1<2$, as
\cref{thm:inequality} requires.
For $c'=0$, the surface of \cref{prop:double} satisfies the conclusion of
\cref{thm:exact}. Its only singular fiber $2L$ has no component of multiplicity $1$, and
the complement of $L$ is isomorphic to $\mathbb A^2$.

Borisov, Gabber and Vasiu list the hypersurface $X=\{x(x-1)+y^2z=0\}$ in $\mathbb A^3$ as
the almost sphere $\mathbb S^2_{t-1,t,\mathbb C}$ \cite[p.~16 and Example~20.6]{BGV}.
Over an algebraically closed field of positive characteristic, they define the
$\mathbb A^1$-fibration $(x,y,z)\mapsto(-x:y^2)$ of the same surface
\cite[Example~20.10]{BGV}.
Over $\mathbb C$, the same rule gives the fibration of \cref{prop:double} (see the remark
after \cref{rem:danielewski}).
They do not consider the exactness of the $2$-form.
Exchanging $x$ and $y$ and replacing $z$ by $-z$ maps $X$ onto the surface
$x^2z-y(y-1)=0$.
This surface appears in Danielewski's counterexample to the cancellation problem
\cite[Introduction]{DP09}.

\begin{proposition}\label{rem:danielewski}
For $c'=0$, the surface $S$ of \cref{prop:double} is isomorphic to $X$.
An isomorphism $\Phi\colon S\to X$ is given, with $\phi=c+\tau^2s$ as in
\cref{prop:double}(b), by
\[
\Phi=\bigl(cu'y^2,\ y,\ cu'(1-cu'y^2)\bigr)\text{ on }S\setminus L,\qquad
\Phi=\Bigl(\frac c\phi,\ \tau,\ \frac{cs}{\phi^2}\Bigr)\text{ on }S_0 .
\]
\end{proposition}

\begin{proof}
The first expression satisfies the equation of $X$, because
$cu'y^2(cu'y^2-1)=-y^2\cdot cu'(1-cu'y^2)$.
On $S_0\setminus L$ we have $u'=1/(\tau^2\phi)$, $y=\tau$ and $\phi-c=\tau^2s$.
So the two expressions agree there, because $cu'y^2=c/\phi$ and
$cu'(1-cu'y^2)=c(\phi-c)/(\tau^2\phi^2)=cs/\phi^2$.

Put $X_0=X\cap\{x\ne0\}$ and $X_1=X\setminus\{x=1,\ y=0\}$, so that $X=X_0\cup X_1$.
On $X_0$, the equation of $X$ gives $c+y^2\cdot cz/x^2=c/x\ne0$, and
$(x,y,z)\mapsto(\tau,s)=(y,cz/x^2)$ is inverse to the restriction of $\Phi$ to $S_0$,
with $\phi=c/x$.
On $X_1$, the function $x/(cy^2)$ on $\{y\ne0\}$ and the function $z/(c(1-x))$ on
$\{x\ne1\}$ agree where both are defined, because $x(1-x)=y^2z$.
They define a function $u'$ on $X_1$ with $cu'y^2=x$ and $cu'(1-x)=z$, because $y=0$
forces $x=0$ and $x=1$ forces $z=0$ on $X_1$.
So $(x,y,z)\mapsto(u',y)$ is inverse to the restriction of $\Phi$ to $S\setminus L$,
whose image lies in $X_1$ because $y=0$ implies $x=cu'y^2=0$.
Finally, $\Phi$ maps $L=\{\tau=0\}$ into $\{x=1,\ y=0\}$.
A point of $S\setminus L$ with $u'y\ne0$ lies in $S_0$, with $\tau=y$ and
$\phi=1/(u'y^2)$, by \cref{prop:double}(b), and a point with $u'y=0$ is mapped into
$\{x=0\}$.
Hence $\Phi^{-1}(X_0)=S_0$ and $\Phi^{-1}(X_1)=S\setminus L$.
Since $\Phi$ restricts to isomorphisms $S_0\to X_0$ and $S\setminus L\to X_1$, it is an
isomorphism.
\end{proof}

\begin{remark}
For $c=-1$, the inverse on $X_0$ is given by $\phi=-1/x$, $\tau=y$ and $s=-z/x^2$, and
$u=-y^2/x=\tau^2(-1+\tau^2s)$.
Then the restriction of $\Phi$ to $S\setminus L$ is the open embedding of the plane in
\cite[(4)--(6)]{BGV}, composed with the automorphism $(u',y)\mapsto(-u',y)$ of
$\mathbb A^2$.
In the homogeneous coordinates $(u':1)$ of $\mathbb P^1$, the fibration $\rho$ is
$(x,y,z)\mapsto(-x:y^2)$, because $u'=-x/y^2$.
\end{remark}

\subsection{A fiber of multiplicity \texorpdfstring{$m$}{m}}\label{subsec:family}
We construct, for every $m\ge2$, a surface whose only singular fiber is $m$ times an affine
line, with $\beta_p$ equal to the bound $\delta_p$ of \cref{thm:lowerbound}.

\begin{proposition}\label{prop:family}
Let $m\ge2$, let $c$ and $c'$ be complex numbers with $c\ne0$, let $u$ be an affine
coordinate on $\mathbb P^1$, and put $u'=1/u$.
There is a smooth affine surface $S$ with an $\mathbb A^1$-fibration
$\rho\colon S\to\mathbb P^1$ and the following properties.
\begin{enumerate}
\item The fiber of $\rho$ over the point $p$ with $u=0$ is $mL$ for a curve
$L\cong\mathbb A^1$, and every other fiber is reduced and isomorphic to $\mathbb A^1$.
\item There is a regular function $y$ on $S\setminus L$ for which
$(u'\circ\rho,y)\colon S\setminus L\to\mathbb A^2$ is an isomorphism.
There are an open subset $S_0$ of $S$ containing $L$ and an isomorphism of $S_0$ onto the
open subset $\{\phi\ne0\}$ of $\mathbb A^2$ with coordinates $(\tau,s)$, where
$\phi=c+c'\tau+\tau^2s$. It maps $L$ onto $\{\tau=0\}$, and $y=\tau^{m-1}\phi$ and
$u\circ\rho=\tau^m\phi$ on $S_0\setminus L$.
\item The $2$-form $du'\wedge dy$ on $S\setminus L$ extends to a nowhere vanishing regular
$2$-form $\omega$ on $S$. Every nowhere vanishing regular $2$-form on $S$ is a constant
multiple of $\omega$. In particular, the canonical bundle of $S$ is trivial.
\item The number $\beta_p$ is $(m-1)(m+2)/m^2$, and the integers $\tilde h_{ij}$ of
\cref{prop:mL} for the fiber over $p$ all equal $2$.
\item For $m=2$, the surface $S$ with the fibration $\rho$ is the surface of
\cref{prop:double} with the parameters $1/c$ and $-c'/c^3$ in place of $c$ and $c'$.
\item The form $\omega$ is exact if and only if $c'=0$. If $c'=0$, then $\omega=d\theta$
for the regular $1$-form $\theta$ on $S$ that equals $(m-1)y\,du'+mu'\,dy$ on $S\setminus L$.
\end{enumerate}
\end{proposition}

\begin{proof}
The surface $S$ is the complement of a curve in a blow-up of $\mathbb P^1\times\mathbb P^1$
at $m+2$ points over one point, and the proof of (a)--(c) follows that of
\cref{prop:double}.

\emph{Construction.} Let $u$ and $y$ be affine coordinates on the two factors of
$\mathbb P^1\times\mathbb P^1$, let $T=\{y=\infty\}$ and $F_0=\{u=0\}$, and let $F_0'$ be
the proper transform of $F_0$ on each of the surfaces below.
Put $\tau=u/y$ and $y_j=y^j/u^{j-1}$ for $j=1,\dots,m$, so that $u=\tau^jy_j$ and
$y=\tau^{j-1}y_j$.
Put $y_{m+1}=(y_m-c)/\tau$ and $s=(y_{m+1}-c')/\tau$.
First blow up the point $(u,y)=(0,0)$, with exceptional curve $E_1$.
On the chart with coordinates $(\tau,y_1)$, we have $E_1=\{y_1=0\}$ and $F_0'=\{\tau=0\}$.
For $j=2,\dots,m$, blow up the origin of the chart $(\tau,y_{j-1})$, and let $E_j$ be the
exceptional curve.
This origin is the point where $E_1$ meets $F_0'$ if $j=2$, and the point where $E_1$ meets
$E_{j-1}$ if $j\ge3$.
On the chart with coordinates $(\tau,y_j)$, we have $E_j=\{\tau=0\}$ and $E_1=\{y_j=0\}$, and
no other curve of the previous steps appears.
Then blow up the point $(\tau,y_m)=(0,c)$ of $E_m$, and let $E_{m+1}$ be the exceptional
curve.
Finally, blow up the point $(\tau,y_{m+1})=(0,c')$ of $E_{m+1}$, and let $E_{m+2}$ be the
exceptional curve.
These two centers lie on no other curve of the previous steps, because $c\ne0$.
Let $V_0$ be the chart of the last blow-up with coordinates $(\tau,s)$.
On it, $E_{m+2}=\{\tau=0\}$, and $V_0$ contains every point of $E_{m+2}$ except
$E_{m+1}\cap E_{m+2}$.
Let $\chi\colon V\to\mathbb P^1\times\mathbb P^1$ be the composite of the $m+2$ blow-ups.
On $V_0$, we have
\[
u=\tau^my_m=\tau^m\phi,\qquad y=\tau^{m-1}\phi,\qquad \phi=y_m=c+c'\tau+\tau^2s .
\]
Put $D=T+F_0'+E_1+\dots+E_{m+1}$ and $S=V\setminus D$, and let $\rho\colon S\to\mathbb P^1$
be the composite of $\chi$ and the first projection. The surface $S$ is smooth.

\emph{The boundary.}
The self-intersection number of a curve drops by $1$ at each blow-up of a point on it.
Counting the centers on each curve gives $T^2=0$, $F_0'^2=-2$, $E_1^2=-m$,
$E_j^2=-2$ for $2\le j\le m+1$, and $E_{m+2}^2=-1$.
Two distinct curves among $T,F_0',E_1,\dots,E_{m+2}$ meet if and only if they form one of
the pairs $\{T,F_0'\}$, $\{F_0',E_2\}$, $\{E_j,E_{j+1}\}$ for $2\le j\le m+1$, $\{E_1,E_m\}$.
Each of these pairs meets transversally in one point.
\Cref{fig:family} shows these curves.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small]
\draw (0,0)--(3.9,0);
\draw[dotted,thick] (3.9,0)--(5.1,0);
\draw (5.1,0)--(9,0);
\draw (6,0)--(6,-1.3);
\foreach \x/\name/\w in {0/T/0,1.5/F_0'/-2,3/E_2/-2,7.5/E_{m+1}/-2}
  {\fill (\x,0) circle (2.2pt); \node[above] at (\x,0.1) {$\name$}; \node[below] at (\x,-0.1) {$\w$};}
\fill (6,0) circle (2.2pt);
\node[above] at (6,0.1) {$E_m$};
\node[below left] at (5.95,-0.05) {$-2$};
\fill (6,-1.3) circle (2.2pt);
\node[right] at (6.1,-1.3) {$E_1$,\quad $-m$};
\draw[fill=white] (9,0) circle (2.2pt);
\node[above] at (9,0.1) {$E_{m+2}$};
\node[below] at (9,-0.1) {$-1$};
\end{tikzpicture}
\caption{The dual graph of the curves $T,F_0',E_1,\dots,E_{m+2}$ on $V$ in the proof of
\cref{prop:family}, with their self-intersection numbers.
The black vertices are the components of $D$.
The curve $E_{m+2}$ is the closure of $L$.
For $m=2$ this is the graph of the proof of \cref{prop:double}, where $E_1$ meets $E_2$.}
\label{fig:family}
\end{figure}

(a) and (b) We first show that $V_0\cap D=\{\phi=0\}$.
Indeed, $u$ and $y$ are regular on $V_0$, so $V_0$ does not meet $T$.
The points of $V_0$ with $\tau\phi\ne0$ have $u\ne0$, so they lie in $S$.
The points with $\tau=0$ lie on $E_{m+2}$ but not on $E_{m+1}$, so they are not in $D$.
The points with $\phi=0$ have $\tau\ne0$, because $c\ne0$, and $u=y=0$.
So they lie on $\chi^{-1}(0,0)=E_1\cup\dots\cup E_{m+2}$ but not on $E_{m+2}$, hence in $D$.
Hence the proof of \cref{prop:double}(a) and~(b) applies, with $E_{m+1}$, $E_{m+2}$,
$\tau^m\phi$ and $mL$ in place of $E_3$, $E_4$, $\tau^2\phi$ and $2L$.

(c) On $S_0\setminus L$, the Jacobian determinant of $(u,y)$ with respect to $(\tau,s)$ is
\[
\frac{\partial u}{\partial\tau}\frac{\partial y}{\partial s}
-\frac{\partial u}{\partial s}\frac{\partial y}{\partial\tau}
=\tau^{m+1}\Bigl(m\tau^{m-1}\phi+\tau^m\frac{\partial\phi}{\partial\tau}\Bigr)
-\tau^{m+2}\Bigl((m-1)\tau^{m-2}\phi+\tau^{m-1}\frac{\partial\phi}{\partial\tau}\Bigr)
=\tau^{2m}\phi ,
\]
because $\partial\phi/\partial s=\tau^2$.
So $du'\wedge dy=-u^{-2}\,du\wedge dy=-\phi^{-1}\,d\tau\wedge ds$.
The right side is regular and has no zeros on $S_0$. Together with $du'\wedge dy$ on
$S\setminus L$, it defines a nowhere vanishing regular $2$-form $\omega$ on
$S=(S\setminus L)\cup S_0$.
As in the proof of \cref{prop:double}(c), every nowhere vanishing regular $2$-form on $S$ is
a constant multiple of $\omega$, because the units of $\mathbb C[u',y]$ are constants.

(d) The boundary components of $V$ in the fiber over $p$ are $F_0',E_1,\dots,E_{m+1}$, and
$F_0'$ is the one that meets $T$.
Put $r_j=(m^2-j(m-2))/m^2$ for $j=1,\dots,m$, and
\[
G_p=r_1F_0'+\sum_{j=2}^mr_jE_j+\frac2{m^2}E_1+\frac1mE_{m+1} .
\]
The numbers $r_j$ are an arithmetic progression with $r_1=(m^2-m+2)/m^2$,
$r_{m-1}-r_m=(m-2)/m^2$ and $r_m=2/m$.
With the self-intersection numbers and the pairs of meeting curves above, this gives
$G_p\cdot F_0'=-2r_1+r_2=-1$ and $G_p\cdot E_j=r_{j-1}-2r_j+r_{j+1}=0$ for
$2\le j\le m-1$, and
\[
G_p\cdot E_m=r_{m-1}-2r_m+\frac2{m^2}+\frac1m=0 ,
\]
where $r_{m-1}$ is the coefficient of $F_0'$ if $m=2$.
Finally, $G_p\cdot E_1=r_m-m\cdot2/m^2=0$ and $G_p\cdot E_{m+1}=r_m-2/m=0$.
So $G_p$ is the divisor of \cref{def:betaintro}, with $D_p$ as above.
Among $F_0',E_1,\dots,E_{m+1}$, only $E_1$ has a self-intersection number other than $-2$, so
\eqref{eq:beta} gives
\[
\alpha_p=r_1=\frac{m^2-m+2}{m^2},\qquad
\beta_p=\frac2{m^2}(m-2)+\frac{m^2-m+2}{m^2}=\frac{(m-1)(m+2)}{m^2} .
\]
The divisor $A=T+G_p$ of \cref{thm:beta} has $A^2=T^2+\alpha_p=\alpha_p>0$.
The curves $E_1,\dots,E_{m+1}$ lie in $D$, and $E_{m+2}$ meets $E_{m+1}$.
All centers after the first lie over $E_1\cap F_0'$.
So \cref{lem:curves} shows that every irreducible curve on $V$ meets $D$.
Hence $S$ contains no complete curve, and \cref{prop:converse} shows that $S$ is affine.
So $V$ is a completion of $(S,\rho)$, and $\beta_p$ is the number of
\cref{def:betaintro}.
This number equals $\delta_p=(m-1)(m+2)/m^2$ of \cref{def:delta}.
Hence \cref{prop:mL}(b), applied with the form of (c), shows that all $\tilde h_{ij}$
equal $2$.

(e) Let $m=2$. The first two centers are those of the proof of \cref{prop:double}.
On $E_2$, the coordinate $u_2=u/y^2$ of that proof is $1/y_2$, so the third centers agree
when $1/c$ is the first parameter of \cref{prop:double}.
On the chart with coordinates $(u_3,y)$ of the third blow-up in that proof, where
$u_2=1/c+u_3y$ and $\tau=u_2y$, we get
\[
y_3=\frac{y_2-c}\tau=\frac{1-cu_2}{u_2^2y}=-\frac{cu_3}{u_2^2} .
\]
On $E_3$, where $y=0$ and $u_2=1/c$, this reads $y_3=-c^3u_3$.
So the fourth centers agree when $-c'/c^3$ is the second parameter of \cref{prop:double}.
The two constructions then give the same surface $V$, the same curve $D$ and the same
morphism to $\mathbb P^1$.

(f) Let $\theta=(m-1)y\,du'+mu'\,dy$ on $S\setminus L$.
Then $d\theta=(m-1)\,dy\wedge du'+m\,du'\wedge dy=\omega$.
On $S_0\setminus L$, we have $u'=\tau^{-m}\phi^{-1}$ and $y=\tau^{m-1}\phi$, so
$u'y=\tau^{-1}$ and $u'^{\,m-1}y^m=\phi$.
Since $d(u'^{\,m-1}y^m)=u'^{\,m-2}y^{m-1}\theta$ and $u'^{\,m-2}y^{m-1}=(u'y)^{m-2}y=\tau\phi$,
we get
\[
\theta=\frac{d\phi}{\tau\phi}=\frac{c'\tau^{-1}\,d\tau+2s\,d\tau+\tau\,ds}{\phi}
\]
on $S_0\setminus L$.
If $c'=0$, the right side is regular on $S_0$, so $\theta$ extends to a regular $1$-form on
$S$ with $d\theta=\omega$.
If $c'\ne0$, the argument of the proof of \cref{prop:double}(d) applies, with $S\setminus L$
the plane with coordinates $(u',y)$ by (b).
The restriction of $\theta$ to the curve $\{s=0\}\cap S_0$ is
$c'\tau^{-1}(c+c'\tau)^{-1}\,d\tau$, with residue $c'/c\ne0$ at $\tau=0$, so $\omega$ is not
exact.
\end{proof}

\begin{proof}[Proof of \cref{thm:examples}]
(a) Apply \cref{prop:reduced} to the numbers $k_i$ that are at least $2$.

(b) Let $m\ge2$, and take the surface $S$ of \cref{prop:family} with $c=1$ and $c'=0$.
It is a smooth affine surface with trivial canonical bundle, and its
$\mathbb A^1$-fibration over $\mathbb P^1$ has the single singular fiber $mL$ with
$L\cong\mathbb A^1$.
By \cref{prop:family}(d) and \cref{def:delta}, this fiber has
$\beta_p=(m-1)(m+2)/m^2=1+(m-2)/m^2=\delta_p$.
By \cref{prop:family}(f), it carries an exact nowhere vanishing regular $2$-form.
\end{proof}

\subsection{The Danielewski surfaces \texorpdfstring{$x^my=z(z-1)$}{x\^{}my=z(z-1)}}\label{subsec:danielewski}
For every $m\ge2$, the Danielewski surface $x^my=z(z-1)$ satisfies the hypotheses of
\cref{thm:exact}, and the singular fiber of the fibration of \cref{prop:xmy}(a) has
$\beta_p>\delta_p$ if $m\ge3$.
There is a surjective \'etale morphism from $\mathbb A^2$ onto this surface
\cite[Corollary~1.2]{Ada26}.

\begin{proposition}\label{prop:xmy}
Let $m\ge2$, and let $X_m$ be the surface $x^my=z(z-1)$ in $\mathbb A^3$.
Here $x$, $y$ and $z$ are the coordinates of $\mathbb A^3$, and $x$ restricts to a coordinate
of the generic fiber of the fibration below, by (b).
\begin{enumerate}
\item The surface $X_m$ is smooth, and $\rho=(z:x^m)=(y:z-1)$ defines an
$\mathbb A^1$-fibration $\rho\colon X_m\to\mathbb P^1$.
Its only singular fiber is $\rho^*(p)=mL$, where $p=(1:0)$ and $L$ is the line
$\{x=0,\ z=1\}$.
\item Let $\lambda$ be the affine coordinate on $\mathbb P^1\setminus\{p\}$, so that
$\lambda\circ\rho=z/x^m=y/(z-1)$.
Then $(\lambda\circ\rho,x)\colon X_m\setminus L\to\mathbb A^2$ is an isomorphism.
\item The $2$-form $\Omega=dz\wedge dx/x^m$ on $\{x\ne0\}$ extends to a nowhere vanishing
regular $2$-form on $X_m$, and every nowhere vanishing regular $2$-form on $X_m$ is a
constant multiple of $\Omega$.
The form $\Omega$ is exact: $\Omega=d\theta$ for the regular $1$-form $\theta$ that equals
$x^{1-m}dz/(m-1)$ on $\{x\ne0\}$.
\item The number $\beta_p$ is $2-2/m$.
\item If $m\ge3$, let $S$ be the surface of \cref{prop:family} for the same $m$ and for any
parameters $c$ and $c'$, with its fibration $\rho_S$.
There is no isomorphism $\Phi\colon X_m\to S$ with $\rho_S\circ\Phi=g\circ\rho$ for an
automorphism $g$ of $\mathbb P^1$.
\end{enumerate}
\end{proposition}

\begin{proof}
Put $F=x^my-z(z-1)$.
On $X_m$, the differential of $F$ gives
\begin{equation}\label{eq:xmy}
mx^{m-1}y\,dx+x^m\,dy=(2z-1)\,dz .
\end{equation}

(a) The partial derivatives $mx^{m-1}y$, $x^m$ and $1-2z$ of $F$ vanish together only if
$x=0$ and $z=1/2$, and then $F=1/4\ne0$.
So $X_m$ is smooth.
The equation of $X_m$ says that the pairs $(z,x^m)$ and $(y,z-1)$ are proportional.
The first pair vanishes only if $x=z=0$, and then the second is $(y,-1)$.
So $\rho$ is a morphism.
On $X_m\setminus L$, the morphism of (b) identifies $\lambda\circ\rho$ with the first
projection, so every fiber over $\mathbb P^1\setminus\{p\}$ is reduced and isomorphic to
$\mathbb A^1$.
A point lies over $p$ if and only if $x=0$ and $z\ne0$, or $z=1$ and $y\ne0$.
In both cases $x=0$ and $z=1$, by the equation of $X_m$, and every point of $L$ lies over
$p$.
So the fiber over $p$ is $L$.
Near $L$, the function $x^m/z$, which is $1/\lambda$ composed with $\rho$, is a local equation
of this fiber.
By \eqref{eq:xmy}, $(x,y)$ are local coordinates near $L$, because $2z-1=1$ on $L$.
So $x$ is a local equation of $L$, and $\rho^*(p)=mL$, because $z$ is a unit near $L$.

(b) The function $\lambda\circ\rho$ is regular on $X_m\setminus L$, because it equals $z/x^m$
on $\{x\ne0\}$ and $y/(z-1)$ on $\{z\ne1\}$, and these sets cover $X_m\setminus L$.
The morphism $(\lambda,x)\mapsto(x,\ \lambda(\lambda x^m-1),\ \lambda x^m)$ from $\mathbb A^2$
to $X_m$ is inverse to $(\lambda\circ\rho,x)$.
Indeed, $x^m\cdot\lambda(\lambda x^m-1)=\lambda x^m(\lambda x^m-1)$.
Its image misses $L$, because $x=0$ gives $z=0$, and $\lambda\circ\rho$ takes the value
$\lambda$ on it: this is clear where $x\ne0$, and where $x=0$ the image point is
$(0,-\lambda,0)$.
Conversely, on $X_m\setminus L$ we have $z=x^m(\lambda\circ\rho)$: this is the definition of
$\lambda\circ\rho$ where $x\ne0$, and both sides vanish on $\{x=0\}\setminus L$.
Similarly, $y=(\lambda\circ\rho)(z-1)$ holds by definition where $z\ne1$, and both sides
vanish on $\{z=1\}\setminus L$, where $x\ne0$ and hence $y=0$.

(c) Where $2z-1\ne0$, \eqref{eq:xmy} gives $x^{1-m}dz=(my\,dx+x\,dy)/(2z-1)$, which is
regular.
Where $2z-1=0$, we have $x\ne0$, because $z(z-1)\ne0$.
So $\theta$ is regular on $X_m$, and $d\theta=x^{-m}dz\wedge dx=\Omega$.
Where $2z-1\ne0$, we get $\Omega=dy\wedge dx/(2z-1)$.
On $\{x\ne0\}$, the functions $x$ and $z$ are local coordinates, and on $\{2z-1\ne0\}$ so are
$x$ and $y$.
Hence $\Omega$ is regular and vanishes nowhere.
Two nowhere vanishing $2$-forms differ by a unit of $\mathcal O(X_m)$.
By (b), such a unit restricts to a unit of $\mathbb C[\lambda,x]$, so it is constant.

(d) We apply \cref{prop:mL}.
Let $U=\mathbb P^1\setminus\{(0:1)\}$ and $u=1/\lambda$.
All fibers over $U\setminus\{p\}$ are reduced and irreducible by (a).
The surface $S_L=\rho^{-1}(U)$ of \cref{lem:cover} is the complement of the curve
$\{y=z=0\}$, and $u\circ\rho=x^m/z=(z-1)/y$ on $S_L$.
Let $W$ be the surface $v^m-t^my=1$ in $\mathbb A^3$ with coordinates $(t,v,y)$, and let
$\nu\colon W\to S_L$ be given by $\nu(t,v,y)=(vt,\ y,\ v^m)$.
Its image lies in $X_m$, because $v^mt^my=v^m(v^m-1)$, and it misses $\{y=z=0\}$, because
$v=0$ implies $t^my=-1$.
Also $u\circ\rho\circ\nu=t^m$.
The surface $W$ is smooth, because the partial derivatives $-mt^{m-1}y$, $mv^{m-1}$ and
$-t^m$ vanish together only if $t=v=0$, which is not on $W$.
It is irreducible, because $v^m-t^my-1$ has degree $1$ in $y$ and $t^m$ and $v^m-1$ have no
common factor.
The morphism $\nu$ is surjective.
Indeed, a point of $S_L$ with $z\ne0$ is the image of $(x/v,v,y)$ for $v$ with $v^m=z$, and a
point with $z=0$ has $x=0$ and $y\ne0$, and it is the image of $(t,0,y)$ for $t$ with
$t^m=-1/y$.
So $\mathcal O(S_L)$ is a subring of $\mathcal O(W)$.
The ring $\mathcal O(W)$ is generated over $\mathcal O(S_L)$ by $t$ and $v$, which satisfy
$t^m=u$ and $v^m=z$.
Its fraction field is $\mathbb C(X_m)(t)$, because $v=x/t$.
So $\nu$ is the normalization of \cref{lem:cover}, with $\tilde\rho=t$.
The fiber $\{t=0\}$ of $W$ consists of the lines $\widetilde\Gamma_i=\{t=0,\ v=\zeta^{-i}\}$
for a primitive $m$-th root of unity $\zeta$, and the lift of $t\mapsto\zeta t$ is
$\sigma(t,v,y)=(\zeta t,\ \zeta^{-1}v,\ y)$, which maps $\widetilde\Gamma_i$ onto
$\widetilde\Gamma_{i+1}$.

Take $\widetilde U_0=\widetilde U$ in \cref{lem:polesup}, and put
$w_i=-m(v-\zeta^{-i})/t^m$.
On $W$ we have $w_i\prod_{l\ne i}(v-\zeta^{-l})=-m(v^m-1)/t^m=-my$.
On $\widetilde S_i$, the product vanishes only where $t\ne0$, so $w_i$ is regular on
$\widetilde S_i$.
The morphism $(t,w)\mapsto\bigl(t,\ \zeta^{-i}-t^mw/m,\ ((\zeta^{-i}-t^mw/m)^m-1)/t^m\bigr)$,
whose last entry is a polynomial because $\zeta^{-im}=1$, is inverse to
$(t,w_i)\colon\widetilde S_i\to\mathbb A^2$.
From $x=vt$ and $z=v^m$ we get $\nu^*\Omega=m\,dv\wedge dt/t^m=dt\wedge dw_i$, and
$w_{i+1}\circ\sigma=\zeta^{-1}w_i$.
So the functions $w_i$ have the properties of \cref{lem:polesup}, and
$w_i-w_j=m(\zeta^{-i}-\zeta^{-j})/t^m$ has a pole of order $m$ at $\tilde p$.
So $\tilde h_{ij}=m$ for all $i\ne j$, and \cref{prop:mL}(b) gives
$\beta_p=(m-1)/m+(m-1)m/m^2=2-2/m$.

(e) Such an isomorphism $\Phi$ would map $L$ onto the multiple fiber of $\rho_S$.
A completion $V$ of $(S,\rho_S)$ would be, through $\Phi$ and $g^{-1}\circ\bar\rho_S$, a
completion of $(X_m,\rho)$.
So the numbers $\beta$ of the two multiple fibers would agree, by \cref{prop:independence}.
By (d) and \cref{prop:family}(d), this means $2-2/m=(m-1)(m+2)/m^2$, that is,
$(m-1)(m-2)=0$.
\end{proof}

For $m=2$, the map $(x,y,z)\mapsto(y,-z,x)$ is an isomorphism from the hypersurface
$x(x-1)+y^2z=0$ of \cref{rem:danielewski} onto $X_2$.
For $m\ge3$, the surface $X_m$ shows that an exact nowhere vanishing $2$-form does not force
$\beta_p=\delta_p$, since $2-2/m>1+(m-2)/m^2$.

\subsection{The complement of the diagonal}\label{subsec:diagonal}
We compute $\beta_p$ for the $\mathbb A^1$-fibrations of Dubouloz \cite{D22} on $S_\Delta$ and find
$\beta_p>\delta_p$.
By \cite[p.~3 and Example~6]{D22}, the surface $S_\Delta=\mathbb P^1\times\mathbb P^1\setminus\Delta$
has trivial canonical bundle.
For every $m\ge2$, it carries $\mathbb A^1$-fibrations over $\mathbb P^1$ whose only singular
fiber is $m$ times an affine line
\cite[Lemmas~9 and~11, and the paragraph after Lemma~11]{D22}.

\begin{proposition}\label{rem:diagonal}
Let $m\ge2$, and let $\rho\colon S_\Delta\to\mathbb P^1$ be an $\mathbb A^1$-fibration of
\cite{D22} whose only singular fiber, over a point $p$, is $mL$ for a curve $L\cong\mathbb A^1$.
Then the following hold.
\begin{enumerate}
\item The number $\beta_p$ is $2-2/m^2$, which is larger than $\delta_p=1+(m-2)/m^2$.
\item The nowhere vanishing $2$-forms on $S_\Delta$ are not exact.
\item The surface of \cref{prop:double} with $c'=0$ is not isomorphic to $S_\Delta$.
\end{enumerate}
\end{proposition}

\begin{proof}
(b) Suppose that a nowhere vanishing $2$-form on $S_\Delta$ is exact.
Then \cref{thm:exact} applied to the first projection gives a singular fiber.
The first projection has no singular fiber (compare \cite[Theorem~1.3]{W97}).
This contradiction proves (b).

(c) By \cref{prop:double}(c) and~(d), every nowhere vanishing $2$-form on the surface of
\cref{prop:double} with $c'=0$ is exact.
So (b) shows that this surface is not isomorphic to $S_\Delta$.

We compute $\beta_p$ from the description in \cite[Section~2]{D22}.
Let $x$ and $z$ be affine coordinates on the two factors, with $\Delta=\{z=x\}$, and let
$F_o=\{x=0\}$ be the fiber of the first projection through $o=(0,0)$.
The fibration is defined by the pencil spanned by $\Delta+mF_o$ and a prime divisor $B_m$
that is linearly equivalent to $\Delta+mF_o$ and meets $\Delta$ only at $o$
\cite[Lemma~9 and the paragraph before Lemma~11]{D22}.
The divisor $B_m$ has degree $m+1$ in $x$ and $1$ in $z$, so it has an equation $a(x)z-b(x)=0$ with
polynomials $a$ and $b$ of degree at most $m+1$.
The restriction of this equation to $\Delta\cong\mathbb P^1$ is a form of degree $m+2$
that vanishes only at $o$, so $a(x)x-b(x)=\lambda x^{m+2}$ with $\lambda\in\mathbb C^\times$.
Moreover, $a(0)\ne0$, since otherwise $x$ divides $a$ and $b$ and $B_m$ contains $F_o$.
On the open subset $W=\{x\ne\infty\}\cap S_\Delta$, the functions $x$ and $s=1/(z-x)$ are
coordinates that identify $W$ with $\mathbb A^2$, and
$a(x)z-b(x)=(z-x)(a(x)+\lambda x^{m+2}s)$.
So the fibration is $(x,s)\mapsto(a(x)+\lambda x^{m+2}s:x^m)$ on $W$, and
$u=x^m/(a(x)+\lambda x^{m+2}s)$ is a local coordinate of $\mathbb P^1$ at the point $p$
whose fiber is singular.
The fiber is $mL$ with $L=\{x=0\}$ in $W$.
A nowhere vanishing $2$-form $\omega$ on $S_\Delta$ is a constant times $dx\wedge ds$ on $W$,
because the units of $\mathbb C[x,s]$ are constants.
We normalize $\omega$ so that $\omega=dx\wedge ds$.

From $1/u=a(x)/x^m+\lambda x^2s$ we get $du\wedge dx=\lambda x^2u^2\,dx\wedge ds$.
So $y=-1/(\lambda u^2x)$ satisfies $du\wedge dy=\omega$ on $W\setminus L$.
Use the notation of \cref{lem:cover,lem:polesup} for $\Gamma=L$, as in \cref{prop:mL}.
Thus $t$ is the coordinate on the cover $\widetilde U$ with $t^m=u$, and $\nu\colon\widetilde S\to S_L$
is the cyclic cover of \cref{lem:cover}.
The automorphism $\sigma$ satisfies $t\circ\sigma=\zeta t$, the curves $\widetilde\Gamma_i$ are the
components of the fiber over the point $\tilde p$ with $t=0$, and $w_i$ is the fiber
coordinate on $\widetilde S_i$ with $\nu^*\omega=dt\wedge dw_i$.
The function $\tilde y=mt^{m-1}y$ satisfies $\nu^*\omega=dt\wedge d\tilde y$, because
$du=mt^{m-1}\,dt$.
Since also $\nu^*\omega=dt\wedge dw_i$ and the function field of $\widetilde S$ is
$\mathbb C(\widetilde U)(w_i)$, the derivative of $\tilde y-w_i$ with respect to $w_i$ is
$0$, so $\tilde y-w_i$ lies in $\mathbb C(\widetilde U)$.
Let $\Xi$ be the curve $\{s=0\}$ in $W$, with coordinate $x$, and let $o_i$ be the point of
$\widetilde\Gamma_i$ over the point $x=0$ of $\Xi$.
Near $o_i$, both $x$ and $t$ are local equations of $\widetilde\Gamma_i$, by
\cref{lem:cover}(c), because $x$ is a local equation of $L$ and $\nu$ is \'etale.
So $x/t$ is a unit near $o_i$.
Its value $\kappa_i$ at $o_i$ satisfies $\kappa_i^m=a(0)$,
because $(x/t)^m=x^m/u=a(x)+\lambda x^{m+2}s$.
Since $\nu\circ\sigma=\nu$ and $\sigma(\widetilde\Gamma_i)=\widetilde\Gamma_{i+1}$, we have
$\sigma(o_i)=o_{i+1}$.
With $x\circ\sigma=x$ and $t\circ\sigma=\zeta t$, this gives $\kappa_{i+1}=\zeta^{-1}\kappa_i$,
so the $\kappa_i$ are distinct.
Since $\nu$ is \'etale, the preimage of $\Xi$ is a smooth curve $\Xi_i$ near $o_i$ with
local parameter $x$.
Since $x/t$ is a unit near $o_i$, the function $t$ is also a local parameter.
A rational function on $\widetilde U$ has the same Laurent series in $t$ at $\tilde p$ as its
restriction to $\Xi_i$ at $o_i$.
The function $w_i$ is regular at $o_i$, and on $\Xi_i$
\[
\tilde y=-\frac m\lambda\,t^{-m-1}x^{-1}=-\frac m{\lambda\kappa_i}\,t^{-m-2}\bigl(1+O(t)\bigr).
\]
So the Laurent series of $\tilde y-w_i$ in $t$ at $\tilde p$ begins with
$-(m/(\lambda\kappa_i))\,t^{-m-2}$.
Hence $w_i-w_j=(\tilde y-w_j)-(\tilde y-w_i)$ has a pole of order exactly $m+2$ at
$\tilde p$ for $i\ne j$.
By \cref{prop:mL}(b), $\beta_p=(m-1)/m+(m-1)(m+2)/m^2=2-2/m^2$.
\end{proof}

\begin{remark}\label{rem:quadric}
The surface $S_\Delta$ is isomorphic to the surface $ab=c(c-1)$ in $\mathbb A^3$, which is the
Danielewski surface of \cref{subsec:danielewski} with $m=1$.
Indeed, in homogeneous coordinates $((s:t),(s':t'))$ on $\mathbb P^1\times\mathbb P^1$, the
morphism
\[
((s:t),(s':t'))\mapsto(a,b,c)=\frac{(tt',\ ss',\ st')}{st'-s't}
\]
is an isomorphism from $S_\Delta$ onto this surface.
Its inverse is $(a,b,c)\mapsto((c:a),(c-1:a))$, where $(c:a)=(b:c-1)$ and $(c-1:a)=(b:c)$ on
the surface.
So the first projection of $S_\Delta$ corresponds to the fibration $(c:a)$, which has no
singular fiber.
By \cref{rem:diagonal}(b) and the proof of \cref{cor:etale}, the surface $ab=c(c-1)$ has no
\'etale morphism to $\mathbb A^2$.
This also follows from the theorem of Kumar, Murthy and Nori \cite[Theorem~1.3]{W97}.
More generally, if $f$ is a polynomial of degree at least $2$ with simple roots, the surface
$ab=f(c)$ has no \'etale morphism to $\mathbb A^2$ \cite[Proposition~6.2]{Ada26}.
\end{remark}

\subsection{A reduced fiber with pole order 2}\label{subsec:order2}
The following example has a reduced fiber with the pole order $h_{12}=2$ of \cref{def:poles} on an affine surface.

\begin{example}\label{ex:order2}
Let $\pi$ be the first projection of $\Sigma_0=\mathbb P^1\times\mathbb P^1$, let $u$ and
$w$ be affine coordinates of the two factors, and put $T=\{w=\infty\}$.
Let $F$ be the fiber $u=0$, and let $b_1\ne b_2$ and $c_1,c_2\ne0$ be complex numbers.
For $a=1,2$, blow up the point $(u,w)=(0,b_a)$, and then the point where the exceptional
curve meets the proper transform of the curve $w=b_a+c_au$.
Let $E_{a,1}$ and $E_{a,2}$ be the proper transforms of the two exceptional curves in the
resulting surface $V$, and let $F'$ be the proper transform of $F$.
Put $D=T\cup F'\cup E_{1,1}\cup E_{2,1}$ and $S=V\setminus D$.

Put $w_a=(w-b_a-c_au)/u^2$.
Let $\rho\colon S\to\mathbb P^1$ be the morphism induced by $\pi$, let $U=\{u\ne\infty\}$, and
let $S_a$ be the complement in $\rho^{-1}(U)$ of the component $E_{b,2}\cap S$ with $b\ne a$.
In the chart of the second blow-up, $(u,w_a)$ maps $S_a$ isomorphically onto
$U\times\mathbb A^1$.
So the fiber of $\rho$ over $u=0$ is reduced with the two components
$E_{a,2}\cap S\cong\mathbb A^1$, and the other fibers are affine lines.
The form $u^{-2}\,du\wedge dw$ equals $du\wedge dw_a$ in these coordinates and
$-du'\wedge dw$ in the coordinates $u'=1/u$ and $w$, so it is regular and vanishes nowhere
on $S$.
Hence the canonical bundle of $S$ is trivial.
Moreover, $w_1-w_2=(b_2-b_1+(c_2-c_1)u)/u^2$ gives $h_{12}=2$.
Let $p$ be the point $u=0$.
By \cref{prop:game}(c), $\eta_p=1$ for this fiber, while $\delta_p=1/2$.

The surface $S$ is affine, by \cref{lem:affine} with $H=5T+3F'+E_{1,1}+E_{2,1}$.
Indeed, $T^2=0$, $F'^2=E_{a,1}^2=-2$ and $T\cdot F'=F'\cdot E_{a,1}=1$, and the other
intersection numbers of components of $D$ are $0$.
So $H\cdot T=3$ and $H\cdot F'=H\cdot E_{a,1}=1$.
Let $\tilde\Theta$ be an irreducible curve on $V$ disjoint from $D$.
It is not $E_{a,2}$, which meets $E_{a,1}$, so it is the proper transform of a curve
$\Theta$ on $\Sigma_0$ disjoint from $T$.
As in the case $r=2$ of the proof of \cref{prop:reduced}, $\Theta$ is a curve $w=b$.
Then $\tilde\Theta$ meets $F'$ if $b\ne b_1,b_2$, and it meets $E_{a,1}$ if $b=b_a$,
because the second center over $(0,b_a)$ is not on the proper transform of $w=b_a$, as
$c_a\ne0$.
Both cases contradict the choice of $\tilde\Theta$.

Since $S$ is affine, \cref{prop:game}(d) gives $\beta_p=\eta_p=1$.
The boundary gives the same value: the divisor $G_p=F'+(E_{1,1}+E_{2,1})/2$ satisfies
$G_p\cdot F'=-1$ and $G_p\cdot E_{a,1}=0$, and all three curves have self-intersection
number $-2$, so $\beta_p=\alpha_p=1$ by \eqref{eq:beta}.
\end{example}

\subsection{A surface that is not affine}\label{subsec:chains}
The following surface has a trivial canonical bundle and satisfies $\sum_p\delta_p<2$, but
it is not affine.

\begin{example}\label{ex:chains}
Let $F$ be a fiber of $\pi\colon\Sigma_2\to\mathbb P^1$, with the notation of
\cref{subsec:reduced}.
Let $u$ be a coordinate of $\mathbb P^1$ vanishing at $\pi(F)$, and let $w$ be a fiber
coordinate of $\Sigma_2\setminus M$ over the affine line with coordinate $u$.
Over the other affine line, with coordinate $u'=1/u$, a fiber coordinate is $w'=u'^2w$.
Let $P_1,P_2\in\mathbb C[u]$ have degree at most $3$, with $P_1(0)\ne P_2(0)$.
For $a=1,2$, blow up the point $(u,w)=(0,P_a(0))$, and then three times the point where
the last exceptional curve meets the proper transform of the curve $w=P_a(u)$.
Let $E_{a,1},\dots,E_{a,4}$ be the proper transforms of the four exceptional curves in the
resulting surface $V$, in the order of the blow-ups, and let $F'$ be the proper transform
of $F$.
Let $D$ be the union of $M$, $F'$ and the curves $E_{a,b}$ with $b\le3$, and put
$S=V\setminus D$.

Put $w_a=(w-P_a(u))/u^4$.
Let $\rho\colon S\to\mathbb P^1$ be the morphism induced by $\pi$, let $U=\{u\ne\infty\}$, and
let $S_a$ be the complement in $\rho^{-1}(U)$ of the component $E_{b,4}\cap S$ with $b\ne a$.
In the chart of the fourth blow-up, $(u,w_a)$ maps $S_a$ isomorphically onto
$U\times\mathbb A^1$.
So the fiber of $\rho$ over $u=0$ is reduced with the two components
$E_{a,4}\cap S\cong\mathbb A^1$, and the other fibers are affine lines.
The form $u^{-4}\,du\wedge dw$ equals $du\wedge dw_a$ in these coordinates and
$-du'\wedge dw'$ in the coordinates $(u',w')$, so it is regular and vanishes nowhere on
$S$.
Hence the canonical bundle of $S$ is trivial.
Moreover, $w_1-w_2=(P_2-P_1)/u^4$ gives $h_{12}=4$.
Let $p$ be the point $u=0$.
By \cref{prop:game}(c), $\eta_p=2$ for this fiber, while $\delta_p=1/2$.
If $S$ were affine, \cref{prop:game}(d) would give $\beta_p=\eta_p=2$, which contradicts
\cref{thm:inequality}.
So $S$ is not affine, although $\sum_p\delta_p=1/2<2$.

The boundary gives the same value.
All eight components of $D$ have self-intersection $-2$, and the dual graph of $D$ is the
extended Dynkin diagram $\widetilde E_7$: the curve $F'$ meets $M$, $E_{1,1}$ and $E_{2,1}$,
and $E_{a,b}$ meets $E_{a,b+1}$.
We use the notation of \cref{prop:converse}, with the section $T=M$ and with $D_p$ the
set of the seven components of $D$ other than $M$.
The divisor
\[
G_p=2F'+\sum_{a=1}^2\Bigl(\frac32E_{a,1}+E_{a,2}+\frac12E_{a,3}\Bigr)
\]
satisfies $G_p\cdot F'=-4+3=-1$ and $G_p\cdot E=0$ for the other components $E$ of $D_p$.
So $\alpha_p=2$, and \eqref{eq:beta} gives $\beta_p=\alpha_p=2=\eta_p$.
The divisor $A=M+G_p$ has $A^2=M^2+\alpha_p=0$, so \cref{prop:converse} shows again that
$S$ is not affine.
\end{example}
\section{Open questions}\label{sec:questions}
The results leave three questions open.

\begin{question}\label{q:etale}
Let $m\ge2$.
Does the surface of \cref{prop:family} with the parameters $c=1$ and $c'=0$, or the surface
$X_m$ of \cref{prop:xmy}, admit an \'etale morphism to $\mathbb A^2$?
\end{question}
For $m=2$, both surfaces are isomorphic to the hypersurface $x(x-1)+y^2z=0$, by
\cref{prop:family}(e), \cref{rem:danielewski} and the paragraph after \cref{prop:xmy}.
For $m\ge3$, no isomorphism between them is compatible with the two fibrations
(\cref{prop:xmy}(e)).
For every $m\ge2$, there is a surjective \'etale morphism from $\mathbb A^2$ onto $X_m$
\cite[Corollary~1.2]{Ada26}.
For $m=1$, the surface $xy=z(z-1)$ has no \'etale morphism to $\mathbb A^2$
(\cref{rem:quadric}).

By \cref{rem:keller}, a positive answer would give a counterexample to the plane Jacobian
conjecture.

\begin{question}\label{q:mixed}
For which integers $m,k\ge2$ is there an $\mathbb A^1$-fibration $\rho\colon
S\to\mathbb P^1$ on a smooth affine surface with trivial canonical bundle, with points
$p\ne p'$ such that $\rho^*(p)$ has a component of multiplicity $m$ and $\rho^*(p')$ is
reduced with $k$ components?
Which values of $\beta_p$ and $\beta_{p'}$ occur?
\end{question}

By \cref{thm:inequality}, $\beta_p+\beta_{p'}<2$.
By \cref{thm:lowerbound}, $\beta_p\ge1+(m-2)/m^2$ and $\beta_{p'}\ge1-1/k$.
Hence $k<m^2/(m-2)$ if $m\ge3$, as in \cref{thm:fibers}(c).
For $m=2$, these bounds allow every $k$.
Each of the two lower bounds is attained by a surface with one singular fiber
(\cref{prop:family,prop:reduced}).

\begin{question}\label{q:orders}
Let $\rho$ be an $\mathbb A^1$-fibration over $\mathbb P^1$ on a smooth affine surface with
trivial canonical bundle, and let $\rho^*(p)$ be a reduced fiber with $k$ components.
Which symmetric $k\times k$ matrices occur as the matrix $(h_{ij})$ of pole orders of
\cref{def:poles}?
\end{question}

By \cref{prop:game}(d) and \cref{thm:inequality}, the numbers $\eta_p=\beta_p$ of the
reduced fibers satisfy $\sum_p\eta_p<2$.
In the surfaces of \cref{prop:reduced} all $h_{ij}$ equal $1$.
The surface of \cref{ex:order2} has $h_{12}=2$.
The surface of \cref{ex:chains} has $h_{12}=4$, but it is not affine.

\end{document}